%% file: Main.tex
\newif\ifllncs
\llncsfalse  

\ifllncs
    \documentclass[envcountsame,oribibl]{llncs}
\else
    \documentclass[letterpaper,11pt]{article}
\fi

\input{macros}

\title{\papertitle}
\ifllncs
    \author{Anonymous submission}
    \institute{}
    \hypersetup{pdfauthor={Anonymous}}
\else
    \author{Omri Shmueli\thanks{omri.shmueli1@gmail.com}\\[1em]
            Weizmann Institute of Science}
    \date{}
    \hypersetup{pdfauthor={Omri Shmueli}}
\fi

\begin{document}

\ifllncs
    \pagestyle{plain}
\else
    \pagenumbering{roman}
\fi
\maketitle
\input{00-abstract}

\ifllncs
    \thispagestyle{plain}
\else
    \thispagestyle{empty}
    \clearpage
    \thispagestyle{empty}
    \pdfbookmark[1]{Contents}{contents}
    \tableofcontents
    \clearpage
    \pagenumbering{arabic}
    \pagestyle{plain}
\fi

\input{01-introduction}

\input{02-technical_overview}

\input{03-preliminaries}

\input{04-two_bases}

\input{05-protocol}

\input{06-zero_knowledge}

\input{07-extraction_and_certified_privacy}

\ifllncs
    \bibliographystyle{plain}
    \pdfbookmark[1]{References}{references}
\else
    \bibliographystyle{alpha}
    \phantomsection
    \addcontentsline{toc}{section}{References}
\fi
\bibliography{bibliography,abbrev0}

\clearpage
\appendix
\input{08-appendix}

\end{document}

%% file: macros.tex
\usepackage{amsmath,amssymb,mathtools}
\usepackage{enumitem,xspace,etoolbox}
\ifllncs
    \AtEndEnvironment{proof}{\qed}
\else
    \usepackage[margin=1in]{geometry}
    \IfFileExists{newtxtext.sty}{\usepackage{newtxtext}}{}
    \usepackage{amsthm}
    \AtBeginEnvironment{thebibliography}{\small\raggedright}
    \apptocmd{\thebibliography}{\setlength{\itemsep}{1.5pt plus .5pt minus .5pt}}{}{}
\fi
\usepackage{footmisc}
\usepackage{graphicx,booktabs,array}
\usepackage{float} 
\usepackage{xcolor,tikz}
\usepackage{microtype}
\usepackage{hyperref}
\usepackage{bookmark}
\usepackage{placeins}

\numberwithin{equation}{section}
\definecolor{Maroon}{cmyk}{0,0.87,0.68,0.32}
\definecolor{ink}{HTML}{172F45}
\definecolor{accent}{HTML}{00675D}
\definecolor{sky}{HTML}{DFEAF3}
\definecolor{mint}{HTML}{DFF1EB}
\definecolor{slate}{HTML}{526471}
\definecolor{hair}{HTML}{91A7B0}
\newcommand{\papertitle}{Non-Interactive Zero Knowledge for QMA}
\hypersetup{
    hypertexnames=false,
    colorlinks=true,
    linkcolor=ink,
    citecolor=Maroon,
    urlcolor=accent,
    pdftitle={\papertitle},
    pdfdisplaydoctitle=true,
    bookmarksnumbered=true,
    bookmarksopen=true,
    bookmarksopenlevel=1,
    bookmarksdepth=3
}
\newif\ifnotes
\notesfalse
\ifllncs
    \notesfalse 
\fi
\ifnotes
    \newcommand{\omri}[1]{\textcolor{red}{\textsf{Omri: #1}}}
\else
    \newcommand{\omri}[1]{}
\fi

\ifllncs
\else
    \newtheorem{theorem}{Theorem}[section]
    \newtheorem{lemma}{Lemma}[section]
    \newtheorem{proposition}{Proposition}[section]

    \theoremstyle{definition}
    \newtheorem{definition}{Definition}[section]
    
    \theoremstyle{remark}

\fi

\renewcommand{\paragraph}[1]{\par\smallskip\noindent\textbf{#1}\enspace\ignorespaces}

\newcommand{\lead}[1]{\paragraph{#1.}}

\newcommand{\drawingwidth}{\ifllncs\linewidth\else .92\linewidth\fi}

\newcommand{\secref}[1]{Section~\protect\ref{#1}}
\newcommand{\appref}[1]{Appendix~\protect\ref{#1}}
\newcommand{\figref}[1]{Figure~\protect\ref{#1}}

\newcommand{\thmref}[1]{Theorem~\protect\ref{#1}}
\newcommand{\prpref}[1]{Proposition~\protect\ref{#1}}
\newcommand{\lemref}[1]{Lemma~\protect\ref{#1}}
\newcommand{\defref}[1]{Definition~\protect\ref{#1}}

\newcommand{\ket}[1]{\left\lvert #1\right\rangle}
\newcommand{\bra}[1]{\left\langle #1\right\rvert}
\newcommand{\HH}[1]{\mathsf{H}^{\otimes #1}}
\newcommand{\tr}{\operatorname{Tr}}
\newcommand{\id}{\mathsf I}
\newcommand{\plus}[1]{\ket{+}^{\otimes #1}}
\newcommand{\plproj}[1]{\left(\ket{+}\bra{+}\right)^{\otimes #1}}
\newcommand{\ztproj}[1]{\ket{0^{#1}}\bra{0^{#1}}}
\newcommand{\braket}[2]{\left\langle #1\middle|#2\right\rangle}
\newcommand{\ketbra}[2]{\ket{#1}\bra{#2}}

\newcommand{\matA}{\mathbf{A}}

\newcommand{\matM}{\mathbf{M}}
\newcommand{\matR}{\mathbf{R}}

\newcommand{\matT}{\mathbf{T}}
\newcommand{\matH}{\mathbf{H}}
\newcommand{\matJ}{\mathbf{J}}
\newcommand{\matN}{\mathbf{N}}
\newcommand{\matU}{\mathbf{U}}
\newcommand{\matV}{\mathbf{V}}
\newcommand{\matW}{\mathbf{W}}

\newcommand{\vecA}{\mathbf{a}}
\newcommand{\vecB}{\mathbf{b}}

\newcommand{\vecE}{\mathbf{e}}

\newcommand{\vecR}{\mathbf{r}}
\newcommand{\vecS}{\mathbf{s}}
\newcommand{\vecT}{\mathbf{t}}
\newcommand{\vecU}{\mathbf{u}}
\newcommand{\vecV}{\mathbf{v}}
\newcommand{\vecW}{\mathbf{w}}

\newcommand{\vecZ}{\mathbf{z}}
\newcommand{\vecY}{\mathbf{y}}
\newcommand{\vecRho}{\boldsymbol{\rho}}

\newcommand{\norm}[1]{\left\lVert #1\right\rVert}
\newcommand{\abs}[1]{\left\lvert #1\right\rvert}
\newcommand{\secparam}{\lambda}
\newcommand{\negl}{\operatorname{negl}}
\newcommand{\E}{\mathbb E}
\newcommand{\im}{\operatorname{im}}
\newcommand{\trans}{\mathsf T}
\newcommand{\Fq}{\mathbb F_2}
\newcommand{\et}{\varepsilon}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\GL}{\operatorname{GL}}
\newcommand{\negfun}{\negl(\secparam)}

\newcommand{\io}{\mathsf{iO}}
\newcommand{\cs}{\mathsf{Coset}}
\newcommand{\CheckLWE}{\mathsf{CheckLWE}}
\newcommand{\Pair}{\mathsf{Pair}}
\newcommand{\out}{\mathrm{out}}
\newcommand{\uniformMode}{uniform mode\xspace}

\newcommand{\prgMode}{pseudorandom mode\xspace}
\newcommand{\PrgMode}{Pseudorandom mode\xspace}

\newcommand{\CRS}{\mathsf{crs}}

\newcommand{\bbZ}{\mathbb{Z}}

\newcommand{\WI}{\textbf{WI}}

\newcommand{\BQP}{\mathsf{BQP}}

\newcommand{\NP}{\mathsf{NP}}
\newcommand{\QMA}{\mathsf{QMA}}
\newcommand{\QCMA}{\mathsf{QCMA}}

\newcommand{\LWE}{\mathsf{LWE}}

\newcommand{\zo}{\{0, 1\}}

\newcommand{\CNF}{CNF\xspace}
\newcommand{\CNFs}{CNFs\xspace}
\newcommand{\CNOT}{CNOT\xspace}
\newcommand{\CRSname}{CRS\xspace}
\newcommand{\NIZK}{NIZK\xspace}
\newcommand{\NIWI}{NIWI\xspace}
\newcommand{\NIZKs}{NIZKs\xspace}
\newcommand{\ZK}{ZK\xspace}
\newcommand{\QPT}{QPT\xspace}
\newcommand{\PPT}{PPT\xspace}
\newcommand{\indcpa}{IND-CPA\xspace}
\newcommand{\yesinst}{YES\xspace}
\newcommand{\noinst}{NO\xspace}

\newcommand{\pk}{\mathsf{pk}}
\newcommand{\ct}{\mathsf{ct}}

\newcommand{\crs}{\CRS}
\newcommand{\niwi}{\mathsf{NIWI}}
\newcommand{\npcrs}{\crs_{\niwi}}
\newcommand{\nptd}{\mathsf{td}_{\niwi}}
\newcommand{\niwikeys}{(\npcrs,\nptd)}
\newcommand{\PRG}{\mathsf{G}}
\newcommand{\prgOutput}{y}
\newcommand{\prgSeed}{r_{\PRG}}
\newcommand{\crstuple}{(\npcrs,\prgOutput)}
\newcommand{\npstmt}{x_{\NP}}
\newcommand{\NPSetup}{\mathsf{Setup}_{\niwi}}
\newcommand{\NPProve}{\mathsf{P}_{\niwi}}
\newcommand{\NPVerify}{\mathsf{V}_{\niwi}}
\newcommand{\NPExtract}{\mathsf{Ext}_{\niwi}}

\newcommand{\lweModulus}{q}
\newcommand{\lweSamples}{M}
\newcommand{\lweBound}{B_0}

\newcommand{\lweSamplingErr}{\xi}
\newcommand{\lweInstance}{\matR}
\newcommand{\classcert}{\pi}
\newcommand{\lweDim}{n}
\newcommand{\lweMat}{\matA}
\newcommand{\lweVec}{\vecU}
\newcommand{\lweWitness}{\vecS}
\newcommand{\lweError}{\vecE}
\newcommand{\lweBits}{b_{\LWE}}
\newcommand{\lweNoise}{\chi_{\LWE}}
\newcommand{\obfTest}{D}
\newcommand{\ioCoins}{r}
\newcommand{\certInput}{z}
\newcommand{\certWitness}{w}
\newcommand{\certrel}{R_{\prgOutput}}
\newcommand{\stmtprogram}{(1^{\secparam},x,\obfTest)}
\newcommand{\honestwit}{(0,\padkey,\ioCoins)}
\newcommand{\simwit}{(1,\prgSeed)}
\newcommand{\NPinput}{(\prgOutput,\certInput)}
\newcommand{\header}{(\obfTest,\classcert)}

\newcommand{\histState}{h}
\newcommand{\paddedHist}{\Psi}
\newcommand{\cnfZ}{A}
\newcommand{\cnfX}{B}
\newcommand{\projZ}{P}
\newcommand{\projX}{Q}

\newcommand{\numTimes}{N}
\newcommand{\histGap}{\delta}
\newcommand{\histErr}{\epsilon}
\newcommand{\histReject}{\eta}
\newcommand{\testLoss}{r}
\newcommand{\witReject}{\mu}

\newcommand{\innerScale}{\secparam_{\mathrm{in}}}

\newcommand{\targetBits}{\kappa}
\newcommand{\outerBits}{\kappa'}
\newcommand{\lweLevel}{a_{\LWE}}
\newcommand{\ioLevel}{a_{\io}}
\newcommand{\auxBits}{b}
\newcommand{\lweExponent}{\alpha_{\LWE}}
\newcommand{\ioExponent}{\alpha_{\io}}
\newcommand{\innerLen}{\ell}
\newcommand{\outerLen}{b'}
\newcommand{\histLen}{m}
\newcommand{\numClauses}{c}
\newcommand{\blockBits}{k}
\newcommand{\plusLen}{u}
\newcommand{\halfLen}{d}
\newcommand{\numSwitches}{s}
\newcommand{\queryBound}{q_*}

\newcommand{\witnessop}[1]{V_{#1}}
\newcommand{\witnessproj}{\Pi_x}
\newcommand{\histiso}{\mathcal{J}}
\newcommand{\decoder}{\mathcal{D}}
\newcommand{\initstate}{\ket{\mathrm{init}}}
\newcommand{\accproj}{\Pi_{\mathrm{acc}}}
\newcommand{\rejproj}{P_{\mathrm{rej}}}
\newcommand{\keyspace}{\GL_{2\halfLen}(\Fq)\times(\Fq^{2\halfLen})^2}
\newcommand{\padkey}{K}
\newcommand{\padunitary}{W_{\padkey}}
\newcommand{\testcircuit}{C_{x,\padkey}}
\newcommand{\testbits}{\{Z,X\}}
\newcommand{\testZ}{\widehat{\projZ}}
\newcommand{\testX}{\widehat{\projX}}
\newcommand{\acceptop}{\testX\cdot\testZ\cdot\testX}
\newcommand{\testProduct}{L}

\newcommand{\relaxZ}{F}
\newcommand{\relaxX}{G}

\newcommand{\plusIso}{J}
\newcommand{\violations}{d}
\newcommand{\graphSum}{g}
\newcommand{\effectGap}{\Delta}
\newcommand{\fitState}{\chi}
\newcommand{\errLocal}{\nu}

\newcommand{\graphEmbed}[1]{J_{#1}}
\newcommand{\cosettest}{D_{S,\vecA,\vecB}}
\newcommand{\encodediso}{E_{\padkey}}
\newcommand{\relaxedtest}{\obfTest_{\padkey}}
\newcommand{\graphstate}{\phi_{\padkey}}
\newcommand{\cosetOutput}{\rho_{\cs,\halfLen}}
\newcommand{\realView}{\rho_{\mathrm{real}}}
\newcommand{\simView}{\rho_{\mathrm{sim}}}
\newcommand{\acceptedView}[1]{\boldsymbol{\rho}^{\mathrm{acc}}_{#1}}
\newcommand{\allView}[1]{\boldsymbol{\rho}^{\mathrm{all}}_{#1}}
\newcommand{\fullview}{\rho_{\mathrm{full}}}

\newcommand{\headerLen}{\ell_H}
\newcommand{\proofQubits}{q}
\newcommand{\proverIso}{U}
\newcommand{\bellState}{\ket{\Phi}_{S,T}}
\newcommand{\delCert}{c}

\newcommand{\errNPzk}{\et_{\mathrm{zk}}}
\newcommand{\errEnc}{\et_{\mathrm{enc}}}
\newcommand{\errInner}{\et_{\mathrm{in}}}
\newcommand{\errCE}{\et_{\mathrm{ce}}}
\newcommand{\pospart}[1]{\left[#1\right]_+}
\newcommand{\errLWE}{e_{\mathrm{lwe}}}
\newcommand{\errIO}{e_{\mathrm{io}}}
\newcommand{\errNP}{\et_{\mathrm{NP}}}
\newcommand{\errWI}{\et_{\mathrm{WI}}}
\newcommand{\errUniform}{\et_{\mathrm{unif}}}
\newcommand{\errPRG}{\et_{\mathrm{prg}}}
\newcommand{\errMode}{\et_{\mathrm{mode}}}
\newcommand{\errTrigger}{\et_{\mathrm{tr}}}
\newcommand{\errSub}{\et_{\mathrm{sub}}}
\newcommand{\errEx}{\beta_{\mathrm{ex}}}
\newcommand{\errGraph}{e_0}
\newcommand{\exception}{\mathcal{E}}
\newcommand{\realavg}{\E_{\mathrm{real}}}

\newcommand{\bitstrings}[1]{\zo^{#1}}
\newcommand{\Zq}{\bbZ_{\lweModulus}}

\newcommand{\indic}{\mathbf{1}}
\newcommand{\realpart}{\operatorname{Re}}
\newcommand{\imagpart}{\operatorname{Im}}

\newcommand{\instantiations}{\lead{Instantiations}}

%% file: 00-abstract.tex
\begin{abstract}
We construct a publicly verifiable non-interactive zero-knowledge proof for $\QMA$ in the standard model with a classical common reference string (\CRSname). Prior to this work, constructing such a protocol, even when settling for computational soundness, remained open from any well-studied cryptographic assumptions. 

\vspace{1.5mm}
Our protocol is conceptually simple and requires a single copy of the quantum witness. It achieves adaptive multi-theorem zero knowledge and is a statistical proof of knowledge. We assume the sub-exponential quantum security of indistinguishability obfuscation ($\io$) for classical circuits and the sub-exponential quantum hardness of $\LWE$ with a polynomial modulus-to-noise ratio.

\vspace{1.5mm}
By appending a single quantum register to the prover's message and switching to a computationally indistinguishable distribution of the \CRSname, we also obtain a publicly verifiable non-interactive certified everlasting zero-knowledge argument for $\QMA$, with a classical certificate of deletion. The public verification algorithm remains unchanged. The computational soundness of this argument relies only on the hardness of $\LWE$ against quantum polynomial-time algorithms, independently of the security of $\io$.
\end{abstract}

%% file: 01-introduction.tex
\section{Introduction} \label{sec:intro}

Zero-knowledge proofs, introduced by Goldwasser, Micali and Rackoff \cite{GMR}, allow a prover to convince a verifier of the validity of a statement without revealing any additional information. One of the basic questions in the study of zero knowledge is how much interaction between the prover and the verifier is necessary. For $\NP$, we have known for over three decades that, given a common reference string (CRS), a \emph{single message} from the prover to the verifier suffices \cite{BFM,BDMP,FLS}.

The notion of \emph{non-interactive zero knowledge} (\NIZK) was introduced by Blum, Feldman and Micali \cite{BFM}. In the \CRSname model, a trusted party samples a string of bits and publishes it, independently of the statements to be proved. From this point on, any prover, given a statement and a witness for it, can generate a proof that can be verified by anyone. Moreover, the same \CRSname can be used to prove polynomially many statements, chosen adaptively based on the proofs generated so far \cite{FLS}.

\paragraph{Quantum Zero Knowledge.}
We ask whether the same holds for $\QMA$, the quantum analogue of $\NP$. The witness is now a quantum state. Both parties may perform quantum computations and the proof itself may be quantum. We require only the setup to remain classical.

Broadbent, Ji, Song and Watrous \cite{BJSW} showed that every statement in $\QMA$ can be proved in zero knowledge, interactively. A subsequent line of work studied the round complexity of zero knowledge for $\QMA$ \cite{BS,CM,CCLY,LST}. In particular, we now know that, if we settle for computational soundness, four messages suffice in the plain model \cite{CM}.

A single message suffices if we allow quantum preprocessing \cite{CVZ,MY,BKS}, or if the prover prepares a proof for a particular verifier who holds a secret key \cite{ACGH,Shm,bartusek2021round}. Despite considerable progress \cite{BG,Shm,BM,MY,BJRT,ST}, the problem of constructing publicly verifiable \NIZKs for $\QMA$ in the classical \CRSname model under well-studied cryptographic assumptions remained open, even for computational soundness.

\subsection{Our Results} \label{subsection:our_results}

We resolve this open problem. Moreover, our protocol achieves statistical soundness.

\begin{theorem}[Informal] \label{thm:main}
Assume sub-exponentially secure post-quantum $\io$ for classical circuits and the sub-exponential quantum hardness of $\LWE$ with a polynomial modulus-to-noise ratio. Then every problem in $\QMA$ has a publicly verifiable, statistically sound, adaptive multi-theorem \NIZK proof in the classical \CRSname model.
\end{theorem}

We highlight several features of our construction, which is given in Section \ref{sec:protocol}.
\begin{itemize}[itemsep=3pt,parsep=0pt]
    \item \textbf{A single copy of the witness.} The honest prover uses one copy of a witness accepted by the $\QMA$ verifier with overwhelming probability.

    \item \textbf{Adaptive multi-theorem zero knowledge.} Each statement and witness may depend on the \CRSname and all previous proofs. The witnesses may be entangled with the verifier's private memory (\thmref{thm:adaptive}).

    \item \textbf{Proof of knowledge.} We obtain a statistical proof of knowledge with negligible knowledge error. In particular, soundness is statistical even for adaptively chosen statements (\secref{sec:both}).
\end{itemize}

\paragraph{Our protocol.}
The prover prepares the history state of the $\QMA$ verification circuit on the given witness and applies a random encoding to it. The encoding information-theoretically hides the state. It sends (1) the encoded state, (2) an obfuscated classical circuit and (3) a non-interactive witness-indistinguishable proof of knowledge for the $\NP$ statement that the circuit is well-formed. The verifier uses the circuit to perform two tests on the encoded state, one in the computational basis and the other in the Hadamard basis. It alternates between the two tests, measuring only whether each test accepts.

To see where the difficulty in proving zero knowledge lies, observe that we can perfectly simulate each of the two parts of the proof separately. Indeed, the prover can generate the entire classical part (consisting of the obfuscated circuit and the $\NP$ proof) before even receiving the witness. The quantum part, averaged over the choice of encoding, is simply the maximally mixed state (this follows from using quantum one-time pad). What remains is to simulate their \emph{joint} distribution. We explain how to do this in \secref{sec:overview}.

\paragraph{Certified everlasting zero knowledge.}
Our second result concerns the security of our protocol against a verifier that becomes computationally unbounded after certifying the deletion of its proofs.

\begin{theorem}[Informal] \label{thm:everlasting-informal}
Assume sub-exponentially secure post-quantum $\io$ for classical circuits and the sub-exponential quantum hardness of $\LWE$ with a polynomial modulus-to-noise ratio. Then every problem in $\QMA$ has a publicly verifiable, non-interactive, adaptive multi-theorem certified everlasting zero-knowledge argument in the classical \CRSname model. Both the certificate of deletion and the prover's memory after sending the proof are classical.

Soundness relies only on the hardness of $\LWE$ against quantum polynomial-time algorithms.
\end{theorem}

We allow the verifier to interleave proof requests and certificates of deletion, learning immediately whether each certificate was accepted. The verifier's entire remaining view, replaced by $\bot$ if any proof lacks an accepted certificate, is statistically indistinguishable from its simulation (\secref{sec:certgame}, \secref{sec:composition}).

To obtain certified everlasting zero knowledge with a classical certificate of deletion, we change the distribution of a single string in the \CRSname from uniform to pseudorandom and append one quantum register to the prover's message. Public verification is unchanged (\figref{fig:deletion}). Interestingly, running the very same protocol with the original \CRSname distribution, we obtain statistical soundness and certified everlasting \emph{witness indistinguishability}.

Although the certificate of deletion is classical, in this construction the prover keeps a quantum register until it receives the certificate. This may require long-term quantum memory. We thus give a separate compiler that allows the prover to keep only classical information after sending the proof, at the cost of a longer proof and a more expensive deletion procedure (\secref{sec:classical-memory}).

\subsection{Related Work} \label{subsection:related_work}

\paragraph{Quantum preprocessing and designated verification.}
Coladangelo, Vidick and Zhang \cite{CVZ} constructed \NIZK arguments for $\QMA$ with a single-use quantum preprocessing. In addition to a classical \CRSname, the verifier sends the prover a single-use quantum state before learning the statement. Morimae and Yamakawa \cite{MY} obtained classical verification with quantum preprocessing. Bartusek, Khurana and Srinivasan \cite{BKS} considered a setup consisting of shared EPR pairs.

In the setting of designated verification, the verifier samples a pair of public and secret keys once, and publishes the public key. Then, any prover can send a non-interactive proof which is privately verifiable only by that verifier. Shmueli \cite{Shm} obtained multi-theorem designated-verifier \NIZK arguments for $\QMA$ with a fully classical setup. Bartusek, Coladangelo, Khurana and Ma \cite{bartusek2021round} gave a reusable designated-verifier argument in which the prover needs only one copy of the witness. Both works relied on LWE only.

\paragraph{Prior approaches to public verification.}
Bartusek and Malavolta \cite{BM} constructed \NIZK arguments for $\QMA$ in the classical \CRSname model in which even the proof is classical. They assume witness encryption for $\QMA$ with classical encryption. Their proposed instantiation of witness encryption uses a quantum random oracle.

Bartusek, Jawale, Raizes and Tomer \cite{BJRT} obtained an argument of knowledge in the quantum pseudorandom oracle model and a statistically sound proof of knowledge in the classical \CRSname model. Both achieve adaptive post-verified knowledge and non-adaptive computational zero knowledge.

For their construction in the classical \CRSname model, their proof of zero knowledge relies on an additional property of $\io$, which they call the \emph{evasive composability heuristic}. As they point out \cite{BJRT}, this property does not hold in generalb (see their Section 1). They require it only for the particular joint distribution of the encoded witness and the classical circuits generated by their prover. They explicitly asked whether the usual security guarantee of $\io$ suffices (see their Section 2.2). We explain how we avoid this heuristic in \secref{sec:overview}.

Mantri \cite{Mantri} constructed a publicly verifiable \NIZK argument of quantum knowledge for $\QMA$ in the quantum random oracle model with classical proofs and polynomially many copies of the witness. Spooner and Tromanhauser \cite{ST} showed that a generic Fiat--Shamir-like compiler for quantum proofs in the quantum random oracle model with sufficiently small errors would imply $\QMA=\BQP$.

\paragraph{Relevant information-theoretic results on quantum states and verification.}
Our construction builds on the two-basis history state of Ma and Natarajan \cite{MN}, the witness recovery procedure of Coladangelo, Vidick and Zhang \cite{CVZ} and the hidden subspaces of Aaronson and Christiano \cite{AC}. We combine Zhandry's subspace hiding technique \cite{Zha} with the sparse random trigger of Shmueli and Zhandry \cite{SZ} to hide several random subspaces simultaneously (\lemref{lem:hide}).

\paragraph{Certified everlasting zero knowledge.}
Hiroka, Morimae, Nishimaki and Yamakawa \cite{HMNY} studied interactive certified everlasting zero knowledge for $\QMA$ in the quantum random oracle model. Pappu \cite{Pappu} constructed certified everlasting \NIZK proofs for $\NP$ in the \CRSname model with statistical soundness and a quantum certificate of deletion. Pappu \cite[Section~2.7]{Pappu} asked whether one can extend the result to $\QMA$ and whether the certificate can be classical. We achieve both simultaneously at the cost of computational soundness. Interestingly, Pappu also suggested using quantum homomorphic encryption to obtain classical certificates of deletion. In our construction, we already obtain a classical certificate using quantum teleportation (\figref{fig:deletion}). We use verifiable homomorphic evaluation to eliminate the prover's quantum memory (\secref{sec:classical-memory}).

\subsection{Use of Artificial Intelligence (AI)}

\paragraph{Substantial AI Contribution.}
The author developed an earlier version of the publicly verifiable \NIZK protocol for $\QMA$ in the classical \CRSname model presented in this work, together with a complete proof of multi-theorem zero knowledge and a proof of statistical soundness that contained some unresolved gaps.

In subsequent interactions with OpenAI's ChatGPT and Codex (GPT-6), the AI proposed a considerably simpler protocol, completed the soundness proof and contributed to the proof of zero knowledge. The AI also developed, largely independently, the preliminary security analysis for the proof of knowledge. The author and the AI worked jointly on the results concerning certified everlasting zero knowledge, particularly on obtaining a classical certificate of deletion.

Throughout this process, the author directed the research, proposed modifications to the construction and security definitions, and identified difficulties in several of the proposed proofs. The AI drafted much of the manuscript, particularly Sections 6 and 7 and Appendix A, which the author subsequently revised.

%% file: 02-technical_overview.tex
\section{Technical Overview} \label{sec:overview}

In this section we explain the main ideas behind our construction and its proof of zero knowledge. We start with the approach of Bartusek, Jawale, Raizes and Tomer \cite{BJRT} and describe a difficulty they encounter. We then present our protocol and show how to simulate the quantum proofs of our protocol.

\subsection{The Challenge of Obfuscating Two Classical Tests on a Quantum State}

Consider a $\QMA$ verifier of the following form. Given $x$, the verifier samples a random string $r$ and, according to $x$ and $r$, decides which qubits of the witness to measure in the computational basis and which in the Hadamard basis. It then evaluates a classical predicate on the measurement outcomes.

Assume the prover encodes the witness using a secret key and sends the encoded state to the verifier. A natural idea is to also send an obfuscation of the circuit that decodes the witness and runs the verifier. The problem is that we would have to obfuscate a \emph{quantum} circuit.

Bartusek et al.~\cite{BJRT} make use of the special form of the verifier to reverse the order of decoding and measuring. Assume we could first measure the encoded witness in the bases specified by $r$ and only then use the key to decode the measurement outcomes. It would now suffice to obfuscate a \emph{classical} circuit that decodes the outcomes, evaluates the predicate and outputs a single bit.

For this purpose they use the coset state authentication scheme of Bartusek, Brakerski and Vaikuntanathan \cite{BBV}. Each witness qubit is encoded into a block of qubits. To measure a qubit in either basis, we measure all the qubits of its block in that basis. Given the key, a classical algorithm decodes the resulting string into a single bit, which is in turn the logical measurement result.

Very roughly, the prover in \cite{BJRT} sends the encoded witness, obfuscated classical circuits for checking the encoding and performing the above test, and an $\NP$ proof that the circuits were generated honestly. Let us focus on simulating the state and the obfuscated circuits together.

\lead{Simulating one measurement}
Fix $r$ and consider that the prover obfuscates the test only for this choice of $r$. If the test accepts the witness with overwhelming probability, Bartusek et al.~\cite[Section~5]{BJRT} show that we can replace the witness by the all-zero state and the predicate by one that always accepts, keeping the checks on the encoding. This gives a simulation for a single measurement choice.

One step in their proof is particularly relevant to us. Expand the witness in the basis specified by $r$. For simplicity, assume the test accepts with probability one. Then \emph{every term} in this expansion is accepted. This allows one to argue about the encoding of one basis state at a time.

\lead{Two choices of measurements}
We cannot simply let the prover choose $r$ and obfuscate the test for this particular $r$, due to soundness. Even on a \noinst instance, for each $r$ there may be a different state that passes the corresponding test. In \cite{BJRT} the verifier chooses $r$ after receiving the proof. Thus the prover gives it an obfuscated circuit taking $r$ as input.

We next explain why the simulation argument for a fixed $r$ does not immediately extend to this setting. In fact, the difficulty arises already when $r$ is a single bit, so, two choices are already nontrivial.

Fix $x$. Denote by $f_r$ the classical predicate evaluated on the measurement outcomes and by $M_r$ the entire test, i.e., measuring the witness in the bases specified by $r$ and evaluating $f_r$ on the outcomes. Thus, on an encoded witness, the verifier performs the measurements and the obfuscated circuit checks the encoding, decodes the outcomes and evaluates $f_r$.

Suppose the witness passes both $M_0$ and $M_1$ with certainty. A natural approach is to apply the simulation argument twice, first replacing $f_0$ by the predicate that always accepts and then doing the same for $f_1$.

As observed in \cite[Section~2.2]{BJRT}, we encounter a difficulty already in the first step. Recall that we expand the witness in the basis specified by $r=0$ and argue about each term separately. While every term passes $M_0$, we have no such guarantee for $M_1$. Moreover, the verifier can still choose $r=1$ and perform $M_1$ throughout this argument.

Consider the following example, in which even the two classical predicates are identical. The verifier receives two qubits and measures both in the computational basis if $r=0$ and both in the Hadamard basis if $r=1$. In either case it rejects if and only if the outcome is $00$. We call these the $Z$ and $X$ tests, respectively.

The state
$$
    \ket{\psi}=\frac{\ket{01}+\ket{10}-2\ket{11}}{\sqrt{6}}
    \enspace
$$
passes both tests with certainty. Indeed, the amplitude of $00$ after applying $\HH{2}$ is proportional to $1+1-2=0$.

However, \emph{every term} in the displayed expansion fails the $X$ test with probability $1/4$. Thus, simply by performing the $X$ test, the verifier can distinguish the encoding of $\ket{\psi}$ from the encoding of $\ket{\psi}$ measured in the computational basis with advantage $1/4$. Expanding in the Hadamard basis gives us exactly the same problem with the $Z$ test, since $\HH{2}\ket{\psi}=\ket{\psi}$. This breaks the argument for zero knowledge.

To go from simulating a single test to simulating a circuit taking $r$ as input, BJRT invoke an additional assumption on $\io$, which they call the \emph{evasive composability heuristic} \cite[Claim~9.4 and the discussion following its proof]{BJRT}.

Our starting point is that there are other ways of writing $\ket{\psi}$. For instance,
$$
    \ket{\psi}=\frac{1}{\sqrt{3}}\left(
        \ket{-}\ket{1}+\ket{1}\ket{-}\right)
    \enspace .
$$
Now \emph{both} terms pass \emph{both} tests. Indeed, in the first term the second qubit guarantees that we pass the $Z$ test and the first guarantees that we pass the $X$ test. The roles of the two qubits are reversed in the second term.

\subsection{Our Protocol and Its Simulator}

We first explain why we can restrict ourselves to precisely the two measurement choices in our example, even though we would like to handle arbitrary $\QMA$ computations.

Ma and Natarajan \cite{MN} encode the computation of a $\QMA_1$ verifier into a \emph{history state}
$$
    \ket{\histState}=\frac{1}{\sqrt{\numTimes}}
    \sum_{t=0}^{\numTimes-1}
        \ket{\widehat t}\ket{\psi_t} \enspace ,
$$
where $\ket{\widehat t}$ encodes the time $t$ and $\ket{\psi_t}$ is the state of the computation at that time. To check the history they give two classical predicates, one evaluated on the outcome of measuring all the qubits in the computational basis and the other on the outcome of measuring all the qubits in the Hadamard basis.

In fact, both predicates are $6$-\CNFs. Thus, whereas in our example we checked a single clause $z_1\lor z_2$ in either basis, here we check a collection of clauses in each basis, and the two collections may differ.

We extend their construction to $\QMA$ verifiers with real acceptance operators (\lemref{lem:history}), and it is easy to show that every problem in $\QMA$ admits such a verifier (\secref{subsection:witnesses}). Denote the two predicates by $\cnfZ$ and $\cnfX$, respectively. For now, assume that the honest history passes both tests with certainty.

\lead{Encoding the history}
In \cite{BJRT} two different qubits may be measured in different bases in the same test. In our case, each test uses a single basis. This allows us to encode the entire history at once.

The prover prepares $\ket{\histState}$ by running the computation for a number of steps controlled by the clock, using one copy of the witness. It appends some $\ket{0}$ and $\ket{+}$ qubits, applies a uniformly random invertible linear transformation $\matM$ over $\Fq$ and then a quantum one-time pad $X^{\vecA}Z^{\vecB}$.

In either basis this encoding simply permutes the basis vectors, up to phases. More precisely, the permutations of the measurement outcomes are
$$
\begin{aligned}
    Z\colon\ \vecU &\longmapsto
    \matM\cdot\vecU+\vecA \enspace ,\\
    X\colon\ \vecU &\longmapsto
    \matM^{-\trans}\cdot\vecU+\vecB \enspace .
\end{aligned}
$$
The prover sends the encoded state and an obfuscation $\obfTest$ of a classical circuit that, given a basis and a measurement outcome, inverts the corresponding permutation and checks $\cnfZ$ or $\cnfX$ on the history. It also checks that the appended zero qubits read zero in the $Z$ test and that the appended plus qubits read zero in the $X$ test.

A dishonest prover could send a circuit that always accepts. We therefore require a classical proof of knowledge of an encoding key and obfuscation coins consistent with $\obfTest$. We will return to the precise statement being proved when we describe the simulator.

\lead{Verifying a single copy}
The verifier alternates between the two tests, starting with the $X$ test. In each test it evaluates $\obfTest$ coherently, uncomputes its workspace and measures only the answer. To see why this suffices for soundness, assume we extracted an encoding key from the classical proof. We can now analyze verification on an arbitrary state in the original coordinates. Upon passing either test, the remaining state passes that test with certainty. On a \noinst instance, \lemref{lem:history} guarantees that any such state fails the \emph{other} test with inverse polynomial probability. Thus, every time we switch tests we have an inverse polynomial probability of rejecting, even conditioned on having accepted so far.

For knowledge extraction we are interested in the state left over after verification. We know that it passes the last test with certainty. Interestingly, as we alternate between the two tests, the probability of passing the next test, conditioned on having passed all previous tests, can only increase from the first switch onwards \cite{Liu}. Thus, if the probability of passing the first test and $\numSwitches$ subsequent tests is $p>0$, the conditional probability of passing one more test is at least $p^{1/\numSwitches}$.

In particular, even if a dishonest prover convinces the verifier with only noticeable probability, upon acceptance we are left with a state that passes \emph{both} tests with high probability. In \lemref{lem:alternating} we show that this suffices to recover a witness by measuring the clock and undoing the computation up to the observed time, following Coladangelo, Vidick and Zhang \cite{CVZ}.

\lead{Simulating the state and the circuit}
We now turn to simulating the encoded state and $\obfTest$ jointly. Let us first sample the state and use its description to construct a circuit that accepts it in both bases.

Recall our state $\ket{\psi}$ from earlier. We expressed it as a linear combination of $\ket{-}\ket{1}$ and $\ket{1}\ket{-}$. Consider first the encoding of
$$
    \ket{-}\ket{1}=\frac{\ket{01}-\ket{11}}{\sqrt{2}}
    \enspace .
$$
Its computational support is an affine line and the sign of each term is determined by the first bit. Appending a plus qubit increases the dimension of the support by one, whereas appending a zero qubit leaves it unchanged. Thus, appending $\halfLen-1$ qubits of each kind gives us a uniform superposition over a $\halfLen$-dimensional affine subspace of $\Fq^{2\halfLen}$, up to a linear phase.

The random invertible transformation maps the underlying linear subspace to a uniformly random $\halfLen$-dimensional subspace $S$. The quantum one-time pad randomizes the shift and the phase. Consequently, up to a global phase, we obtain a uniformly random \emph{coset state}
$$
    X^{\vecA}Z^{\vecB}\ket{S}
    =\frac{1}{\sqrt{|S|}}\sum_{\vecZ\in S}
        (-1)^{\vecB\cdot\vecZ}\ket{\vecA+\vecZ}
    \enspace ,
$$
where $\vecA,\vecB\in\Fq^{2\halfLen}$ are independent and uniform.

Interestingly, we would have obtained exactly the same distribution had we started with $\ket{1}\ket{-}$. In fact, the only property we used is that after padding we have a uniform superposition over an affine subspace of dimension $\halfLen$ on $2\halfLen$ qubits, up to a linear phase.

Now, given $S,\vecA,\vecB$, we know precisely which measurement outcomes are possible in \emph{either} basis. The computational support is $\vecA+S$ and the Hadamard support is $\vecB+S^\perp$. Moreover, since the state passes both tests with certainty, we know the answer of the real circuit on every one of these outcomes.

Our simulator simply obfuscates a circuit that accepts these outcomes and rejects everything else. These are precisely the two coset membership tests used in the verification of quantum money from hidden subspaces \cite{AC}.

\lead{Hiding the extra accepting inputs}
We have managed to perfectly simulate the state. As for the circuit, we know that the real and simulated circuits agree on every possible outcome of measuring the state in either basis. However, the verifier is free to evaluate the circuit on \emph{any} input of its choice.

Consider again the encoding of $\ket{-}\ket{1}$. The outcome $10$ passes the $Z$ test but never occurs when measuring this state. Thus, on the encoding of $10$ with correct padding, the real circuit accepts and the simulated circuit rejects. In fact, since each of the $\halfLen-1$ appended plus qubits can take either value, we already have $2^{\halfLen-1}$ inputs on which the circuits disagree.

To hide these disagreements we use the sparse random trigger of Shmueli and Zhandry \cite[Lemma~17]{SZ}. Roughly, suppose we add to a circuit a branch that is executed only if a function of the input equals a secret uniform string $\vecT$. Provided the rest of the circuit and the auxiliary information are independent of $\vecT$, we can hide the addition of this branch using $\io$ and $\LWE$ (\lemref{lem:trigger}).

Thus, it would be quite convenient if, given the description of the simulated state, we could compute the \emph{same} long random string from \emph{any} input on which the two circuits disagree.

Let us first consider the $Z$ test. Before encoding, the computational support of the padded state consists of precisely the strings in which the second bit is one and the $\halfLen-1$ appended zero qubits are zero. Dropping the requirement that the second bit be one gives us all the strings passing the padding check. In other words, we obtain the latter set by taking the support and adding a copy of it translated by the second unit vector.

Since the encoding acts as an invertible affine transformation on computational basis outcomes, after encoding we still have two translates of the same linear subspace $S$. One is the support $\vecA+S$ and the other contains \emph{all} the extra accepting inputs.

Now, given $S$ and $\vecA$, it is easy to compute a function $L_Z$ that takes a distinct value on each coset of $S$. Simply write down $\halfLen$ independent parity checks specifying $\vecA+S$ and output a string indicating which checks fail. On the support we get $0^{\halfLen}$ and on every extra accepting input we get the same nonzero string $\vecT_Z$.

The same argument in the Hadamard basis gives us a function $L_X$ and a string $\vecT_X$. Interestingly, although the two strings are determined by the same encoding key, even after fixing the coset state they are independent uniformly random nonzero strings. Moreover, given the coset state and the two strings, we can efficiently sample the encoding key from the corresponding conditional distribution (\secref{sec:coherence}).

In our example, dropping all requirements other than the padding check freed exactly one bit. Had we freed $k$ bits, we would have obtained $2^k$ cosets of $S$, and the possible outputs of $L_Z$ on strings passing the padding check would form a uniformly random $k$-dimensional subspace. The same holds for $L_X$, possibly with a different dimension.

A disagreement reveals a nonzero point in \emph{one} of the two subspaces, whereas reconstructing the encoding key may require \emph{both}.

View bit strings as polynomials over $\Fq$ and denote polynomial multiplication by $*$. Consider the subspace
$$
    \{(\vecZ,\vecT*\vecZ):\vecZ\in\Fq^k\}
    \enspace .
$$
Clearly, this is a $k$-dimensional subspace. Moreover, given any nonzero point in it, we can recover $\vecT$ by dividing the second polynomial by the first.

To obtain a uniformly random subspace, we pad with zeros to the desired length and apply a uniformly random invertible linear transformation. We do this independently for the two subspaces, using the \emph{same} $\vecT$. Even for fixed $\vecT$, the two subspaces are independent and uniform.

We can now hardwire both transformations and the coins for sampling the rest of the encoding key into the circuit. On input $\vecW$, compute $L_Z(\vecW)$ or $L_X(\vecW)$, depending on the requested basis, undo the corresponding transformation and attempt the division.

Interestingly, we can do so without knowing whether the point belongs to the corresponding subspace! Indeed, whenever the two circuits disagree, we are guaranteed to recover $\vecT$. If the division yields $\vecT$, use the quotient to reconstruct both subspaces and the encoding key, and run the real test. Otherwise, run the simulator's test.

This circuit agrees everywhere with the real circuit, and the only use of the hardwired $\vecT$ is in the equality check. We can therefore switch to this circuit by $\io$ and then remove the additional branch using the sparse random trigger. We formalize this variant of subspace hiding \cite{Zha} in \lemref{lem:hide}.

This completes the simulation argument for a coset state passing both tests with certainty (\lemref{lem:one}).

\subsection{From Coset States to Arbitrary Histories}

Let us recall where we stand. We have already described our simulator for the quantum state and the obfuscated circuit. It samples a uniformly random coset state and obfuscates the two corresponding coset membership tests. We have also shown that this simulator works for the encoding of a coset state passing both tests with certainty.

In particular, in our two-qubit example, we know how to simulate the encoding of either $\ket{-}\ket{1}$ or $\ket{1}\ket{-}$ together with the obfuscated circuit. We have yet to show that we can simulate even their superposition $\ket{\psi}$.

To extend this approach to arbitrary histories, we have to address two difficulties.
\begin{enumerate}
    \item We would like to express the history as a linear combination of coset states, each passing both tests with certainty.
    \item We have to show that our simulation argument for the individual terms extends to their superposition.
\end{enumerate}

Let us start with the first difficulty. Unfortunately, the fact that a state passes both tests with certainty does not guarantee the existence of such an expansion, even on four qubits.

Let the $Z$ test accept precisely the strings of Hamming weight one and the $X$ test reject precisely the strings of Hamming weight two. We claim that, up to a global phase, the only state passing both tests with certainty is
$$
    \ket{W}=\frac{1}{2}\left(
        \ket{1000}+\ket{0100}+\ket{0010}+\ket{0001}
    \right) \enspace .
$$
Indeed, denote the four unit vectors by $\vecE_1,\ldots,\vecE_4$. Any state passing the $Z$ test with certainty has the form $\sum_{i=1}^4\alpha_i\ket{\vecE_i}$. For the $X$ test to accept with certainty, the amplitude of $\ket{\vecE_i+\vecE_j}$ after applying $\HH{4}$ must vanish for every $i\ne j$. Equivalently,
$$
    \alpha_i+\alpha_j=\frac{1}{2}\sum_{k=1}^4\alpha_k
    \enspace .
$$
This holds for every pair if and only if all four amplitudes are equal. However, the four unit vectors do not form an affine subspace. Indeed, the sum of the four points of any affine plane over $\Fq$ is zero, whereas the sum of the four unit vectors is $1111$. Thus \emph{no} coset state passes both tests with certainty. Appending zero and plus qubits does not help either, since the padding checks force these qubits to be in precisely their prescribed states.

Our main idea is to \emph{relax the two tests} in the proof of zero knowledge. We would like the same two relaxed tests to accept every term in an expansion of the padded history into coset states. At the same time, we have to hide the change to the obfuscated circuit from a verifier who also gets the encoded history.

\lead{Returning to the two-qubit example}
We next explain how to obtain such a relaxation. Although in our two-qubit example we have already found a suitable expansion without relaxing either test, we will now derive a different expansion for $\ket{\psi}$ using a method that generalizes to arbitrary histories. Expand it in the Hadamard basis. Each term $\HH{2}\ket{\vecY}$, for $\vecY\ne 00$, passes the $X$ test. Its only problem is that it has nonzero amplitude on $00$ in the computational basis. These amplitudes cancel in the sum.

Append a plus qubit and denote its computational basis outcome by $b$. We now have two outcomes on which the amplitudes cancel, $(00,0)$ and $(00,1)$. Suppose we could arrange for all the cancellation to take place on $(00,0)$. We could then allow $00$ in the $Z$ test only when $b=0$. With a long block in place of a single bit, this would amount to allowing just one out of exponentially many values of the block.

Here it is useful to go back to the computational basis. Since $\ket{\psi}$ has zero amplitude on $00$, we are free to choose what bit to append to $00$. We would like this bit to be zero, while on each of $01,10,11$ we would like to obtain a plus qubit.

To this end, consider a uniformly random parity of the two bits. It is always zero on $00$ and uniform on each of $01,10,11$. Thus, writing
$$
    V_{\vecR}\ket{\vecZ}=\ket{\vecZ,\vecR\cdot\vecZ}
    \enspace ,
$$
for $\vecR\in\Fq^2$, we have
$$
    \ket{\psi}\ket{+}=\sqrt{2}\,\E_{\vecR}V_{\vecR}\ket{\psi}
    \enspace ,
$$
since for every $\vecZ$ in the computational support of $\ket{\psi}$ the average of the \emph{vectors} $\ket{\vecR\cdot\vecZ}$ is $(\ket{0}+\ket{1})/2$.

We used the computational basis to establish this identity. We are now free to expand $\ket{\psi}$ on the right-hand side in the \emph{Hadamard basis}. For each $\vecR$ and $\vecY\ne 00$ we obtain a multiple of
$$
    \ket{\fitState_{\vecR,\vecY}}
    =V_{\vecR}\HH{2}\ket{\vecY}
    =\frac{1}{2}\sum_{\vecZ\in\Fq^2}
      (-1)^{\vecY\cdot\vecZ}
      \ket{\vecZ,\vecR\cdot\vecZ} \enspace .
$$
This is a coset state supported on the graph of a linear map. As intended, every such state passes the relaxed $Z$ test.

There is a price for writing down the parity. The appended qubit was originally $\ket{+}$, so the $X$ test required its Hadamard basis outcome $v$ to be zero. Now
$$
    \HH{3}\ket{\fitState_{\vecR,\vecY}}
    =\frac{\ket{\vecY,0}+\ket{\vecY+\vecR,1}}{\sqrt{2}}
    \enspace .
$$
When $v=1$ we may even get $00$ on the first two qubits, as happens when $\vecR=\vecY$ (\figref{fig:affine}). However, whenever $v=0$ we recover precisely $\vecY$. We therefore check the original predicate when $v=0$ and accept outright when $v=1$.

Thus \emph{every term} passes \emph{both} relaxed tests with certainty. Moreover, the tests are the same for all choices of $\vecR$ and $\vecY$.

\begin{figure}[htbp]
\centering
\includegraphics[width=\drawingwidth]{figures/amplitudes.pdf}
\caption{Amplitudes of $\ket{\fitState_{11,11}}$ in the two bases.
Blank entries are zero. The shaded entries account for the entire
rejection probability of the original tests, $1/4$ and $1/2$, respectively.}
\label{fig:affine}
\end{figure}

\lead{From one clause to a \CNF}
Recall that in our example the $Z$ test checks the clause $z_1\lor z_2$. To get the same argument to work for an arbitrary clause, simply take a random parity of its \emph{literals}. On a violating assignment all the literals are zero, so the parity is zero. On a satisfying assignment at least one literal is one, so the parity is uniform. Since negation amounts to adding one over $\Fq$, the resulting function is affine.

For each clause of $\cnfZ$ we append a block of $\innerLen$ plus qubits. In the expansion, for each bit of the block we choose an independent random parity of the literals of the clause. Thus, on every satisfying assignment of $\cnfZ$, all the blocks together are uniform and the same averaging argument applies.

We relax the $Z$ test by allowing each clause to fail if its block is zero. In the $X$ test we check $\cnfX$ only when all the blocks read zero. Indeed, projecting the blocks onto plus qubits erases the values we appended, since $\braket{+}{0}=\braket{+}{1}$. This leaves precisely the Hadamard basis vector we started with, up to normalization.

If the history has $\histLen$ qubits and the blocks have $\blockBits$ qubits in total, each term is supported on the graph of an affine map from $\Fq^{\histLen}$ to $\Fq^{\blockBits}$. To bring the dimension of the graph up to $\halfLen$ and the number of qubits to $2\halfLen$, we append $\halfLen-\histLen$ more plus qubits and $\halfLen-\blockBits$ zero qubits. We call these the \emph{outer padding}. We never relax their checks.

We can now dispense with the assumption of perfect acceptance. For the histories of \lemref{lem:history}, the $X$ test always accepts and the only clause of $\cnfZ$ that can fail is the one checking the output. Thus, even on a rejecting string, just one block is forced to zero instead of being uniform. In \lemref{lem:graphs} we show that if the output clause fails with probability $\histReject$, the squared norm of the error in the expansion is exactly $(2^{\innerLen}-1)\histReject$. In particular, we can choose how much to amplify the computation before knowing how many clauses the amplification will introduce.

\lead{Hiding the relaxation}
We have thus obtained the desired expansion, albeit for the relaxed tests. Recall, however, that the honest prover obfuscates the \emph{original} tests. Our next goal is to argue that we can replace the original tests by the relaxed ones in the obfuscation, leaving the encoded history untouched.

Consider first the $X$ test. Originally, all the plus qubits had to read zero. We now accept \emph{any} nonzero string on the blocks regardless of the outcome on the history, provided the remaining plus qubits read zero.

We have considerable freedom in choosing which qubits form the blocks. Indeed, any invertible linear transformation on all the plus qubits fixes their joint state and preserves both original tests. The $Z$ test ignores these qubits and the $X$ test checks that they all read zero.

Choose such a transformation uniformly at random and use the last $\blockBits$ coordinates for the blocks. In the original Hadamard coordinates, the newly allowed strings on the plus qubits are precisely the nonzero points of a uniformly random $\blockBits$-dimensional subspace. Given the original encoding key, every disagreement reveals a nonzero point in this subspace. Thus \lemref{lem:hide} applies, since the original key, state and circuit are independent of the subspace. Had we relaxed the $Z$ test first, the circuit would already depend on our choice of blocks.

For the $Z$ test we would like to use the sparse random trigger. The exceptional value of each block, however, is the all-zero string. We first allow a clause to fail if its block equals a secret uniform $\innerLen$-bit string $\vecT$, the same for all clauses. At every disagreement, \emph{all} violated clauses have their blocks equal to $\vecT$. Thus the block of the first violated clause gives us a guess for $\vecT$ which, if correct, we can use to check all the clauses.

Finally, adding $\vecT$ to every block turns the exceptional value into zero. This translation also fixes the plus state. We absorb both changes of coordinates into the uniformly random encoding key, obtaining precisely the two relaxed tests above (\secref{sec:relax}).

\lead{Interference between graphs}
We can now return to the second difficulty we mentioned at the beginning of this subsection. We have expressed the padded history, up to negligible error, as a linear combination of coset states, each passing both relaxed tests with certainty. Moreover, we have justified replacing the original tests by the relaxed ones.

Thus, by the simulation argument of the previous subsection, we can simulate the encoding of \emph{each term} together with the relaxed circuit. It remains to show that the very same simulator works for their \emph{superposition}. It is tempting to conclude by linearity.

Consider again the outcome $(00,0)$ in our two-qubit example. It occurs with probability $1/4$ in \emph{every} graph state and with probability zero in $\ket{\psi}\ket{+}$. Thus a test for $(00,0)$ and a test that accepts with probability $1/4$ independently of its input agree on every term and disagree on their superposition.

Fix a distinguisher and omit its reference register for simplicity. Let $\effectGap$ be the difference between its acceptance operators in the relaxed and simulated experiments, averaged over the coins and expressed in the unencoded coordinates. Since the relaxed tests are the same for every graph, so is $\effectGap$.

For each graph state $\ket{\fitState}$ we have bounded $\abs{\bra{\fitState}\effectGap\ket{\fitState}}$. To handle their superposition we also have to account for terms of the form $\bra{\fitState'}\effectGap\ket{\fitState}$ for different graphs. In fact, it would suffice to bound $\norm{\effectGap\ket{\fitState}}$. We are missing precisely the component of $\effectGap\ket{\fitState}$ orthogonal to $\ket{\fitState}$.

Here we use a second consequence of subspace hiding. Recall that any outcome outside the support of the encoded graph that passes the outer padding check gives us a nonzero point in one of the two hidden subspaces. Given the embedding coins, such a point reveals the secret trigger. The sparse random trigger also guarantees that it is hard to predict this string. Thus, even given the encoded graph and the relaxed obfuscation, it is hard to find any such outcome (\lemref{lem:one}).

This restricts how the distinguisher can change the state. Indeed, in suitable coordinates the encoded graph is a tensor product of zero and plus qubits. Its two support checks test the zero qubits and the plus qubits, respectively. They commute and the only state passing both is the encoded graph itself. Thus, given a correctly padded state orthogonal to the encoded graph, measuring in a uniformly random basis gives us the desired outcome with probability at least $1/2$.

To apply this observation, run the distinguisher coherently, project onto acceptance, undo the distinguisher and check that its workspace is back to zero. The unnormalized output on success is precisely the acceptance operator applied to the physical input. On success, measure the output in a uniformly random basis and report the outcome. By \lemref{lem:leaving}, the probability of finding the desired outcome is at least half the squared norm of the correctly padded component orthogonal to the encoded graph. This bounds the missing component after averaging, since the simulator ignores the input and hence contributes nothing in the orthogonal direction (\lemref{lem:column}).

We can now apply linearity to the \emph{vectors} $\effectGap\ket{\fitState}$. In particular, we only have to expand the history once. The sum of the absolute values of the coefficients is at most $2^{(\histLen+\blockBits)/2}$. We choose the amount of outer padding and the security parameter of $\io$ \emph{after} fixing $\histLen$ and $\blockBits$, making the error for one graph small enough to absorb this exponential loss (\secref{sec:parameters}). The simulator never computes the expansion.

\lead{Simulating the entire proof}
Recall that the prover also has to prove knowledge of an encoding key and obfuscation coins consistent with $\obfTest$. The simulator's circuit simply checks membership in two cosets. There may be no such key.

Following the FLS paradigm \cite{FLS}, we give the prover a second way to certify its circuit. The \CRSname contains a string $\prgOutput$. The prover gives a classical witness-indistinguishable proof of knowledge of either the encoding key and coins as above, or a preimage of $\prgOutput$ under a length-doubling pseudorandom generator (\secref{sec:certificate}).

In the \uniformMode we sample $\prgOutput$ uniformly, so with overwhelming probability it has no preimage. The simulator samples $\prgOutput$ using the generator and keeps the seed. We call this the \prgMode.

To prove adaptive multi-theorem zero knowledge we first switch the \CRSname to the \prgMode, still answering every request honestly. We then replace the replies in reverse order. In each reply we switch witnesses in the classical proof while the circuit is still honestly generated, so both witnesses are valid. We can now replace the encoded state and the obfuscated circuit together, since the same seed certifies either circuit.

The reason for working backwards is that we have no guarantee on the quality of a witness chosen after seeing a simulated proof. By always replacing the \emph{last} honest reply, we ensure that the adversary chose the corresponding witness having seen only honest replies (\thmref{thm:adaptive}).

%% file: 03-preliminaries.tex
\section{Preliminaries} \label{section:preliminaries}

We first specify the requirements on the $\QMA$ verifier and the witnesses we extract. We then describe the cryptographic tools we use to obfuscate the two tests and to certify the resulting circuit.

\lead{Conventions}
We denote the security parameter by $\secparam$ and a negligible function of $\secparam$ by $\negfun$. We write \PPT and \QPT for probabilistic and quantum polynomial time, respectively, and $M(x;r)$ for the output of a classical algorithm $M$ on input $x$ and random tape $r$. Setup takes only $1^{\secparam}$ as input. We fix polynomial bounds on statement lengths and on the number of requests only for the analysis.

The honest algorithms are uniform. Unless stated otherwise, a \QPT adversary is a nonuniform family of polynomial-size quantum circuits with a single copy of polynomial-size quantum advice, independent of the fresh randomness of the experiment. Its auxiliary input may be entangled with the witnesses.

Classical messages are measured in the computational basis. In our main protocol the verifier receives a classical description of the circuit and evaluates it coherently. For certified everlasting zero knowledge (\secref{sec:deletion}), the prover sends both the circuit description and the $\NP$ proof coherently. Statements and session identifiers are always classical.

\lead{Notation}
We identify $\bitstrings{m}$ with $\Fq^m$, write $\vecA\cdot\vecB$ for the inner product over $\Fq$ and denote the group of invertible binary $m\times m$ matrices by $\GL_m(\Fq)$. We write $X^{\vecA}Z^{\vecB}$ for $\bigotimes_{i=1}^m X^{a_i}Z^{b_i}$, where $X$ and $Z$ are the Pauli matrices, and $\HH{m}$ for the Hadamard transform on $m$ qubits. We use $\norm{\cdot}$ for the Euclidean norm of a vector or the operator norm of a matrix, and $\frac{1}{2}\norm{\rho-\sigma}_1$ for trace distance.

For a Boolean predicate $f$ on $m$ bits, let
$$
    \diag(f)=\sum_{\vecZ\in\bitstrings{m}} f(\vecZ)\ketbra{\vecZ}{\vecZ} \enspace .
$$
We test $f$ by computing it coherently and measuring only the answer. The acceptance projector is $\diag(f)$ in the computational basis and $\HH{m}\cdot\diag(f)\cdot\HH{m}$ in the Hadamard basis.

More generally, the \emph{acceptance operator} (or \emph{effect}) of a binary test is the operator $0\preceq T\preceq\id$ such that the test accepts $\rho$ with probability $\tr(T\cdot\rho)$. We omit identity operators on registers on which a test does not act.

\subsection{Quantum Witnesses} \label{subsection:witnesses}

The honest prover uses one copy of a witness accepted with overwhelming probability. The usual completeness guarantee of $2/3$ does not ensure that such a witness exists on every \yesinst instance. We can, however, amplify the verifier in place \cite{MW} without increasing the witness size.

Fix a uniform family of $\QMA$ verifiers with negligible completeness error and soundness error at most $1/3$. For a statement $x$, let $\witnessop{x}=\witnessop{\secparam,x}$ be the acceptance operator on the witness register $W$. The \emph{quality} of $\rho_W$ is its acceptance probability $\tr(\witnessop{x}\cdot\rho_W)$, measured before the additional amplification used to construct the history state (\appref{app:history}).

\lead{Real acceptance operators}
The two tests of \lemref{lem:history} require that $\witnessop{x}$ be real in the computational basis. The witness itself may be complex. Every problem in $\QMA$ admits such a verifier. Indeed, given a verifier with acceptance operator $M$, replace each gate $U$ by
$$
    \realpart(U)\otimes\id+\imagpart(U)\otimes XZ
    \enspace ,
$$
using a single additional witness qubit shared by all gates \cite{McKague}. Since $\ket{\pm i}=(\ket{0}\pm i\ket{1})/\sqrt{2}$ are eigenvectors of $XZ$ with eigenvalues $\mp i$, the resulting acceptance operator is
$$
    M\otimes\ketbra{-i}{-i}+\overline{M}\otimes\ketbra{+i}{+i}
    \enspace .
$$
This operator is real and has the same largest eigenvalue as $M$, so the transformation preserves completeness and soundness. Given a witness for the original verifier, the honest prover can simply append $\ket{-i}$. Our extraction guarantee is for the verifier with the real acceptance operator.

\lead{Extraction error}
For a quality threshold $\theta$, the \emph{extraction error} (the knowledge error in \secref{subsection:our_results}) is the probability that the verifier accepts and the extracted witness has quality below $\theta$ (\secref{sec:both}). Thus, if the prover succeeds with probability $p$ and the extraction error is at most $\varepsilon$, we extract a witness of quality at least $\theta$ with probability at least $p-\varepsilon$.

We take $\theta=2/3$ for concreteness. In \appref{app:quality} we make $1-\theta$ as small as any inverse polynomial while keeping the extraction error negligible and using a single copy of the witness.

\lead{Highly accepting witnesses}
Let $\witnessproj=\indic_{[7/8,1]}(\witnessop{x})$ project onto the span of the eigenvectors of $\witnessop{x}$ with eigenvalue at least $7/8$. For witnesses supported on this subspace, \lemref{lem:history} guarantees that the history passes both tests with high probability. For completeness and zero knowledge we also have to consider witnesses that have some weight outside this subspace. Since the verifier rejects with probability at least $1/8$ on the orthogonal complement, a witness $\rho_W$ with rejection probability $\witReject=1-\tr(\witnessop{x}\cdot\rho_W)$ satisfies
$$
    \tr((\id-\witnessproj)\cdot\rho_W)\le 8\witReject \enspace .
$$

\subsection{Cryptographic Preliminaries} \label{sec:assumptions}

To hide the extra accepting inputs of the real circuit (\secref{sec:overview}) we use indistinguishability obfuscation ($\io$) and Learning With Errors ($\LWE$). To certify the circuit we use a pseudorandom generator and a witness-indistinguishable proof of knowledge for $\NP$ (\secref{sec:certificate}). All these primitives are classical.

\lead{Distinguishing advantage}\label{sec:losses}
We write $X\approx_e Y$ if every distinguisher $D$ under consideration has advantage
$$
    \left|\Pr[D(X)=1]-\Pr[D(Y)=1]\right|\le e \enspace .
$$
For search we use the probability of success. We write $\pospart{z}=\max\{z,0\}$.

\lead{Assumptions}
The expansion of the history state in \secref{sec:overview} may have exponentially many terms. We give explicit bounds for a single term (\secref{sec:coherence}) so that we can choose the parameters to absorb this loss (\secref{sec:parameters}).

For \thmref{thm:main} we assume sub-exponential quantum hardness of decisional $\LWE$ with a polynomial modulus-to-noise ratio and sub-exponential quantum security of $\io$ for classical circuits. For each $P\in\{\LWE,\io\}$, fix a positive rational lower bound $\alpha_P\le 1$ on its hardness exponent. At security parameter $a$ we assume advantage at most $2^{-a^{\alpha_P}}$ against quantum circuits of size at most $2^{a^{\alpha_P}}$, for all sufficiently large $a$. For the remaining primitives security against \QPT adversaries suffices.

\lead{Reduction losses}
We write $\errIO$ and $\errLWE$ for the largest advantages of the $\io$ and $\LWE$ distinguishers in a given reduction. We fix the hybrid index and the sign of the gap nonuniformly, so a single copy of the advice suffices. The circuit size includes the advice and the cost of simulating the experiment. By recording intermediate measurement outcomes, we can run a test of size $T$ coherently and undo it at cost $O(T)$.

\lead{Implementation errors}
We state bounds for ideal operations. To account for implementation errors we sum the worst-case trace distances between the actual and ideal outputs, allowing an arbitrary reference. For coherent operations we compare the implementing isometries, including their private work registers.\footnote{Truncating a sampler after $r$ independent trials of success probability at least $p$ costs at most $(1-p)^r$ for a classical sample and $\sqrt{2(1-p)^r}$ for a coherent preparation with a common success branch.} We account for errors in a reduced test before multiplying its advantage by the loss of the reduction.

\subsubsection{Learning With Errors} \label{sec:lwe}

Let $\lweModulus$ be a power of two, $\lweDim$ the dimension and $\lweSamples$ the number of samples. We identify $\bitstrings{\lweBits}$ with $\Zq^{\lweDim}$, where $\lweBits=\lweDim\log_2\lweModulus$. In decisional $\LWE$ we are given $\lweInstance=(\lweMat,\lweVec)$, where $\lweMat$ is uniform over $\Zq^{\lweSamples\times\lweDim}$. In a \emph{uniform instance}, $\lweVec$ is uniform over $\Zq^{\lweSamples}$ and independent of $\lweMat$. In an \emph{$\LWE$ instance}, $\lweVec=\lweMat\cdot\lweWitness+\lweError$ for a uniform secret $\lweWitness\in\Zq^{\lweDim}$ and an independent error vector $\lweError$. We denote the advantage in distinguishing the two distributions by $\errLWE$.

\lead{Testing equality to the secret}
In \lemref{lem:trigger} we want a test that, with overwhelming probability, accepts only the secret on an $\LWE$ instance and rejects every input on a uniform instance.

We use a bounded-time sampler whose output distribution $\lweNoise$ is supported on errors satisfying $\norm{\lweError}_\infty\le\lweBound<\lweModulus/8$, using centered residues. Replacing the original errors by $\lweNoise$ costs at most $\lweSamplingErr$, the sum of the tail probability $\Pr[\norm{\lweError}_\infty>\lweBound]$ and the statistical error in sampling the truncated distribution.

We call $\vecT\in\Zq^{\lweDim}$ an \emph{$\LWE$ witness} for $\lweInstance$ if $\CheckLWE(\lweInstance,\vecT)=1$, where
$$
 \CheckLWE(\lweInstance,\vecT)=\left[\,\norm{\lweMat\cdot \vecT-\lweVec}_\infty\le \lweBound\,\right] \enspace .
$$

\lead{Uniform instances}
Fix $\lweMat$ and $\vecT$. Each coordinate of a uniform $\lweVec$ passes the check with probability at most $1/2$, independently of the others. Taking a union bound over the $2^{\lweBits}$ choices of $\vecT$, the probability that a uniform instance has any witness is at most $2^{\lweBits-\lweSamples}$.

\lead{$\LWE$ instances with bounded errors}
The secret $\lweWitness$ is always a witness. If there is a second witness, their difference $\vecV$ satisfies $\norm{\lweMat\cdot\vecV}_\infty\le 2\lweBound$. For any fixed nonzero $\vecV$, the inner product of a uniform row with $\vecV$ is uniform over a nontrivial subgroup of $\Zq$. Since $\lweModulus$ is a power of two, the subgroup contains $\lweModulus/2$. Pair each element with its translate by $\lweModulus/2$. At most one element of each pair has magnitude at most $2\lweBound$. By independence of the rows and a union bound over nonzero $\vecV$, the probability of a second witness is at most $2^{\lweBits-\lweSamples}$.

Thus $\lweBits+z$ samples suffice for error at most $2^{-z}$ in either case.

\lead{Choice of the error bound}
Suppose the integer errors are independent with efficiently computable cumulative probabilities and tails $\Pr[|\lweError_i|>B]\le 2\exp(-B^2/(2\lweDim^2))$. For $\lweSamplingErr\le 2^{-z}$ take
$$
    B=\lweDim\left\lceil\sqrt{2(z+\lceil\log_2\lweSamples\rceil+2)}\right\rceil \enspace .
$$
We set $\lweBound=B$ and take $\lweModulus>8B$.\footnote{Replace each coordinate of magnitude greater than $B$ by zero. By a union bound this happens with probability at most $2^{-z-1}$. Round the resulting cumulative probabilities monotonically to within $2^{-P}$ on a dyadic grid, where $P=z+1+\lceil\log_2(\lweSamples(2B+1))\rceil$. The statistical error is at most $\lweSamples(2B+1)2^{-P}\le 2^{-z-1}$.}

\subsubsection{Indistinguishability obfuscation}

\begin{definition}[Indistinguishability obfuscation]\label{def:io}
An indistinguishability obfuscator $\io$ is a \PPT algorithm that, given $1^a$ and a classical circuit $C$, outputs a classical circuit $\obfTest$. It has the following guarantees.
\begin{itemize}
  \item \textbf{Correctness.} For every $C$ and every choice of randomness $\ioCoins$, the circuit $\obfTest=\io(1^a,C;\ioCoins)$ agrees with $C$ on every input.
  \item \textbf{Indistinguishability.} For any two polynomial-size circuits $C_0,C_1$ of the same size and functionality,
  $$
     \io(1^a,C_0)\approx_{\errIO}\io(1^a,C_1) \enspace .
  $$
\end{itemize}
\end{definition}

We omit $1^a$ when clear. For each $(\secparam,|x|)$ we pad all circuits submitted to $\io$ to the same size, including those in the security proof (\secref{sec:parameters}).

Correctness for \emph{every} random tape is important here. The prover chooses the tape and proves that the resulting circuit is an obfuscation of the prescribed circuit (\secref{sec:certificate}). Even a single tape on which the obfuscator outputs an always-accepting circuit would allow the prover to certify that circuit.

\subsubsection{Sparse random triggers}
Recall from \secref{sec:overview} that in simulating a single coset state we have to hide the extra inputs accepted by the real circuit. Given the embedding coins, each such input reveals the same random string. The following lemma of Shmueli and Zhandry \cite[Lemma~17]{SZ} allows us both to hide the change to the circuit and to argue that it is hard to find any such input. We use the latter guarantee to bound the interference between coset states (\secref{sec:coherence}).

We give the quantitative bounds. Let $b=\lweBits$ for the parameters of \secref{sec:lwe}.

\begin{lemma}[Sparse random trigger]\label{lem:trigger}
Let $\vecT$ be a uniform $b$-bit string independent of the joint distribution of three classical circuits $P_0,P_1,R$ and possibly quantum side information. On input $w$, let $J_{\vecT}$ output $P_1(w)$ if $R(w)=\vecT$ and $P_0(w)$ otherwise, allowing $R(w)=\bot$. Pad the circuits to be obfuscated to the same size. Even given $(P_0,P_1,R)$ and the side information, we have $\io(J_{\vecT})\approx_{\errTrigger}\io(P_0)$, and the probability of predicting $\vecT$ given $\io(J_{\vecT})$ is at most $\errTrigger$. In both cases we may take
\begin{equation}\label{eq:trigger-loss}
 \errTrigger=2\errIO+\errLWE+\lweSamplingErr+2^{b-\lweSamples+1} \enspace .
\end{equation}
\end{lemma}
\begin{proof}
Sample an $\LWE$ instance $\lweInstance$ with secret $\vecT$ and bounded errors. Replace the test $R(w)=\vecT$ by $\CheckLWE(\lweInstance,R(w))$, rejecting $\bot$. By \secref{sec:lwe}, except with probability at most $2^{b-\lweSamples}$ over the instance, $\vecT$ is its unique witness and the tests agree on every input. The change therefore costs at most $\errIO+2^{b-\lweSamples}$.

Next replace $\lweInstance$ by a uniform instance at cost $\errLWE+\lweSamplingErr$. Except with probability at most $2^{b-\lweSamples}$ it has no witness, so switching to $\io(P_0)$ costs at most $\errIO+2^{b-\lweSamples}$. In both $\io$ steps we average the bound over equivalent pairs of circuits, charging the full probability of inequivalence.

For prediction, check the guess against $\vecT$ in the first step. Thereafter check whether the guess is a witness for $\lweInstance$. This can only increase the success probability since $\vecT$ is a witness. The new test uses only the instance and succeeds with probability at most $2^{b-\lweSamples}$ on a uniform instance.
\end{proof}

Thus a distinguishing advantage or prediction probability $p$ gives an $\io$ or decisional $\LWE$ distinguisher of advantage at least
$$
    \frac{\pospart{p-\lweSamplingErr-2^{b-\lweSamples+1}}}{3} \enspace .
$$
For prediction we save the last $\io$ step and the denominator improves to $2$.

\subsubsection{Pseudorandom generators}

The two distributions of our \CRSname differ only in whether one string is uniform or the output of a pseudorandom generator (\secref{sec:setup}).

\begin{definition}[Pseudorandom generator]\label{def:prg}
A length-doubling pseudorandom generator is a deterministic polynomial-time algorithm $\PRG:\bitstrings{\secparam}\to\bitstrings{2\secparam}$ such that
$$
 \PRG(U_{\secparam})\approx_{\errPRG} U_{2\secparam} \enspace ,
$$
where $U_j$ denotes the uniform distribution on $j$ bits and $\errPRG$ is a negligible upper bound on the distinguishing advantage of a \QPT adversary.
\end{definition}

\instantiations
Let $F$ be a post-quantum pseudorandom function with a $\secparam$-bit key and $\secparam$-bit outputs. Such functions can be instantiated under the hardness of $\LWE$ against \QPT algorithms. Set $\PRG(\prgSeed)=F_{\prgSeed}(0)\Vert F_{\prgSeed}(1)$. The reduction makes two classical queries and preserves the advantage.

\subsubsection{Statistically extractable \NIWI proofs for \texorpdfstring{$\NP$}{NP}} \label{sec:niwi}

In the proof of zero knowledge we switch witnesses in the $\NP$ proof while the circuit is still honestly generated (\secref{sec:certificate}). For statistical soundness we must extract a witness from any accepting proof, even one generated by an unbounded prover. We thus use a classical non-interactive witness-indistinguishable (\NIWI) proof of knowledge with statistical extraction.

\begin{definition}[Statistically extractable \NIWI for $\NP$]\label{def:niwi}
Let $R$ be an $\NP$ relation. A statistically extractable \NIWI for $R$ consists of four classical algorithms.
\begin{itemize}
  \item $\niwikeys\leftarrow\NPSetup(1^{\secparam})$. A \PPT algorithm that generates a public reference string and a private extraction trapdoor given only the security parameter.
  \item $\classcert\leftarrow\NPProve(\npcrs,\npstmt,\certWitness)$. A \PPT algorithm that proves $\npstmt$ given a witness $\certWitness$.
  \item $b\leftarrow\NPVerify(\npcrs,\npstmt,\classcert)$. A deterministic polynomial-time algorithm that accepts or rejects the proof.
  \item $\certWitness\leftarrow\NPExtract(\nptd,\npstmt,\classcert)$. A deterministic polynomial-time algorithm that outputs a witness or $\bot$.
\end{itemize}
We pad witnesses and proofs to fixed lengths determined by $\secparam$ and $|\npstmt|$. Every polynomial statement length must be supported for all sufficiently large $\secparam$. We require the following properties.
\begin{itemize}
  \item \textbf{Perfect completeness.} For every honestly generated reference string and every supported $(\npstmt,\certWitness)$ satisfying $R(\npstmt,\certWitness)=1$, an honest proof is always accepted.
  \item \textbf{Statistical extraction.} Fix any polynomial $p$. Except with probability at most $\errNP$ over $\niwikeys$, the following implication holds simultaneously for all $(\npstmt,\classcert)$ of total length at most $p(\secparam)$.
  $$
    \NPVerify(\npcrs,\npstmt,\classcert)=1
    \ \Longrightarrow\
    R\big(\npstmt,\NPExtract(\nptd,\npstmt,\classcert)\big)=1
    \enspace .
  $$
  Here $R(\npstmt,\bot)=0$.
  \item \textbf{Adaptive witness indistinguishability.} A \QPT adversary given $\npcrs$ chooses $\npstmt$ and two valid witnesses $\certWitness_0,\certWitness_1$, keeping arbitrary quantum side information. It receives $\classcert\leftarrow\NPProve(\npcrs,\npstmt,\certWitness_b)$ and outputs a bit. Write $\errWI$ for its distinguishing advantage between $b=0$ and $b=1$. Both experiments abort on an invalid choice.
\end{itemize}
\end{definition}

We require $\errNP$ and $\errWI$ to be negligible for every polynomial length bound and efficient distinguisher. Witness indistinguishability is guaranteed only without $\nptd$.

\lead{Instantiation}
We use the \NIZK proof of knowledge of Bartusek, Jawale, Raizes and Tomer \cite[Section~6.2]{BJRT}, based on the hardness of $\LWE$ against \QPT algorithms. The prover encrypts $\certWitness$ under a public key $\pk$ in the reference string and gives a statistically sound \NIZK proof that the ciphertext $\ct$ encrypts a valid witness for $\npstmt$. The extractor decrypts $\ct$. In particular, on an honest proof it recovers the very witness the prover used.

Recall that setup receives only $1^{\secparam}$. We explain why both guarantees hold even when the adversary chooses the \emph{length} of $\npstmt$ after seeing the reference string.

\lead{Statistical extraction}
Since decryption is correct for every encryption tape, it suffices to rule out accepting \NIZK proofs of false statements, simultaneously for all statements up to a given polynomial length. We use the second construction of Peikert and Shiehian \cite[Theorem~5.4]{PS}, as in \cite[Theorem~3.17]{BJRT}.

Peikert and Shiehian start with a three-message protocol for graph Hamiltonicity \cite{FLS,CCH}. On a non-Hamiltonian graph, each first message admits at most one answerable challenge. Given the secret key for the commitments in the first message, we can compute a candidate for this challenge \emph{without knowing the input graph}. Indeed, we can decrypt the commitments and use the committed permutation to check whether the committed graph is a cycle \cite[Remark~5.5]{PS}.

In the non-interactive protocol the challenge is the hash of the first message. Statistical correlation intractability guarantees that, except with small probability over setup, no first message hashes to its candidate challenge. Since the same candidate works for every non-Hamiltonian graph of the given size, we can take a union bound over \emph{lengths} alone.

It remains to generate the hash key without knowing the size of the graph. The construction of \cite[Remark~5.6]{PS} uses homomorphic evaluation \cite{BV} of the circuit computing the candidate challenge. For each first-message length, this circuit is specified by the commitment secret key alone and has logarithmic depth. Thus $\lceil\log_2^2(\secparam+2)\rceil$ levels suffice for any fixed polynomial length bound, for all sufficiently large $\secparam$. The verifier rejects inputs exceeding the supported depth.

Fix the polynomial $p$ of \defref{def:niwi} and let $\mathcal R$ be the resulting set of possible first-message lengths. For $r\in\mathcal R$, let $\kappa_r$ and $\iota_r$ denote the simultaneous correctness and statistical correlation intractability errors, respectively \cite[Definition~2.6 and Theorem~4.5]{PS}. We may take $\errNP=\sum_{r\in\mathcal R}(\kappa_r+\iota_r)$.

\lead{Adaptive witness indistinguishability}
We allow the \NIZK simulator to depend on the length of $(\pk,\npstmt,\ct)$. Fix one of the $L$ possible lengths $N$. We bound the change in the \emph{joint} probability that the length is $N$ and the adversary outputs one. Thus each reduction simply outputs zero on a length mismatch.

First replace the \NIZK reference string and the proof for an encryption of $\certWitness_0$ by their simulations. Next encrypt $\certWitness_1$, still simulating the proof. Finally return to an honest reference string and proof. Summing over $N$ gives
\begin{equation}\label{eq:wi-loss}
 \errWI\le L(2\errNPzk+\errEnc)
 \enspace ,
\end{equation}
where $\errNPzk$ is the largest fixed-length adaptive zero-knowledge advantage and $\errEnc$ is the \indcpa distinguishing advantage. Thus a gap $\varepsilon$ yields a reduction with advantage at least $\varepsilon/(3L)$ that runs the adversary once. For a fixed length, $L=1$.

\lead{Encryption parameters}
For bitwise Regev encryption \cite{Reg}, take $\lweSamples=(\lweDim+1)\log_2\lweModulus+2\secparam$ samples with error bound $B$ as in \secref{sec:lwe} for $z=\secparam$. Each ciphertext block has error at most $\lweSamples B$, so $8\lweSamples B<\lweModulus$ ensures correctness for every tape. We have $|\ct|=|\certWitness|(\lweDim+1)\log_2\lweModulus$.

To bound $\errEnc$, replace the public key by a uniform matrix. Each ciphertext block is now a random subset sum of its rows shifted by the message encoding. By the leftover hash lemma this sum is statistically close to uniform even given the matrix. Replacing the blocks one at a time and accounting for both challenge bits gives a decisional $\LWE$ advantage of at least
$$
 \pospart{\frac{\errEnc}{2}-\lweSamplingErr
       -\frac{|\certWitness|}{2}\sqrt{\frac{\lweModulus^{\lweDim+1}}{2^{\lweSamples}}}}
 \enspace .
$$

%% file: 04-two_bases.tex
\section{Verifying Quantum States Using Dual CNF Bases} \label{sec:two-bases}

We establish three information-theoretic results that may be of independent interest. The first two (Sections \ref{sec:two-predicates} and \ref{sec:alternating}) show how to recover a $\QMA$ witness from a state that passes two tests, even after repeated verification. The third (Section \ref{sec:graphs}) shows how to expand a state satisfying two classical predicates, after padding, into a linear combination of phased affine-subspace states satisfying a common relaxation of both tests. We use the first two results for soundness and knowledge extraction, and the third for zero knowledge.

\subsection{Witness Recovery from Two Classical Predicates} \label{sec:two-predicates}

Ma and Natarajan \cite{MN} prove the $\QMA_1$-completeness of XZ-Quantum-6-SAT. As part of doing so, they encode the computation of a $\QMA_1$ verifier into a history state whose validity can be checked using two classical $6$-\CNFs, one in the computational basis and the other in the Hadamard basis. Coladangelo, Vidick and Zhang \cite[Lemma~2.1]{CVZ} show how to recover a $\QMA$ witness from a low-energy state of a circuit Hamiltonian. We extend the construction of Ma and Natarajan to $\QMA$ verifiers with real acceptance operators and adapt the recovery procedure of \cite{CVZ} to this setting.

Given an honestly generated history state, we can recover the original witness exactly by measuring the clock and undoing the computation up to the observed time. We show that the same decoder recovers a good witness from \emph{any} state that passes both tests with sufficiently high probability.

Recall from \secref{subsection:witnesses} that $\witnessop{x}$ is the acceptance operator of the original verifier and $\witnessproj$ projects onto the span of its eigenvectors with eigenvalue at least $7/8$.

\begin{lemma}[Witness recovery from two classical predicates]\label{lem:history}
Given $x$, a $\QMA$ verifier whose acceptance operator $\witnessop{x}$ is real in the computational basis, and an error parameter $0<\histErr<1$ with polynomially bounded $\log(1/\histErr)$, we can efficiently construct
\begin{itemize}
    \item two $6$-\CNFs $\cnfZ,\cnfX$ on $\histLen$ bits,
    \item an isometry mapping witnesses to histories with $\numTimes$ clock times, and
    \item an efficient decoder $\decoder$.
\end{itemize}
Let $\histGap=1/(16\numTimes^2)$ and denote the acceptance projectors of the two tests by
$$
 \projZ=\diag(\cnfZ) \enspace ,\qquad
 \projX=\HH{\histLen}\cdot\diag(\cnfX)\cdot\HH{\histLen} \enspace .
$$

\emph{Encoding.} Every history $\ket{\histState}$ passes $\projX$ with certainty, even when the input is entangled with a reference. Every string in its computational support satisfies all clauses of $\cnfZ$ except possibly one designated output clause. For inputs supported on $\im\witnessproj$, $\histReject=\norm{(\id-\projZ)\ket{\histState}}^2\le\histErr$. The decoder recovers every encoded input exactly, including its correlations with any reference.

\emph{Recovery.} For any state $\sigma$, let $\testLoss(\sigma)=\tr((2\id-\projZ-\projX)\cdot\sigma)$ be the sum of the two rejection probabilities. Then
\begin{equation}\label{eq:decoder}
 \tr(\witnessop{x}\cdot\decoder(\sigma))\ge
 \frac{3}{4}\left(1-\frac{\testLoss(\sigma)}{\histGap}-\histErr\right) \enspace .
\end{equation}
On \noinst instances, $\norm{\projX\cdot\projZ}^2\le 1-\histGap$.
\end{lemma}

In \eqref{eq:decoder} the sum of the two rejection probabilities is multiplied by $16\numTimes^2$, with no additional factor for the number of clauses.\footnote{The quadratic loss is necessary for this clock. In the history of an always-rejecting circuit, weight time $t$ by $T-t$ and normalize, where $T=\numTimes-1$. Only propagation can fail, so the two rejection probabilities sum to at most the total propagation penalty $T/(2\sum_{j=1}^T j^2)=\Theta(\numTimes^{-2})$, yet every decoded witness is rejected.} We prove \lemref{lem:history} in \appref{app:history}.

\subsection{Witness Recovery after Alternating Measurements} \label{sec:alternating}

To apply \lemref{lem:history} we want a state that passes both tests with high probability. We show that by alternating between the tests sufficiently many times we obtain such a state upon acceptance, even if a dishonest prover convinces the verifier with only noticeable probability.

\begin{lemma}[Recovery after verification]\label{lem:alternating}
Let $\projZ,\projX$ and $\decoder$ be as in \lemref{lem:history}. Test an arbitrary state first with $\projX$ and then switch tests $\numSwitches\ge1$ times, rejecting upon the first failure. On a \noinst instance the probability $p$ of acceptance is at most $(1-\histGap)^{\numSwitches}$. On any instance, if $p>0$ and $\sigma$ is the state conditioned on acceptance, then
$$
 \tr(\witnessop{x}\cdot\decoder(\sigma))\ge
 \frac{3}{4}\left(1-\frac{16\numTimes^2\ln(1/p)}{\numSwitches}-\histErr\right) \enspace .
$$
\end{lemma}
\begin{proof}
We use the observation underlying Liu's analysis of alternating measurements \cite[Corollary~6.10 of the full version]{Liu}. Let $p_i$ be the probability of passing the initial test and $i$ subsequent tests on input $\rho$. By idempotence of the two projectors, for $i\ge1$ we have
$$
 p_i=\tr\left((\projX\cdot\projZ\cdot\projX)^i\cdot\rho\right) \enspace .
$$
On a \noinst instance, $\norm{\projX\cdot\projZ\cdot\projX}=\norm{\projX\cdot\projZ}^2\le1-\histGap$, proving the first claim.

On any instance, let $\Lambda$ be the outcome of measuring the observable $\projX\cdot\projZ\cdot\projX$ on $\rho$. Then $p_i=\E[\Lambda^i]$ for $i\ge1$. In particular $p=p_{\numSwitches}=\E[\Lambda^{\numSwitches}]$, so Jensen's inequality gives
$$
 p_{\numSwitches+1}
 =\E\left[(\Lambda^{\numSwitches})^{1+1/\numSwitches}\right]
 \ge p^{1+1/\numSwitches} \enspace .
$$
Thus the conditional probability of passing one more test is
\begin{equation}\label{eq:next}
 \frac{p_{\numSwitches+1}}{p_{\numSwitches}}\ge p^{1/\numSwitches} \enspace .
\end{equation}
Since $\sigma$ passes the last test with certainty, $\testLoss(\sigma)$ is precisely the probability that this additional test rejects. Hence
\begin{equation}\label{eq:post}
 \testLoss(\sigma)\le 1-p^{1/\numSwitches}
 \le\frac{\ln(1/p)}{\numSwitches} \enspace .
\end{equation}
The claim follows from \eqref{eq:decoder}. The additional test is only used in the analysis.
\end{proof}

\subsection{An Expansion over Graphs of Affine Maps} \label{sec:graphs}

We now turn to zero knowledge. Recall from \secref{sec:overview} that we can simulate the encoding of a coset state together with the obfuscated circuit if the state passes both tests with certainty. We would thus like to express the history state as a linear combination of such states. In our four-qubit example, however, the only state passing both tests with certainty is $\ket{W}$ up to a global phase, and $\ket{W}$ is not a coset state.

We show how to expand the padded state into coset states, each accepted with certainty by \emph{the same two relaxed tests}. The expansion is exact if both original tests always accept. We also bound the error when the $Z$ test can reject.

Let $\cnfZ=\bigwedge_{j=1}^{\numClauses} C_j$ be a \CNF and $\cnfX$ an arbitrary Boolean predicate, both on $\histLen$ bits. For each clause of $\cnfZ$ we append a block of $\innerLen\ge1$ plus qubits, for a total of $\blockBits=\numClauses\innerLen$ additional qubits. Define
\begin{equation}\label{eq:normal}
\begin{aligned}
 \relaxZ(\vecZ,\vecR)
 &=\bigwedge_{j=1}^{\numClauses}\left(C_j(\vecZ)\lor[\vecR_j=0^{\innerLen}]\right) \enspace ,\\
 \relaxX(\vecY,\vecV)
 &=\cnfX(\vecY)\lor[\vecV\ne 0^{\blockBits}] \enspace .
\end{aligned}
\end{equation}
In the computational basis we allow a clause to fail if its block is zero. Thus, on an input padded with plus qubits, a nonsatisfying assignment passes with probability at most $2^{-\innerLen}$. In the Hadamard basis the blocks always read zero on such an input, so the new test agrees with the original one.

Let $\violations(\vecZ)$ be the number of clauses violated by $\vecZ$. Each violation forces a block to zero, and the error in the expansion grows exponentially with the number of such blocks. For the histories of \lemref{lem:history}, only the output clause can fail. Thus even on a rejecting string a single block is forced to zero. This allows us to choose how much to amplify the verifier before knowing how many clauses the amplification will introduce.

Write $\plusIso\ket{\vecZ}=\ket{\vecZ}\plus{\blockBits}$ and $\ket{\widetilde{\vecY}}=\HH{\histLen}\ket{\vecY}$. We suppress identities on any reference register.

\begin{lemma}[Affine graph expansion]\label{lem:graphs}
There is an efficiently samplable distribution on affine maps $f:\Fq^{\histLen}\to\Fq^{\blockBits}$, depending only on $\cnfZ$ and $\innerLen$, with the following properties.

\begin{itemize}
    \item \textbf{Satisfying both predicates.} For every $f$ in the support of the distribution and every $\vecY$ satisfying $\cnfX$, the state
    $$
        \ket{\fitState_{f,\vecY}}
        =2^{-\histLen/2}\sum_{\vecZ\in\Fq^{\histLen}}
        (-1)^{\vecY\cdot\vecZ}\ket{\vecZ,f(\vecZ)}
    $$
    satisfies $\relaxZ$ in the computational basis and $\relaxX$ in the Hadamard basis, both with probability one.

    \item \textbf{Expansion.} Let $\ket{\psi}$ be any unit vector satisfying $\cnfX$ in the Hadamard basis with probability one, possibly entangled with a reference. Write
    \begin{equation}\label{eq:expansion}
    \begin{aligned}
        \ket{\psi}&=\sum_{\vecY:\cnfX(\vecY)=1}
        \ket{\widetilde{\vecY}}\ket{\widehat\psi_{\vecY}} \enspace ,\\
        \ket{\graphSum}&=2^{\blockBits/2}\E_f\sum_{\vecY:\cnfX(\vecY)=1}
        \ket{\fitState_{f,\vecY}}\ket{\widehat\psi_{\vecY}} \enspace .
    \end{aligned}
    \end{equation}
    Then $\plusIso^\dagger\ket{\graphSum}=\ket{\psi}$ and
    \begin{equation}\label{eq:vector}
        \norm{\ket{\graphSum}-\plusIso\ket{\psi}}^2
        =\E_{\vecZ}\left[2^{\innerLen\violations(\vecZ)}-1\right] \enspace ,
    \end{equation}
    where $\vecZ$ is the outcome of measuring the first $\histLen$ qubits of $\ket{\psi}$ in the computational basis.

    \item \textbf{Coefficients.} The sum of the norms of the coefficients in \eqref{eq:expansion}, including the averaging weights, is at most $2^{(\histLen+\blockBits)/2}$.
\end{itemize}
\end{lemma}

In particular, if $\ket{\psi}$ passes both tests with certainty, then $\ket{\graphSum}=\plusIso\ket{\psi}$. More generally, if each string in its computational support violates at most one clause and $\cnfZ$ rejects with probability $\histReject$, then
\begin{equation}\label{eq:single-clause}
 \norm{\ket{\graphSum}-\plusIso\ket{\psi}}^2=(2^{\innerLen}-1)\histReject \enspace .
\end{equation}
The violated clause may depend on the string.

\begin{proof}
Write $C_j=\bigvee_i l_{ji}$, viewing each literal as an affine function over $\Fq$. Sample an independent uniform $\vecRho_{ji}\in\Fq^{\innerLen}$ for every literal occurrence and set
$$
 f_{\vecRho}(\vecZ)_j=\sum_i l_{ji}(\vecZ)\vecRho_{ji} \enspace .
$$
For fixed $\vecZ$, a violated clause forces its block to zero. A satisfied clause makes its block uniform, since at least one independent mask appears in the sum. In particular, every point on the graph passes $\relaxZ$.

To check $\relaxX$, we need only consider $\vecV=0$. Since $\plusIso^\dagger\ket{\fitState_{f,\vecY}}=2^{-\blockBits/2}\ket{\widetilde{\vecY}}$, the only such outcome is $(\vecY,0)$, which passes by assumption. The same identity gives $\plusIso^\dagger\ket{\graphSum}=\ket{\psi}$.

For fixed $f$, the inner sum in the definition of $\ket{\graphSum}$ is simply the result of coherently appending $f$ to $\ket{\psi}$. We can therefore compute the same sum in the computational basis. Write $\ket{\psi}=\sum_{\vecZ}\ket{\vecZ}\ket{\psi_{\vecZ}}$. For each $\vecZ$ let $S_{\vecZ}=\{\vecR:\relaxZ(\vecZ,\vecR)=1\}$. By independence across clauses, $f(\vecZ)$ is uniform on $S_{\vecZ}$, a set of size $2^{\blockBits-\innerLen\violations(\vecZ)}$. Averaging over $f$ gives
$$
 \ket{\graphSum}
 =\sum_{\vecZ}\frac{2^{\blockBits/2}}{\abs{S_{\vecZ}}}
 \sum_{\vecR\in S_{\vecZ}}\ket{\vecZ,\vecR}\ket{\psi_{\vecZ}} \enspace .
$$
Hence $\norm{\ket{\graphSum}}^2=\E_{\vecZ}[2^{\innerLen\violations(\vecZ)}]$. Since $\plusIso^\dagger\ket{\graphSum}=\ket{\psi}$, the squared error is $\norm{\ket{\graphSum}}^2-1$.

Finally, the squared norms of the reference vectors in the Hadamard expansion sum to one. By Cauchy--Schwarz their norms sum to at most $2^{\histLen/2}$. Multiplying by $2^{\blockBits/2}$ gives the coefficient bound.
\end{proof}

%% file: 05-protocol.tex
\section{Our Protocol and Its Components} \label{sec:protocol}

In this section we present our publicly verifiable \NIZK proof for $\QMA$ in the classical \CRSname model and prove completeness. In \figref{fig:qma-protocol} we give two choices for sampling a single string in the \CRSname. Our main result (\thmref{thm:main}) uses the \uniformMode.

\lead{Ingredients}
Fix a $\QMA$ verifier, which can always have a real acceptance operator as elaborated in \secref{subsection:witnesses}. Given a statement $x$ and an error parameter $\histErr$, \lemref{lem:history} gives us an isometry mapping witnesses to $\histLen$-qubit history states and two $6$-\CNFs $\cnfZ,\cnfX$ for checking them in the computational and Hadamard bases, respectively.

The prover encodes the history state using a secret key $\padkey$. To allow anyone to perform the two tests without knowing $\padkey$, we use the following classical primitives.
\begin{itemize}
    \item An indistinguishability obfuscator $\io$ for classical circuits (\defref{def:io}). The prover sends an obfuscation $\obfTest$ of a circuit $\testcircuit$ that decodes the measurement outcomes and checks the corresponding predicate (\secref{sec:message}).
    \item A statistically extractable \NIWI proof of knowledge for $\NP$ (\defref{def:niwi}). The honest prover certifies $\obfTest$ by giving a \NIWI proof $\classcert$ using $\padkey$ and the obfuscation coins as its witness.
    \item A length-doubling pseudorandom generator $\PRG$ (\defref{def:prg}). Its seed gives the simulator a second way to certify its circuit (\secref{sec:certificate}).
\end{itemize}

\lead{Encoding the history state}
Let $\ket{\histState}$ be the history state obtained by applying the isometry to the prover's witness. The prover appends plus and zero qubits, applies a random invertible linear transformation and then a quantum one-time pad.

As in \lemref{lem:graphs}, we associate a block of $\innerLen$ plus qubits with each of the $\numClauses$ clauses of $\cnfZ$. We call the history and the collection of blocks the two \emph{logical registers}. Their joint state is
\begin{equation}\label{eq:sizes}
    \ket{\paddedHist}=\ket{\histState}\otimes\plus{\blockBits}
    \enspace ,\qquad \blockBits=\numClauses\innerLen \enspace .
\end{equation}
We pad the first register on the left with plus qubits and the second on the right with zeros, bringing each to $\halfLen>\max(\histLen,\blockBits)$ qubits. We call these additional qubits the \emph{outer padding}.

The prover samples $\padkey=(\matM,\vecA,\vecB)$ uniformly from $\keyspace$. Let $U_{\matM}\ket{\vecZ}=\ket{\matM\cdot\vecZ}$ and $\padunitary=X^{\vecA}Z^{\vecB}U_{\matM}$. Denote by $\encodediso$ the isometry that adds the outer padding and applies $\padunitary$. Thus the quantum part of the proof is
\begin{equation}\label{eq:encoding}
    \encodediso\ket{\paddedHist}
    =\padunitary\left(
        \plus{\halfLen-\histLen}_{1}\otimes\ket{\histState}_{2}
        \otimes\plus{\blockBits}_{3}\otimes\ket{0^{\halfLen-\blockBits}}_{4}
    \right) \enspace .
\end{equation}

\lead{Verification}
After checking $\classcert$, the verifier uses $\obfTest$ to alternate between the two tests as in \lemref{lem:alternating}. It starts in the Hadamard basis and switches bases $\numSwitches=16\secparam\numTimes^2$ times, where $\numTimes$ is the number of clock times.

We choose $\histErr,\innerLen,\halfLen$ and the security parameter of $\io$ as functions of $\secparam$ and $|x|$ in \secref{sec:parameters}. Setup takes only $1^{\secparam}$ as input.

\begin{figure}[!htbp]
\centering
\setlength{\fboxsep}{8pt}
\fbox{%
\begin{minipage}{\dimexpr\linewidth-2\fboxsep-2\fboxrule\relax}
\ifllncs\small\else\normalsize\fi
{\centering\textbf{Protocol 1}\par}
\medskip

\textbf{Common input.} A statement $x$ and the security parameter $1^{\secparam}$. \par
\medskip

\textbf{Prover's private input.} A single copy of a quantum witness for $x$.

\begin{enumerate}[label=\arabic*.,ref=\arabic*]

  \item \label{step:setup}
  \textbf{Common reference string.} On input $1^{\secparam}$, the setup algorithm samples the two components independently.
  \begin{itemize}
    \item Sample $\niwikeys\leftarrow\NPSetup(1^{\secparam})$.
    \item In the \emph{\uniformMode}, sample $\prgOutput$ uniformly from $\bitstrings{2\secparam}$. In the \emph{\prgMode}, sample $\prgSeed$ uniformly from $\bitstrings{\secparam}$ and set $\prgOutput=\PRG(\prgSeed)$.
  \end{itemize}
  
  Publish $\crs=\crstuple$ and discard all secrets.

  \item \label{step:prove}
  \textbf{Non-interactive zero-knowledge proof.} Given $\crs$, $x$ and the witness, the prover computes:
  \begin{itemize}
    \item Sample $\padkey=(\matM,\vecA,\vecB)$ uniformly from $\keyspace$. Using fresh randomness $\ioCoins$, compute $\obfTest=\io(\testcircuit;\ioCoins)$ for the circuit $\testcircuit$ in \secref{sec:message}.
    
    \item Set $\certInput=\stmtprogram$ and $\npstmt=\NPinput$. Using the first branch of \eqref{eq:OR}, generate
    $$
      \classcert\leftarrow\NPProve(\npcrs,\npstmt,\honestwit)
      \enspace .
    $$

    \item Apply the history isometry of \lemref{lem:history} to the witness to obtain $\ket{\histState}$. Prepare the padded history state
    $$
        \ket{\paddedHist}=\ket{\histState}\otimes\plus{\blockBits}
        \enspace .
    $$
  \end{itemize}
  The prover sends $\left(\obfTest,\classcert,\encodediso\ket{\paddedHist}\right)$ to the verifier.

  \item \label{step:verify}
  \textbf{Verification.} Given $\crs$, $x$ and a message $(\obfTest,\classcert,\rho)$, the verifier proceeds as follows.
  \begin{itemize}
    \item \textbf{Classical verification.} Reject malformed messages. Set $\certInput=\stmtprogram$ and $\npstmt=\NPinput$. Reject if $\NPVerify(\npcrs,\npstmt,\classcert)=0$.
    \item \textbf{Quantum verification.} Let $Q$ hold the $2\halfLen$-qubit state $\rho$. For $i=0,\ldots,\numSwitches$, set $F=X$ if $i$ is even and $F=Z$ otherwise, and perform the following three steps.
    (1) If $F=X$, apply $\HH{2\halfLen}$ to $Q$.
    (2) Using a fresh output qubit, coherently evaluate
    $$
      \ket{\vecW}_{Q}\ket{0}\longmapsto
      \ket{\vecW}_{Q}\ket{\obfTest(F,\vecW)} \enspace.
    $$
    Measure the output qubit in the computational basis and reject upon obtaining $0$.
    (3) If $F=X$, apply $\HH{2\halfLen}$ to $Q$.
  \end{itemize}
  Accept if all iterations succeed.
\end{enumerate}
\end{minipage}%
}
\caption{A publicly verifiable non-interactive zero-knowledge protocol for $\QMA$.}
\label{fig:qma-protocol}
\end{figure}
\FloatBarrier

\subsection{The Classical Circuit for the Two Tests} \label{sec:message}

The verifier has to check the history without knowing the encoding key. In either basis $\padunitary$ permutes the basis states up to phases. Thus it suffices to obfuscate a classical circuit that inverts this permutation and checks the resulting string.

The circuit $\testcircuit$ has $x$ and $\padkey=(\matM,\vecA,\vecB)$ hardwired into it. On input a basis $F\in\testbits$ and a label $\vecW\in\bitstrings{2\halfLen}$, it first computes
\begin{equation}\label{eq:program}
    \vecU=
    \begin{cases}
        \matM^{-1}\cdot(\vecW+\vecA) & \text{if } F=Z \enspace ,\\
        \matM^{\trans}\cdot(\vecW+\vecB) & \text{if } F=X \enspace .
    \end{cases}
\end{equation}
To see why these are the two decoding maps, recall that in the computational basis $\padunitary$ maps the label $\vecU$ to $\matM\cdot\vecU+\vecA$, up to a phase. In the Hadamard basis, the roles of the two Pauli masks are interchanged and
$$
    \HH{2\halfLen}\cdot U_{\matM}\cdot\HH{2\halfLen}=U_{\matM^{-\trans}} \enspace .
$$
Thus the encoded label is $\matM^{-\trans}\cdot\vecU+\vecB$. In either basis \eqref{eq:program} recovers the original label \emph{classically}.

Parse $\vecU=(\vecU_1,\vecU_2,\vecU_3,\vecU_4)$ according to the four registers in \eqref{eq:encoding}. The circuit checks the history in the requested basis and each padding qubit in the basis in which its outcome is deterministic. Namely, it outputs
$$
\begin{aligned}
    \testcircuit(Z,\vecW)&=\cnfZ(\vecU_2)\land[\vecU_4=0^{\halfLen-\blockBits}] \enspace ,\\
    \testcircuit(X,\vecW)&=\cnfX(\vecU_2)\land[\vecU_1=0^{\halfLen-\histLen}]\land[\vecU_3=0^{\blockBits}] \enspace .
\end{aligned}
$$
All circuits, including those in the hybrids, reject noncanonical inputs.

We append the plus qubits of \lemref{lem:graphs} but check the \emph{original} predicates $\cnfZ,\cnfX$. We relax the tests only in the proof of zero knowledge (\secref{sec:relax}).

\subsection{The \texorpdfstring{$\NP$}{NP} Relation} \label{sec:certificate}

We follow the FLS paradigm \cite{FLS}. In Step~\ref{step:prove} of \figref{fig:qma-protocol}, the prover gives a classical \NIWI proof of knowledge of either an encoding key $\padkey$ and coins $\ioCoins$ such that $\obfTest=\io(\testcircuit;\ioCoins)$, or a \emph{trapdoor witness}. The simulator uses the latter to certify its circuit, even if no such key and coins exist.

Let $\certInput$ be an injective, efficiently decodable binary encoding of $\stmtprogram$. The \NIWI statement is $\npstmt=\NPinput$. For fixed $\prgOutput$, we define
\begin{equation}\label{eq:OR}
\begin{aligned}
    \certrel(\certInput;0,\padkey,\ioCoins)
    &=[\obfTest=\io(\testcircuit;\ioCoins)] \enspace ,\\
    \certrel(\certInput;1,\prgSeed)
    &=[\PRG(\prgSeed)=\prgOutput] \enspace .
\end{aligned}
\end{equation}
The honest prover uses $\certWitness=\honestwit$. In the \uniformMode, $\prgOutput$ has no preimage with overwhelming probability. The simulator samples the \CRSname in the \prgMode and uses $\certWitness=\simwit$. In the proof of zero knowledge we switch witnesses while the circuit is still honestly generated, so both witnesses are valid for the same statement (\secref{sec:simulation}).

The relation checks the syntax and lengths of all inputs and, where applicable, the invertibility of $\matM$ and the prescribed circuit padding. We use fixed-width fields. For a given statement length, we pad the shorter witness with zeros to the length of the longer one.

\subsection{The Two Distributions of the \CRSname} \label{sec:setup}

The two modes differ only in the distribution of $\prgOutput$. We use the \prgMode to simulate proofs in \secref{sec:simulation} and as the actual setup for certified everlasting zero knowledge in \secref{sec:return}.

In the \uniformMode, at most $2^{\secparam}$ of the $2^{2\secparam}$ possible values of $\prgOutput$ have a preimage. Thus, except with probability at most $\errUniform=2^{-\secparam}$ over setup, the second branch of \eqref{eq:OR} is unsatisfiable \emph{simultaneously for all statements and circuits}.

A distinguisher between the two modes gives a distinguisher for $\PRG$ with the same advantage. Indeed, given $\prgOutput$, we can sample $\niwikeys$ ourselves and even give the distinguisher the coins used to generate them. Thus we may take
\begin{equation}\label{eq:mode-loss}
 \errMode=\errPRG \enspace .
\end{equation}

\subsection{Completeness and Gentleness of Verification} \label{sec:acceptance}

We first show how to apply \lemref{lem:alternating} to the two tests performed by the verifier. Since we will also use this argument for soundness (\secref{sec:both}), we allow the prover to send an arbitrary state alongside $\obfTest$.

\lead{Removing the encoding}
Fix a circuit $\obfTest$ and any $\padkey,\ioCoins$ satisfying the first branch of \eqref{eq:OR}. By correctness of $\io$ and \eqref{eq:program}, quantum verification is equivalent to applying $\padunitary^\dagger$, testing the four decoded registers and reapplying $\padunitary$ upon acceptance. In these coordinates the two acceptance projectors are
\begin{align*}
    \testZ&=\id\otimes\projZ\otimes\id\otimes\ztproj{\halfLen-\blockBits} \enspace ,\\
    \testX&=\plproj{\halfLen-\histLen}\otimes\projX\otimes\plproj{\blockBits}\otimes\id \enspace .
\end{align*}
The two tests act on disjoint padding registers. Only their actions on the history register can fail to commute.

\lead{The probability of acceptance}
Let $\testProduct$ be the product of the $\numSwitches+1$ acceptance projectors in the order in which they are applied, with the first projector on the right. On a decoded input $\rho$, the unnormalized state upon acceptance is $\testProduct\cdot\rho\cdot\testProduct^\dagger$. Its trace is the acceptance probability. As in \lemref{lem:alternating}, idempotence gives
\begin{equation}\label{eq:acceptance}
\begin{aligned}
    \testProduct^\dagger\cdot\testProduct
    &=(\acceptop)^{\numSwitches}\\
    &=\plproj{\halfLen-\histLen}
    \otimes(\projX\cdot\projZ\cdot\projX)^{\numSwitches}
    \otimes\plproj{\blockBits}
    \otimes\ztproj{\halfLen-\blockBits} \enspace .
\end{aligned}
\end{equation}
Thus we can analyze the acceptance probability by first projecting onto the correct padding and then applying \lemref{lem:alternating} to the history register.

We now turn to honest proofs. Besides proving completeness, we bound how much verification disturbs the proof. Indeed, in the certified everlasting protocol (\secref{sec:return}) the verifier effectively returns the proof to the prover, who tries to undo its preparation. To bound the probability that both the proof and the certificate of deletion are accepted, we use the \emph{unnormalized} state upon acceptance.

\begin{lemma}[Completeness and gentleness]\label{lem:completeness-gentleness}
Suppose the original $\QMA$ verifier rejects the witness with probability $\witReject$. Let $\ket{\psi}$ be a purification of the decoded honest proof and $p$ the probability that the verifier accepts. In either mode, assuming ideal state preparation,
$$
    p\ge 1-\numSwitches\histErr-\sqrt{8\witReject} \enspace ,\qquad
    \norm{\testProduct\ket{\psi}-\ket{\psi}}
    \le (\numSwitches+1)\sqrt{\histErr}+2\sqrt{8\witReject} \enspace .
$$
\end{lemma}

\begin{proof}
The classical proof is always accepted by perfect completeness of the \NIWI.
Suppose first that the witness is supported on $\im\witnessproj$. By \lemref{lem:history}, the corresponding history state satisfies
$$
    \projX\ket{\histState}=\ket{\histState} \enspace ,\qquad
    \histReject=\norm{(\id-\projZ)\ket{\histState}}^2\le\histErr \enspace .
$$
Since the honest prover prepares all padding registers correctly, by \eqref{eq:acceptance} the probability of acceptance is
\begin{align*}
    \bra{\histState}(\projX\cdot\projZ\cdot\projX)^{\numSwitches}\ket{\histState}
    &\ge \left(\bra{\histState}\projX\cdot\projZ\cdot\projX\ket{\histState}\right)^{\numSwitches}\\
    &=(1-\histReject)^{\numSwitches}\\
    &\ge 1-\numSwitches\histErr \enspace ,
\end{align*}
where the first inequality follows from Jensen's inequality applied to the eigenvalues of $\projX\cdot\projZ\cdot\projX$, weighted according to $\ket{\histState}$.

More generally, suppose that the original $\QMA$ verifier rejects the witness with probability $\witReject$. By \secref{subsection:witnesses}, projecting a purification of the witness onto $\im\witnessproj$ and normalizing changes it by at most $\sqrt{8\witReject}$ in trace distance. This gives the first bound.
If the projection vanishes, the bound is trivial. An additional error in the preparation of the history state contributes at most its trace distance from the ideal state.

\lead{Gentleness of verification}
Suppose again that the witness is supported on $\im\witnessproj$. Let $\ket{\psi}$ denote the entire decoded proof, possibly purified by a reference register. By \lemref{lem:history} and the choice of padding,
$$
    \norm{(\id-\testX)\ket{\psi}}=0 \enspace ,\qquad
    \norm{(\id-\testZ)\ket{\psi}}\le\sqrt{\histErr} \enspace .
$$
To use these bounds on the \emph{initial} state at every step, we telescope the product of the projectors.

Write $\testProduct=\Pi_{\numSwitches}\cdots\Pi_0$, where $\Pi_i=\testX$ for even $i$ and $\Pi_i=\testZ$ for odd $i$. Since each projector is a contraction,
$$
    \norm{\testProduct\ket{\psi}-\ket{\psi}}
    \le\sum_{i=0}^{\numSwitches}
    \norm{\Pi_{\numSwitches}\cdots\Pi_{i+1}(\Pi_i-\id)\ket{\psi}}
    \le(\numSwitches+1)\sqrt{\histErr} \enspace .
$$

For a general witness, its purification is within Euclidean distance $\sqrt{8\witReject}$ of its \emph{unnormalized} projection onto $\im\witnessproj$. Since the history isometry preserves Euclidean distance, the same holds for the corresponding decoded proofs. The second bound follows by the triangle inequality since $\testProduct$ is a contraction.
The same bound holds in the encoded space, since $\padunitary$ is unitary. It also holds in the presence of an arbitrary reference register and when the prover's randomness is kept in coherent superposition, up to the error in history-state preparation.
\end{proof}

\FloatBarrier

%% file: 06-zero_knowledge.tex
\section{Soundness and Zero Knowledge} \label{section:zero_knowledge}

In this section we prove \thmref{thm:main}. For soundness and post-verified knowledge (\secref{sec:both}) we use the witness recovery lemmas of Sections~\ref{sec:two-predicates} and~\ref{sec:alternating}.

We prove adaptive multi-theorem zero knowledge in two steps. We first reduce it to simulating a single encoded history state together with its obfuscated circuit (\secref{sec:reuse}). In \secref{sec:pair} we use the expansion over affine graphs of \secref{sec:graphs} to simulate this pair. We conclude the proof by choosing the parameters in \secref{sec:parameters}.

\providecommand{\Hyb}{\mathsf{Hyb}}

\subsection{Soundness and Post-Verified Knowledge} \label{sec:both}

Suppose we have extracted an encoding key $\padkey$ consistent with $\obfTest$. We can undo the encoding, discard the padding and apply the decoder of \lemref{lem:history}. A malicious prover, however, may have sent an arbitrary state alongside $\obfTest$.

We first bound the quality of the witness recovered \emph{after} verification in terms of the probability of passing the alternating tests. We then bound the probability of accepting a proof for which we fail to extract a key. Only the latter bound depends on the mode of the \CRSname.

\subsubsection{Decoding an accepted proof} \label{sec:knowledge}

Following \cite[Section~9]{BJRT}, we consider the following experiment. The extractor generates $\crs$ as in Step~\ref{step:setup} of \figref{fig:qma-protocol} and keeps the \NIWI extraction trapdoor $\nptd$. Given $\crs$, the prover submits $x$ and a proof. If the verifier accepts, the extractor receives the classical part $\header$ of the proof, which we call the \emph{header}, and the quantum state left by verification.

\lead{The extractor}
\begin{enumerate}
    \item Set $\certInput=\stmtprogram$ and $\npstmt=\NPinput$. Compute
    $$
        \certWitness=\NPExtract(\nptd,\npstmt,\classcert)
        \enspace .
    $$
    If $\certWitness$ is not a valid witness of the form $\honestwit$ for the first branch of \eqref{eq:OR}, output a fixed dummy state and halt.
    \item Apply $\padunitary^\dagger$ to the remaining state. Discard the first, third and fourth registers of \eqref{eq:encoding}.
    \item Apply the decoder of \lemref{lem:history} to the second register and output the resulting witness $\rho$.
\end{enumerate}

We measure the quality of $\rho$ by its acceptance probability $\tr(\witnessop{x}\cdot\rho)$ under the original verifier. Here $\rho$ is the marginal output conditioned on the setup, the preceding classical transcript, $x$, the header and acceptance. We trace out the prover's registers and the decoder's private outcomes. Since verification is block diagonal in the header, we may read the header before performing the quantum tests.

\begin{lemma}[Decoding an accepted proof]\label{thm:knowledge}
Fix a header for which $\NPExtract$ returns a valid first-branch witness. On a \noinst instance the acceptance probability is at most $e^{-\secparam}$. On any instance, if the proof is accepted with probability $p>0$, the post-verified extractor outputs a state $\rho$ satisfying
\begin{equation}\label{eq:quality-loss}
    \tr(\witnessop{x}\cdot\rho)
    \ge \frac{3}{4}\left(1-\frac{\ln(1/p)}{\secparam}-\histErr\right)
    \enspace .
\end{equation}
In particular, $p\ge e^{-\secparam/12}$ gives quality greater than $2/3+1/96$ whenever $\histErr<1/72$, which we assume below.
\end{lemma}

\begin{proof}
By \defref{def:io}, $\obfTest$ agrees with $\testcircuit$ even for maliciously chosen $\ioCoins$. By \secref{sec:acceptance}, we may check the padding first.

Suppose $p>0$. Condition on passing the classical and padding checks and take the marginal on the history register. The alternating measurements of \lemref{lem:alternating} now accept with probability $p'\ge p$. Their conditional output is precisely the input to Step~3, even if the history was entangled with the padding.

On a \noinst instance, $p\le p'\le(1-\histGap)^{\numSwitches}\le e^{-\secparam}$ since $\numSwitches=\secparam/\histGap$. On any instance, substituting $\numSwitches=16\secparam\numTimes^2$ and $\ln(1/p')\le\ln(1/p)$ in \lemref{lem:alternating} gives \eqref{eq:quality-loss}.
\end{proof}

\lead{Recovering an honest witness}
For the instantiation of \secref{sec:niwi}, $\NPExtract$ recovers the very key used by the honest prover. In the ideal implementation, conditioned on acceptance with positive probability, the joint state of the recovered witness and its reference is within trace distance
$$
    (\numSwitches+1)\sqrt{\histErr}+2\sqrt{8\witReject}
$$
of the original joint state. Indeed, purify the input. By \secref{sec:acceptance}, the displayed quantity bounds the Euclidean distance from the initial unit vector to the unnormalized accepting vector. The distance to the line spanned by the latter can only be smaller, and equals the trace distance between the normalized pure states. The decoder recovers the initial witness exactly (\lemref{lem:history}) and cannot increase trace distance.

Extraction consumes the proof. For a malicious proof we guarantee only the quality in \eqref{eq:quality-loss}. For example, if $\witnessop{x}=\diag(1,15/16)$, then $\ket{1}\in\im\witnessproj$. Its encoded history passes with probability at least $1-\numSwitches\histErr$, although the original verifier rejects it with probability $1/16$.

\subsubsection{Soundness and extraction in the two setup modes} \label{sec:reductions}

Consider $\queryBound$ adaptive attempts under one \CRSname. The prover may keep quantum memory and learns each public verdict. The verifier keeps the accepted proofs for extraction. By \defref{def:niwi}, except with probability $\errNP$ over setup, $\NPExtract$ returns a valid witness for \emph{every} accepting classical proof in the prescribed range.

Let $\exception$ be the event that we extract a valid second-branch witness from at least one accepted proof. In the \uniformMode, even the existence of such a witness is unlikely. In the \prgMode, the key observation is that given $\nptd$ we can efficiently test whether $\exception$ occurred.

\begin{theorem}[Both setup modes]\label{thm:dual}
Call an extraction \emph{deficient} if the verifier accepts and the extracted witness has quality below $2/3$. Let
\begin{equation}\label{eq:exception}
    \errEx=
    \begin{cases}
        \errUniform & \text{\uniformMode, any prover} \enspace ,\\
        \errUniform+\errPRG & \text{\prgMode, efficient prover} \enspace .
    \end{cases}
\end{equation}
Over the $\queryBound$ attempts, we have
\begin{equation}\label{eq:soundness}
\begin{aligned}
    \Pr[\text{some \noinst instance accepts}]
    &\le\errNP+\errEx+\queryBound e^{-\secparam} \enspace ,\\
    \Pr[\text{some extraction is deficient}]
    &\le\errNP+\errEx+\queryBound e^{-\secparam/12} \enspace .
\end{aligned}
\end{equation}

More precisely, suppose a prover in the \prgMode causes a false acceptance with probability $\varepsilon$. Set $b=\errNP+\queryBound e^{-\secparam}$. By running the prover once, we obtain a distinguisher for $\PRG$ with advantage at least $\pospart{\varepsilon-b-\errUniform}$.
The same bound holds if $\varepsilon$ is the extraction error, i.e., the probability of at least one deficient extraction, and $b=\errNP+\queryBound e^{-\secparam/12}$.
\end{theorem}

\begin{proof}

In the \uniformMode, $\exception$ implies that $\prgOutput$ has a preimage and hence $\Pr[\exception]\le\errUniform$.

\lead{Pseudorandomness}
Given a challenge $\prgOutput$, generate the \NIWI reference string independently, keeping $\nptd$. Give $\crs=\crstuple$ to the prover. Verify each proof and apply $\NPExtract$ to each accepted header. Output one if and only if some extraction returns $\simwit$ with $\PRG(\prgSeed)=\prgOutput$.

The two challenge distributions give exactly the two setup modes. Thus the distinguishing advantage is at least $\pospart{\Pr[\exception]-\errUniform}$, where the probability is in the \prgMode. The reduction does not have to decide whether $x$ is a \noinst instance, estimate the quality of a quantum state or guess an attempt. It adds one \NIWI setup and at most $\queryBound$ executions of verification, classical extraction and the branch check.

\lead{Putting the bounds together}
Thus $\Pr[\exception]\le\errEx$. For a valid first-branch extraction, fix the setup, preceding transcript, statement and current header. By \lemref{thm:knowledge}, a \noinst instance accepts with probability at most $e^{-\secparam}$. Likewise, if the conditional output quality is below $2/3$, acceptance has probability less than $e^{-\secparam/12}$. Averaging and taking a union bound over attempts gives $\varepsilon\le b+\Pr[\exception]$ in either case. We charge $\errNP$ only once, since the same setup serves all attempts.
\end{proof}

\lead{Consequences}
In the \uniformMode both guarantees are statistical. In the \prgMode, under our instantiation of $\PRG$, both guarantees rely only on the hardness of $\LWE$ against polynomial-time quantum algorithms, independently of the security of $\io$.

Keeping the protocol parameters fixed, we can choose any quality threshold $\theta<3/4$. By \eqref{eq:quality-loss}, the last term in the extraction error bound then becomes
$$
    \queryBound\exp\left(-\secparam\left(1-\frac{4\theta}{3}-\histErr\right)\right)
    \enspace ,
$$
using the largest $\histErr$ over the allowed lengths.

To obtain quality at least $1-\secparam^{-c}$ for any fixed integer $c\ge 1$, we change the amplification thresholds and increase the number of alternating tests (\appref{app:quality}). This preserves the extraction error bound in \eqref{eq:soundness}.

\subsection{Adaptive Multi-Theorem Zero Knowledge} \label{sec:reuse}\label{sec:simulation}

Interestingly, in the \prgMode, all our zero-knowledge guarantees, including those of \secref{section:extraction_and_privacy}, hold even if the verifier is given the seed $\prgSeed$ used to generate $\prgOutput$. Secrecy of the seed is required only for soundness and extraction.

Recall that the prover sends an encoded history state, an obfuscated circuit $\obfTest$ for checking it and a \NIWI proof $\classcert$ certifying $\obfTest$. In the \prgMode the simulator can certify any circuit of the prescribed size using the second branch of \eqref{eq:OR}. We first describe how it simulates the state and the circuit jointly.

\lead{The simulator $\cs_{\halfLen}$}
Sample a uniformly random $\halfLen$-dimensional subspace $S\le\Fq^{2\halfLen}$ and two independent uniform shifts $\vecA,\vecB\in\Fq^{2\halfLen}$. Write $\ket{S}=|S|^{-1/2}\sum_{\vecZ\in S}\ket{\vecZ}$. Output
\begin{equation}\label{eq:simulator}
    \left(X^{\vecA}Z^{\vecB}\ket{S},\io(\cosettest)\right)
    \enspace ,
\end{equation}
where $\cosettest$ checks membership in the support of the state in the requested basis. Namely,
\begin{align*}
    \cosettest(Z,\vecW)&=[\vecW\in\vecA+S] \enspace ,\\
    \cosettest(X,\vecW)&=[\vecW\in\vecB+S^\perp] \enspace .
\end{align*}
We describe $S$ by a canonical basis. Write $\cosetOutput$ for the joint output averaged over the simulator's coins.

\lead{Simulating a single pair}
Let $\Pair_x$ be the channel that prepares the real pair from a witness in register $W$. We use the following bound from \secref{sec:pair}.

For any joint state $\rho_{W,R}$, let $\witReject=1-\tr(\witnessop{x}\cdot\rho_W)$. Then
\begin{equation}\label{eq:single-pair}
    (\Pair_x\otimes\id_R)(\rho_{W,R})
    \approx_{2\errLocal+8\witReject}
    \cosetOutput\otimes\rho_R
    \enspace ,
\end{equation}
where $\errLocal$ is negligible for the parameters of \secref{sec:parameters}. In particular, $R$ may hold the entire memory of the adversary at the time of the request.

\lead{Simulating the entire proof}
Generate $\crs$ in the \prgMode, keeping the seed $\prgSeed$. On each request $x$, sample a fresh pair as in \eqref{eq:simulator} and denote its circuit by $\obfTest$. Set $\certInput=\stmtprogram$ and $\npstmt=\NPinput$. Compute
$$
    \classcert\leftarrow\NPProve(\npcrs,\npstmt,\simwit)
    \enspace .
$$
Send the pair together with $\classcert$. The same seed serves all requests.

\lead{Adaptive requests}
After seeing $\crs$, a \QPT adversary adaptively submits statements $x_i$ and registers $W_i$. It may keep a register $R_i$ entangled with $W_i$, repeat statements or stop at any point. In the real experiment each reply is generated honestly with fresh randomness. In the ideal experiment we discard $W_i$ and give only $x_i$ to the simulator. We compare the probabilities that the adversary outputs one.

For a polynomial bound $\queryBound\ge 1$ on the number of requests, let
$$
    \bar{\witReject}=\frac{1}{\queryBound}\sum_{i=1}^{\queryBound}
    \realavg\left[1-\tr(\witnessop{x_i}\cdot\rho_{W_i})\right]
    \enspace ,
$$
where the expectation is over the real experiment and a missing request contributes zero. Only the analysis uses $\queryBound$.

\begin{theorem}[Adaptive multi-theorem \ZK]\label{thm:adaptive}
The distinguishing advantage $p$ of any such adversary satisfies
\begin{equation}\label{eq:adaptive}
    p\le\errMode+\queryBound\left(\errWI+2\errLocal+8(\bar{\witReject}+\errMode)\right)
    \enspace ,
\end{equation}
where $\errLocal$ is the maximum of \eqref{eq:local-loss} over the allowed lengths and tests. Take $\errMode=0$ in the \prgMode. Under the assumptions of \secref{sec:assumptions} and the parameters of \secref{sec:parameters}, this gives adaptive multi-theorem \ZK whenever $\bar{\witReject}$ is negligible.
\end{theorem}

\begin{proof}
We replace the \emph{last} honest reply first. Thus, when the adversary chooses the witness for the request we are about to change, it has seen only honest replies.

Fix the adversary and consider the following hybrid processes, each outputting its final bit. For $j=1,\ldots,\queryBound$, let $i=\queryBound-j+1$.
\begin{itemize}
    \item $\Hyb_0$. The real experiment.
    \item $\Hyb_1$. Identical to $\Hyb_0$, except that we sample the \CRSname in the \prgMode, keeping $\prgSeed$.
    \item $\Hyb_{2j}$. Identical to $\Hyb_{2j-1}$, except that in reply $i$ we use $\simwit$ in the \NIWI proof. We still generate the pair honestly.
    \item $\Hyb_{2j+1}$. Identical to $\Hyb_{2j}$, except that in reply $i$ we discard $W_i$ and sample the pair from $\cs_{\halfLen}$. We use $\simwit$ to certify the new circuit.
\end{itemize}
In $\Hyb_{2j+1}$ we answer the first $i-1$ requests honestly and simulate the rest. A missing request contributes zero to the distinguishing advantage. Thus $\Hyb_{2\queryBound+1}$ is precisely the ideal experiment.

We now compare consecutive hybrids, giving the bounds for arbitrary $\bar{\witReject}$.\footnote{Throughout this section, $\approx_c$ refers to computational indistinguishability for parameters making the indicated loss negligible.}
\begin{itemize}
    \item $\Hyb_0\approx_c\Hyb_1$. By \eqref{eq:mode-loss} the loss is at most $\errMode$. To bound the mean rejection probability in $\Hyb_1$, consider a second test. Choose $i$ uniformly in $\{1,\ldots,\queryBound\}$, answer the first $i-1$ requests honestly and output one exactly if request $i$ occurs and the original $\QMA$ verifier rejects $W_i$. This test stops at request $i$, so it uses only one copy of each witness. Applying \eqref{eq:mode-loss} to this test bounds the new mean by $\bar{\witReject}+\errMode$.

    \item $\Hyb_{2j-1}\approx_c\Hyb_{2j}$. Both $\honestwit$ and $\simwit$ are valid witnesses for the same $\npstmt$, since the circuit is still honestly generated. The loss is at most $\errWI$ by witness indistinguishability.

    Indeed, given $\npcrs$, the reduction samples the seed itself. It answers the first $i-1$ requests honestly, prepares the real pair for request $i$ and submits $\npstmt$ and both witnesses to its challenger. It uses the challenge proof in reply $i$ and simulates all subsequent replies using $\prgSeed$. If request $i$ never occurs, it outputs a fixed bit.

    \item $\Hyb_{2j}\approx_c\Hyb_{2j+1}$. Fix the classical transcript through the choice of $x_i$, including the setup coins. Given either pair, we can prove the second branch using $\prgSeed$. Generating $\classcert$ and running the rest of the interaction thus constitute an efficient test of the pair and $R_i$.

    Let $\witReject_i$ be the expected rejection probability at request $i$ in $\Hyb_1$, counting a missing request as zero. The first $i-1$ replies in both hybrids are distributed exactly as in $\Hyb_1$. Hence, averaging \eqref{eq:single-pair} over transcripts, the loss is at most $2\errLocal+8\witReject_i$.
\end{itemize}
Since $\sum_i\witReject_i\le\queryBound(\bar{\witReject}+\errMode)$, summing the losses gives \eqref{eq:adaptive}. We never assume that a witness chosen after a simulated reply is valid.
\end{proof}

\subsection{Simulating the Encoded History State and the Circuit} \label{sec:pair}

We now prove \eqref{eq:single-pair}. Recall that $\cs_{\halfLen}$ samples a coset state and obfuscates a circuit checking membership in its two supports. The padded history state, however, may be far from a coset state.

For witnesses supported on $\im\witnessproj$, \lemref{lem:graphs} allows us to approximate the padded history by a linear combination of coset states, each passing the same two \emph{relaxed} tests. We first justify replacing the original tests by the relaxed ones (\secref{sec:relax}). We then simulate the encoding of each term together with the relaxed circuit and show that the same simulator works for their superposition (\secref{sec:coherence}).

\lead{A one-sided bound}
Recall from \secref{subsection:witnesses} that $\witnessproj$ projects onto the span of the eigenvectors of $\witnessop{x}$ with eigenvalue at least $7/8$. Thus $\rho_W$ has weight at most $8\witReject$ outside $\im\witnessproj$. Projecting a purification onto $\im\witnessproj$ would give us a loss of order $\sqrt{\witReject}$. To obtain the \emph{linear} dependence on $\witReject$ in \eqref{eq:single-pair}, we also bound the cross terms between $\im\witnessproj$ and its orthogonal complement.

Fix an efficient distinguisher that receives the pair and a register $R$, possibly entangled with $W$. Let $T_x$ be its acceptance effect on $W,R$ in the real experiment. In the simulation we discard $W$ and give the distinguisher a fresh sample from $\cs_{\halfLen}$, so its effect is $\id_W\otimes B_R$ for some effect $B_R$ on $R$. Both effects average over the fresh coins of their respective experiments.

\begin{proposition}[One-sided simulation]\label{prop:local}
Let $\errInner$ and $\errGraph$ be the costs of relaxing the tests and simulating a single graph, respectively, as given in \eqref{eq:inner-loss} and \eqref{eq:graph-loss}. For $\innerScale=\secparam+|x|$, set
\begin{equation}\label{eq:local-loss}
    \errLocal(\innerScale)=\errInner+\sqrt{(2^{\innerLen}-1)\histErr}
    +2^{(\histLen+\blockBits)/2}\sqrt{\errGraph^2+2\errGraph}
    \enspace .
\end{equation}
For every such distinguisher,
\begin{equation}\label{eq:oneside-pair}
    \norm{(T_x-\id_W\otimes B_R)\cdot(\witnessproj\otimes\id_R)}
    \le\errLocal(\innerScale)
    \enspace .
\end{equation}
\end{proposition}

Write $\Delta_x=T_x-\id_W\otimes B_R$ and $P_*=\witnessproj\otimes\id_R$. The bound is \emph{one-sided} in the following sense. In bounding $\abs{\bra{\eta}\Delta_x\ket{\psi}}$ for unit vectors $\ket{\eta},\ket{\psi}$, we require only $\ket{\psi}$ to lie in $\im P_*$. This will also be important for certified everlasting zero knowledge (\secref{sec:oneside}).

To deduce \eqref{eq:single-pair}, put $R_*=\id-P_*$ and write
$$
    \Delta_x=\Delta_x\cdot P_*+P_*\cdot\Delta_x\cdot R_*+R_*\cdot\Delta_x\cdot R_*
    \enspace .
$$
The first two terms have norm at most $\errLocal(\innerScale)$ by \eqref{eq:oneside-pair} and Hermiticity. Since $\Delta_x$ is a difference of effects, $\norm{\Delta_x}\le 1$. Thus the last term contributes at most $\tr(R_*\cdot\rho_{W,R})\le 8\witReject$ by \secref{subsection:witnesses}. It remains to prove \prpref{prop:local}.

\subsubsection{Relaxing the two tests} \label{sec:relax}

Recall the two relaxations of \eqref{eq:normal}. In the computational basis we allow a clause to fail if its block is zero. In the Hadamard basis we accept whenever the blocks are not all zero. We keep both outer padding checks.

The prover prepares all the blocks and the first padding register in the plus state. We can therefore make a random invertible linear change of coordinates on these qubits without changing their state. This will allow us to hide the extra accepting inputs of the $X$ test in a random subspace.

\lead{Hiding random subspaces}\label{sec:crypto}
We show how to hide a change to a circuit if every disagreement reveals a nonzero point in a random subspace. In \secref{sec:coherence} we will have two such subspaces, one for each basis. A disagreement may reveal a point in just \emph{one} of them, whereas evaluating the modified circuit may require \emph{both}.

We embed the same random string in all the subspaces. Given the embedding randomness, we can recover the string from any nonzero point in any one of them, and thus reconstruct them all.

We call a matrix over $\Fq$ with full column rank a \emph{frame}. Its columns form an ordered basis of its image.

\begin{lemma}[Random subspace hiding]\label{lem:hide}
Fix a trigger length $b$ as in \lemref{lem:trigger}. Let $\matJ_1,\ldots,\matJ_h$ be independent uniform frames of dimensions $D_i\times r_i$, where $r_i>0$ and $D_i\ge 2r_i+b-1$. Let $P$ be a circuit and let $C_{\matJ}$ be the circuit produced by an efficient deterministic algorithm given the tuple $\matJ=(\matJ_1,\ldots,\matJ_h)$. Suppose there is an efficient map $\pi$ such that for every tuple of frames and every input $w$,
\begin{equation}\label{eq:disagreement}
    C_{\matJ}(w)\ne P(w)
    \ \Longrightarrow\
    \pi(w)=(i,\vecU)\text{ with }0\ne\vecU\in\im\matJ_i
    \enspace .
\end{equation}
The circuit $P$, the algorithm generating $C_{\matJ}$, the map $\pi$ and any auxiliary quantum information are jointly independent of the frames. We allow the adversary to have all this information.

Then $\io(C_{\matJ})\approx_{\errSub}\io(P)$. Moreover, given $\io(C_{\matJ})$, the probability of efficiently finding \emph{any} pair $(i,\vecU)$ with $0\ne\vecU\in\im\matJ_i$ is at most $\errSub$. For both guarantees we may take
\begin{equation}\label{eq:frame-loss}
    \errSub=\errTrigger+\errIO
    \enspace ,
\end{equation}
where $\errTrigger$ is the loss of \lemref{lem:trigger} for a $b$-bit trigger.
\end{lemma}

\begin{proof}
\lead{Embedding the trigger}
View bit strings as coefficient vectors of polynomials over $\Fq$ and denote polynomial multiplication by $*$. Sample a single uniform $\vecT\in\bitstrings{b}$ and, independently for each $i$, a uniform $\matN_i\in\GL_{D_i}(\Fq)$. For $\vecZ\in\Fq^{r_i}$, set
\begin{equation}\label{eq:frame}
    \matJ_i\cdot\vecZ=\matN_i\cdot
    \begin{pmatrix}
        \vecZ\\
        \vecT*\vecZ\\
        0^{D_i-2r_i-b+1}
    \end{pmatrix}
    \enspace .
\end{equation}
The product occupies $b+r_i-1$ bits. For every fixed $\vecT$, the map inside the parentheses is linear and injective, so its matrix is a frame. Since $\GL_{D_i}(\Fq)$ acts transitively on such frames by left multiplication, the $\matJ_i$ are independent uniform frames even conditioned on $\vecT$.

\lead{Recovering the trigger}
Given $0\ne\vecU\in\im\matJ_i$, applying $\matN_i^{-1}$ gives us both $\vecZ$ and $\vecT*\vecZ$. Since $\vecZ\ne0$, polynomial division recovers $\vecT$. On an arbitrary input $(i,\vecU)$, return $\bot$ if the input is malformed, the padding is nonzero, $\vecZ=0$, the division has a nonzero remainder or the quotient does not fit in $b$ bits. Otherwise return the quotient padded to $b$ bits.

\lead{Applying the sparse random trigger}
Let $R(w)$ decode $\pi(w)$ as above, returning $\bot$ if $\pi(w)=\bot$. Consider the following hybrids, with the same auxiliary information in all three.
\begin{itemize}
    \item $\Hyb_0$. Output $\io(C_{\matJ})$.
    \item $\Hyb_1$. Obfuscate the following circuit. If $R(w)\ne\vecT$, output $P(w)$. Otherwise use $R(w)$ in place of $\vecT$ in \eqref{eq:frame} to reconstruct \emph{all} the frames and output $C_{\matJ}(w)$.
    \item $\Hyb_2$. Output $\io(P)$.
\end{itemize}
We pad only the circuits submitted to $\io$, so the second branch in $\Hyb_1$ evaluates the unpadded circuit. We now compare consecutive hybrids.
\begin{itemize}
    \item $\Hyb_0\approx_c\Hyb_1$. By \eqref{eq:disagreement}, every disagreement causes the trigger to fire. Conversely, whenever it fires, the reconstructed frames are correct. The two circuits thus agree everywhere and the loss is at most $\errIO$.
    \item $\Hyb_1\approx_c\Hyb_2$. Only the equality test uses the hardwired $\vecT$. The decoder and both branches use only the matrices $\matN_i$ and the fixed data of the lemma. These are jointly independent of $\vecT$ even together with the auxiliary information. Thus \lemref{lem:trigger} applies with loss $\errTrigger$.
\end{itemize}
For search, we check the adversary's answer using the actual frames in the first comparison. In $\Hyb_1$ we can predict $\vecT$ by decoding the reported pair $(i,\vecU)$ using $\matN_i^{-1}$ alone. Every successful answer gives a correct prediction, whichever frame the adversary chooses. By \lemref{lem:trigger} the prediction probability is at most $\errTrigger$. This proves \eqref{eq:frame-loss} for both claims.
\end{proof}

\lead{Changing the two tests}
We now implement the two relaxations, leaving the encoded state untouched.

Work in decoded coordinates. The first and third registers of \eqref{eq:encoding} together contain $\plusLen=\halfLen-\histLen+\blockBits$ copies of $\ket{+}$. Denote their joint $Z$ and $X$ labels by $\vecR$ and $\vecV'$, respectively, and those of the history by $\vecZ$ and $\vecY$. The fourth register and its check are unchanged.

Write $\cnfZ=\bigwedge_{j=1}^{\numClauses}C_j$. Sample a uniform full-row-rank matrix $\matH\in\Fq^{\blockBits\times\plusLen}$ and an independent uniform $\vecT\in\bitstrings{\innerLen}$. Divide $\matH\cdot\vecR$ into $\numClauses$ consecutive blocks of length $\innerLen$. Our aim is to allow a violation of $C_j$ whenever block $j$ equals $\vecT$. We change the $X$ test first. Had we changed the $Z$ test first, the base circuit in \lemref{lem:hide} would already depend on the frame $\matH^{\trans}$ we wish to hide.

Each hybrid outputs the pair together with $R$, for an arbitrary joint input on $W,R$.
\begin{itemize}
    \item $\Hyb_0$. Generate the pair honestly as in \figref{fig:qma-protocol}.
    \item $\Hyb_1$. Identical to $\Hyb_0$, except that in the $X$ test we replace $[\vecV'=0]\land\cnfX(\vecY)$ by
    \begin{equation}\label{eq:x-relax}
        \left([\vecV'=0]\land\cnfX(\vecY)\right)
        \lor [\vecV'\in\im\matH^{\trans}\setminus\{0\}]
        \enspace .
    \end{equation}
    \item $\Hyb_2$. Identical to $\Hyb_1$, except that in the $Z$ test we replace $\cnfZ(\vecZ)$ by
    \begin{equation}\label{eq:z-relax}
        \bigwedge_{j=1}^{\numClauses}
        \left(C_j(\vecZ)\lor[(\matH\cdot\vecR)_j=\vecT]\right)
        \enspace .
    \end{equation}
    \item $\Hyb_3$. Use the relaxed predicates $\relaxZ,\relaxX$ of \eqref{eq:normal} on the two logical registers, keeping the outer padding checks. Denote the resulting obfuscation, including decoding, by $\relaxedtest$.
\end{itemize}
We now compare consecutive hybrids.
\begin{itemize}
    \item $\Hyb_0\approx_c\Hyb_1$. On an $X$ input, decode and return the plus-register label $\vecV'$. On a $Z$ input, return $\bot$. Every disagreement gives a nonzero point in the image of $\matH^{\trans}$. Since the original circuit, encoding key and state are independent of $\matH$, \lemref{lem:hide} applies with one frame and the loss is at most $\errSub$.

    \item $\Hyb_1\approx_c\Hyb_2$. Fix $\matH$. On a $Z$ input, find the \emph{first} clause $C_j$ violated by $\vecZ$ and use $(\matH\cdot\vecR)_j$ as the guess for $\vecT$. Return $\bot$ if no clause fails or the input is in the $X$ basis.

    At a disagreement, \emph{every} violated clause has a block equal to $\vecT$, so the first one suffices. When the trigger fires, use the guess to check all clauses in \eqref{eq:z-relax}, keeping the padding check. Otherwise run the circuit of $\Hyb_1$. This gives a circuit equivalent to that of $\Hyb_2$. Switching to it by $\io$ and removing the trigger by \lemref{lem:trigger} cost at most $\errIO+\errTrigger$.

    \item $\Hyb_2\approx_c\Hyb_3$. Complete $\matH$ to the last $\blockBits$ rows of an invertible matrix $\matT$ on the plus registers. Change their computational-basis labels by the affine permutation
    $$
        \vecR\longmapsto\matT\cdot\vecR+
        (0^{\plusLen-\blockBits},\vecT,\ldots,\vecT)
        \enspace .
    $$
    The last $\blockBits$ coordinates now occupy the third register. Its $j$th block is zero exactly when $(\matH\cdot\vecR)_j=\vecT$. On Hadamard-basis labels the linear change is $\matT^{-\trans}$, which maps $\im\matH^{\trans}$ onto the last $\blockBits$ coordinates. The translation contributes only a phase. Thus we obtain precisely the two tests of $\Hyb_3$.

    This permutation fixes the joint plus state. Precomposing the encoder with its inverse multiplies $\matM$ on the right by a fixed invertible matrix and shifts the Pauli pad, up to a global phase. Hence the key remains uniform. The physical tests are unchanged, so switching circuit descriptions costs at most $\errIO$.
\end{itemize}
At the inner parameters, with $b=\innerLen$, the total loss is
\begin{equation}\label{eq:inner-loss}
    \errInner=\errSub+\errTrigger+2\errIO
    =2\errTrigger+3\errIO
    \enspace .
\end{equation}

\subsubsection{From one affine graph to a superposition} \label{sec:onegraph}\label{sec:coherence}

We have replaced the original tests by the relaxed ones, leaving the encoded state untouched. We now use the expansion of \lemref{lem:graphs}.

Call a state on the two logical registers \emph{fitting} if it is uniform on an affine subspace of dimension $\histLen$, up to a linear phase, and its $Z$ and $X$ supports satisfy $\relaxZ$ and $\relaxX$, respectively.

Fix a unit vector in $\im(\witnessproj\otimes\id_R)$. By \lemref{lem:history}, its history $\ket{\histState}$ passes $\cnfX$ with certainty and only the output clause of $\cnfZ$ can fail. Thus \lemref{lem:graphs} approximates the padded history $\ket{\paddedHist}=\plusIso\ket{\histState}$ by a linear combination $\ket{\graphSum}$ of fitting states with coefficients in $R$. By \eqref{eq:single-clause},
$$
    \norm{\ket{\graphSum}-\ket{\paddedHist}}^2
    =(2^{\innerLen}-1)\histReject\le(2^{\innerLen}-1)\histErr
    \enspace .
$$
Thus the error depends on the length of a \emph{single} block.

We first simulate the encoding of a single fitting state together with $\relaxedtest$. However, knowing a distinguisher's acceptance probability on each summand of \eqref{eq:expansion} does not determine its acceptance probability on the sum. To control the cross terms, we also show that given the same pair it is hard to find an outcome outside the support of the encoded state that passes even the outer padding check.

\lead{Simulating one graph}
Fix a fitting state $\ket{\fitState}$. For each key $\padkey$ and basis $\beta\in\testbits$, let $I_\beta$ project onto the span of the basis vectors in the support of $\encodediso\ket{\fitState}$, and let $P_\beta$ check only the outer padding. Since $\ket{\fitState}$ is fitting, the relaxed test accepts every label in this support.

\begin{lemma}[Simulation and points outside the supports]\label{lem:one}
Fix any fitting state $\ket{\fitState}$. Then
$$
    (\encodediso\ket{\fitState},\relaxedtest)\approx_{\errGraph}\cosetOutput
    \enspace .
$$
Moreover, given the pair on the left, the probability that an efficient adversary outputs a basis and a label passing the padding check but lying outside the corresponding support is at most $\errGraph$. Both claims allow quantum side information independent of the fresh encoding and obfuscation coins. At the outer parameters, with $b=\outerLen$ and $h=2$, we may take
\begin{equation}\label{eq:graph-loss}
    \errGraph=\errSub+\errIO
    =\errTrigger+2\errIO
    \enspace .
\end{equation}
\end{lemma}

\begin{proof}
\lead{Choosing coordinates}
An invertible affine permutation followed by a linear phase maps $\plus{\histLen}\ket{0^{\blockBits}}$ to $\ket{\fitState}$. Absorb this transformation into the encoder and express the predicates in the new coordinates. As before, the key remains uniform and the physical tests do not change.

Before encoding, the first $\halfLen$ qubits are now in $\ket{+}$ and the last $\halfLen$ in $\ket{0}$ (\figref{fig:supports}).
\begin{figure}[htbp]
\centering
\includegraphics[width=\drawingwidth]{figures/registers.pdf}
\caption{Coordinates adapted to a fitting state. The two upper padding checks define the code. The lower checks isolate a single state. The $\histLen$- and $\blockBits$-symbol gaps between the checks give the two independent frames in \eqref{eq:quotients}.}\label{fig:supports}
\end{figure}

Let $S$ be the span of the first $\halfLen$ columns of $\matM$. It is uniform, and the encoded state is exactly $X^{\vecA}Z^{\vecB}\ket{S}$. Fixing $S,\vecA,\vecB$ thus fixes the state and the simulator's circuit. The remaining randomness in $\matM$ will give us two independent frames, one for each basis.

\lead{The hybrids}
Consider the following three distributions.
\begin{itemize}
    \item $\Hyb_0$. Output $(\encodediso\ket{\fitState},\relaxedtest)$.
    \item $\Hyb_1$. Identical to $\Hyb_0$, except that we describe the circuit in the coordinates of \figref{fig:supports} before obfuscating it.
    \item $\Hyb_2$. Identical to $\Hyb_1$, except that we obfuscate $\cosettest$ of \eqref{eq:simulator}. This is exactly the output of $\cs_{\halfLen}$.
\end{itemize}
The first change preserves the functionality of the circuit. For the second we have to account for all the extra inputs accepted by the circuit in $\Hyb_1$. We show that each such input reveals a nonzero point in one of two independent random subspaces.

\lead{The two random subspaces}
Use a basis whose first $\halfLen$ elements span $S$, and the dual basis for Hadamard labels. In these coordinates,
$$
    \matM=\begin{pmatrix}\matU&\matV\\0&\matW\end{pmatrix}
    \enspace ,\quad
    \matM^{-\trans}=\begin{pmatrix}\matU^{-\trans}&0\\ *&\matW^{-\trans}\end{pmatrix}
    \enspace ,
$$
where $\matU,\matW$ are independent uniform invertible $\halfLen\times\halfLen$ matrices and $\matV$ is independently uniform.

On a $Z$ input, subtract $\vecA$ and keep the last $\halfLen$ coordinates, projecting modulo $S$. On an $X$ input, subtract $\vecB$ and keep the first $\halfLen$ dual coordinates, projecting modulo $S^\perp$. In either case the projection is zero exactly on the corresponding support.

Consider the labels passing the padding check. In the $Z$ basis the last $\halfLen-\blockBits$ decoded bits must vanish. In the $X$ basis the first $\halfLen-\histLen$ decoded bits must vanish. By the two block matrices above, the possible projections are precisely
\begin{equation}\label{eq:quotients}
\begin{aligned}
    \matJ_Z\cdot\vecZ&=\matW\cdot(\vecZ,0^{\halfLen-\blockBits})^{\trans}
    &&(\vecZ\in\Fq^{\blockBits}) \enspace ,\\
    \matJ_X\cdot\vecY&=\matU^{-\trans}\cdot(0^{\halfLen-\histLen},\vecY)^{\trans}
    &&(\vecY\in\Fq^{\histLen}) \enspace .
\end{aligned}
\end{equation}
Thus $\matJ_Z$ consists of the first $\blockBits$ columns of $\matW$, and $\matJ_X$ of the last $\histLen$ columns of $\matU^{-\trans}$. These are independent uniform frames.

\lead{Comparing consecutive hybrids}
\begin{itemize}
    \item $\Hyb_0\approx_c\Hyb_1$. Couple the keys by the change of coordinates above. The encoded states agree up to a global phase and the two circuits agree everywhere. Thus the loss is at most $\errIO$.

    \item $\Hyb_1\approx_c\Hyb_2$. Take $\cosettest$ as the base circuit of \lemref{lem:hide}. A disagreement must pass the padding check and lie outside the support. Hence the basis identifies a frame and the projection gives a nonzero point in that frame's image. The projection, the base circuit and the encoded state use only $S,\vecA,\vecB$, which are independent of the frames.

    It remains to generate the rest of the circuit from the two frames using independent coins. Complete each frame deterministically to an invertible matrix, placing its columns in the prescribed positions. Multiply on the right by a uniform invertible matrix fixing the corresponding standard basis vectors pointwise. Each completion arises from exactly one such multiplier and is therefore equally likely. Complete $\matW$ and $\matU^{-\trans}$ independently, recover $\matU$ and sample $\matV$ independently. Thus the loss is at most $\errSub$.
\end{itemize}
For search, we can check success in the first comparison given the key and the description of $\ket{\fitState}$. In $\Hyb_1$ we apply the same projection to the adversary's answer. Every successful answer yields a nonzero point, so the search guarantee of \lemref{lem:hide} gives the same bound $\errIO+\errSub$.
\end{proof}

\lead{Leaving the graph while staying in the code space}
We use the second part of \lemref{lem:one} to show that an efficient operation can put very little weight on states orthogonal to the encoded graph that still have the correct outer padding.

For a fixed key, the \emph{code space} consists of the encodings of all logical states with the prescribed outer padding. Let $C=\encodediso\cdot\encodediso^\dagger$ project onto this space and $C_{\fitState}=\encodediso\cdot\ketbra{\fitState}{\fitState}\cdot\encodediso^\dagger$ onto the encoded graph state. In the coordinates of \figref{fig:supports}, the four projectors $P_Z,P_X,I_Z,I_X$ commute. They check nested sets of zero qubits and nested sets of plus qubits on disjoint registers. In particular, $P_Z\cdot P_X=C$ and $I_Z\cdot I_X=C_{\fitState}$. Hence
\begin{equation}\label{eq:leakage}
    C-C_{\fitState}\preceq(P_Z-I_Z)+(P_X-I_X)
    \enspace .
\end{equation}
In particular, a state in the code space orthogonal to the encoded graph always passes the padding check but fails a uniformly chosen support check with probability at least $1/2$. This turns the search guarantee of \lemref{lem:one} into a bound on the weight an adversary can put on this subspace.

\begin{lemma}[Leaving a graph]\label{lem:leaving}
Consider an efficient quantum operation given $\relaxedtest$, with one designated $2\halfLen$-qubit output. Write $M_{\relaxedtest}$ for its success block, i.e., the map to the unnormalized successful output, including the workspace. For any independent unit auxiliary input $\ket{r}$, put $\ket{\graphstate}=\encodediso\ket{\fitState}\otimes\ket{r}$. Then
\begin{equation}\label{eq:leaving}
    \E_{\padkey,\relaxedtest}
    \norm{\left((C-C_{\fitState})\otimes\id\right)\cdot M_{\relaxedtest}\ket{\graphstate}}^2
    \le 2\errGraph
    \enspace .
\end{equation}
\end{lemma}

\begin{proof}
Run the operation. On success, measure the designated output in a uniformly chosen basis $\beta\in\testbits$ and report the basis and outcome. By \eqref{eq:leakage}, the probability of reporting a point outside the support that passes the padding check is at least half the left-hand side of \eqref{eq:leaving}. The squared norm already accounts for the probability of success. By \lemref{lem:one}, the probability of finding such a point is at most $\errGraph$.
\end{proof}

Both lemmas use only the dimensions of the registers and acceptance on the two supports of a fitting state.

\lead{Controlling interference between graphs}
We return to the superposition in \eqref{eq:expansion}. Our goal is to bound the cross terms between different graphs.

Fix the distinguisher of \prpref{prop:local}, including its advice in $R$. For a fixed classical circuit $\obfTest$, let $F_{\obfTest}$ denote its acceptance effect on the physical state and $R$. Write $E=\encodediso\otimes\id_R$ and define
\begin{equation}\label{eq:Delta}
\begin{aligned}
    T&=\E_{\padkey,\relaxedtest}\left[E^\dagger\cdot F_{\relaxedtest}\cdot E\right]
    \enspace ,\\
    \effectGap&=T-\id\otimes B_R
    \enspace .
\end{aligned}
\end{equation}
Thus $\effectGap$ compares the relaxed and simulated experiments on the logical registers and $R$. It is the \emph{same operator for every graph}, since the graph-dependent change of coordinates was internal to the proof of \lemref{lem:one}. We bound the entire column of $\effectGap$ corresponding to each graph. Simulation bounds the component along the graph, and \lemref{lem:leaving} bounds the orthogonal component.

\begin{lemma}[A column bound]\label{lem:column}
For a fitting state $\ket{\fitState}$, let $\graphEmbed{\fitState}\ket{r}=\ket{\fitState}\ket{r}$. Then
$$
    \norm{\effectGap\cdot\graphEmbed{\fitState}}^2
    \le\errGraph^2+2\errGraph
    \enspace .
$$
\end{lemma}

\begin{proof}
Write $J=\graphEmbed{\fitState}$ and let $H=J\cdot J^\dagger$ project onto $\im J$. Fix a unit vector $\ket{r}$ on $R$. We bound the two orthogonal components of $\effectGap\cdot J\ket{r}$ separately.

\lead{The component along the graph}
By simulation in \lemref{lem:one},
$$
    \abs{\bra{r}J^\dagger\cdot\effectGap\cdot J\ket{r}}\le\errGraph
    \enspace .
$$
In particular, we may take $\ket{r}$ to be an eigenvector of the Hermitian operator $J^\dagger\cdot\effectGap\cdot J$ of largest absolute eigenvalue. Since this operator averages over the fresh key and coins, we can supply such a vector as quantum advice independently of them. Hence $\norm{H\cdot\effectGap\cdot J}=\norm{J^\dagger\cdot\effectGap\cdot J}\le\errGraph$.

\lead{The orthogonal component}
The ideal effect $\id\otimes B_R$ leaves $\im J$ invariant. It therefore suffices to bound $(\id-H)\cdot T\cdot J\ket{r}$.

To apply \lemref{lem:leaving}, we realize the acceptance effect $F_{\relaxedtest}$ as the success block of an efficient operation. Run the distinguisher unitarily with clean workspace, project onto acceptance, undo the distinguisher and check that the workspace has returned to zero. For the unitary $U$ and acceptance projector $\accproj$, the success block is
$$
    (\id\otimes\bra{0})\cdot U^\dagger\cdot\accproj\cdot U\cdot(\id\otimes\ket{0})
    =F_{\relaxedtest}
    \enspace ,
$$
where $\ket{0}$ denotes the entire initial workspace.

Now $E\cdot J\ket{r}=\ket{\graphstate}$ and $E\cdot(\id-H)\cdot E^\dagger=(C-C_{\fitState})\otimes\id_R$. By convexity of the squared norm, the fact that $E$ is an isometry and \lemref{lem:leaving},
\begin{align*}
    \norm{(\id-H)\cdot T\cdot J\ket{r}}^2
    &\le\E_{\padkey,\relaxedtest}
    \norm{(\id-H)\cdot E^\dagger\cdot F_{\relaxedtest}\ket{\graphstate}}^2\\
    &\le 2\errGraph
    \enspace .
\end{align*}
Adding the two squared norms proves the lemma.
\end{proof}

\lead{Completing the proof of \prpref{prop:local}}
Replacing the original tests by those in \eqref{eq:normal} changes the averaged acceptance effect on $W,R$ by at most $\errInner$ in operator norm. Indeed, the reduction in \secref{sec:relax} allows an arbitrary joint input on $W,R$. In particular, we may supply a maximizing eigenvector of the difference of the averaged effects as quantum advice.

Let $\histiso$ map the witness to its history with $\blockBits$ copies of $\ket{+}$ appended, acting trivially on $R$. The remaining difference on $W,R$ is $\histiso^\dagger\cdot\effectGap\cdot\histiso$. For a unit vector in $\im(\witnessproj\otimes\id_R)$, denote its image under $\histiso$ by $\ket{\paddedHist}$. Since $\norm{\effectGap}\le 1$, \eqref{eq:single-clause} and \lemref{lem:column} give
\begin{equation}\label{eq:final-gap}
\begin{aligned}
    \norm{\effectGap\ket{\paddedHist}}
    &\le\norm{\ket{\paddedHist}-\ket{\graphSum}}+\norm{\effectGap\ket{\graphSum}}\\
    &\le\sqrt{(2^{\innerLen}-1)\histErr}
    +2^{(\histLen+\blockBits)/2}\sqrt{\errGraph^2+2\errGraph}
    \enspace .
\end{aligned}
\end{equation}
For the last inequality, apply \lemref{lem:column} to each graph in \eqref{eq:expansion}, with its coefficient vector on $R$ as input. By \lemref{lem:graphs}, the sum of the norms of these vectors is at most $2^{(\histLen+\blockBits)/2}$. This factor appears only once, since we expand only the vector on the right. Applying $\histiso^\dagger$ cannot increase the norm. Adding $\errInner$ proves \eqref{eq:oneside-pair}. \qed

\subsection{Parameters} \label{sec:parameters}

Each clause adds $\innerLen$ qubits to the padded history. Yet by \eqref{eq:final-gap} we need the error $\errGraph$ in \eqref{eq:graph-loss} to be exponentially small in the resulting length $\histLen+\blockBits$. Only the second application of \lemref{lem:hide} has to absorb this exponential loss. Thus we can choose $\innerLen$ first, construct the history, and only then choose $\outerLen$.

\lead{From advantage to length}
For $P\in\{\LWE,\io\}$, let $a_P(z)$ be the security parameter we use to obtain advantage at most $2^{-z}$. Under the bounds of \secref{sec:assumptions} we may take
\begin{equation}\label{eq:inverse-hardness}
 a_P(z)=\left\lceil z^{1/\alpha_P}\right\rceil \enspace ,\quad
 \auxBits(z)=\lweDim(\lweLevel(z))\log_2\lweModulus(\lweLevel(z)) \enspace .
\end{equation}
Thus $\auxBits(z)$ is the bit length of an $\LWE$ secret. We use power-of-two moduli, round up to the first supported parameter if necessary and take $\auxBits$ nondecreasing.

\lead{Choosing the two lengths}
For $\innerScale=\secparam+|x|$, take $\targetBits=\lceil\log_2(\innerScale+2)\rceil^2$. We choose the parameters so that each of the three terms in \eqref{eq:local-loss} is at most $2^{-\targetBits}$.
\begin{enumerate}
 \item Choose $\innerLen=\auxBits(\targetBits+4)$. Construct the history with $\histErr=2^{-\innerLen-2\targetBits}$ and set $\blockBits=\numClauses\innerLen$. This fixes $\histLen$ and $\blockBits$ without reference to the outer parameters.
 \item Set
 \begin{equation}\label{eq:outer-choice}
 \begin{aligned}
  \outerBits&=\histLen+\blockBits+2\targetBits+5 \enspace ,\\
  \outerLen&=\auxBits(\outerBits) \enspace ,\quad a=\ioLevel(\outerBits) \enspace ,\\
  \halfLen&=2\max(\histLen,\blockBits)+\outerLen-1 \enspace .
 \end{aligned}
 \end{equation}
 Use this single $a$ for every obfuscation at the given public lengths.
\end{enumerate}
The auxiliary $\LWE$ instances occur only in the proof. For each target $z\in\{\targetBits+4,\outerBits\}$ we use $\lweSamples=\auxBits(z)+z+1$ and $\lweSamplingErr\le 2^{-z}$. We assume hardness for these sample counts. Hardness for more samples suffices by discarding the excess.

\lead{Dimensions and simulation error}
By \lemref{lem:hide}, the inner frame requires $\plusLen=\halfLen-\histLen+\blockBits\ge 2\blockBits+\innerLen-1$. The outer frames require $\halfLen\ge 2\max(\histLen,\blockBits)+\outerLen-1$. Since $2\max(\histLen,\blockBits)\ge\histLen+\blockBits$ and $\outerLen\ge\innerLen$, the latter implies the former. Thus \eqref{eq:outer-choice} gives the smallest $\halfLen$ satisfying both requirements.

Since $2^{\auxBits(z)-\lweSamples+1}=2^{-z}$, \eqref{eq:trigger-loss} gives $\errTrigger\le 5\cdot 2^{-z}$ at each scale. Substituting in \eqref{eq:inner-loss} and \eqref{eq:graph-loss} gives
$$
 \errInner\le 13\cdot 2^{-\targetBits-4} \enspace ,\quad
 \errGraph\le 7\cdot 2^{-\outerBits} \enspace .
$$
In \eqref{eq:local-loss} the history term is at most $2^{-\targetBits}$. As $\errGraph\le1$, the graph term is at most
$$
 2^{(\histLen+\blockBits)/2}\sqrt{3\errGraph}
 \le \sqrt{21/32}\,2^{-\targetBits} \enspace .
$$
Consequently $\errLocal\le 3\cdot 2^{-\targetBits}$ in the ideal implementation. The square root in the graph term explains the $2\targetBits$ in \eqref{eq:outer-choice}.

\lead{Efficiency}
Since $\log(1/\histErr)$ is polynomial in $\innerScale$, so are $\histLen,\numClauses$ and $\numTimes$ by \lemref{lem:history}. Hence $\blockBits,\halfLen,a$ and $\numSwitches$ are polynomial as well. For fixed $(\secparam,|x|)$ we pad all circuits submitted to $\io$, including those in the proofs, to the same polynomial size. We give the circuit sizes and implementation precision in \appref{app:costs}. Since even the smaller target $\targetBits+4$ is superlogarithmic in $\innerScale$, the size bounds of \secref{sec:assumptions} cover all our reductions, including their advice.

\lead{Proof of \thmref{thm:main}}
Use \figref{fig:qma-protocol} in the \uniformMode with the parameters above. Completeness follows from \secref{sec:acceptance}, statistical soundness from \thmref{thm:dual} and adaptive multi-theorem zero knowledge from \thmref{thm:adaptive}. By \secref{subsection:witnesses}, this suffices for every problem in $\QMA$.\qed

%% file: 07-extraction_and_certified_privacy.tex
\section{Certified Everlasting Privacy} \label{section:extraction_and_privacy}

In this section we prove our second result, certified everlasting zero knowledge (\thmref{thm:everlasting-informal}).

By appending one quantum register to the proof, we allow the verifier to certify deletion with a classical message. We first consider a single proof (\secref{sec:return}) and then allow the verifier to interleave proof requests and certificates of deletion (\secref{sec:composition}). In \secref{sec:classical-memory} we show how the prover can keep only classical information after sending the proof.

\subsection{Certified Everlasting Privacy with Classical Certificates} \label{sec:return}

We modify the protocol of \figref{fig:qma-protocol} to obtain certified everlasting \ZK in the \prgMode and certified everlasting $\WI$ in either mode. The certificate of deletion is classical in both cases.

Suppose the verifier returns the proof to the prover. Having prepared the proof coherently, the prover can undo the preparation and check that all its ancillas are zero. To implement this check with a \emph{classical} reply, the prover keeps a computational basis copy of the header. It then suffices for the verifier to measure the header in the Hadamard basis and send the outcome. To return the encoded history state we use quantum teleportation \cite{BBCJPW}.

\subsubsection{The modification to the protocol} \label{sec:deletion}

In \figref{fig:deletion} the prover appends one register $T$ containing the verifier's halves of the EPR pairs. Setup and public verification are unchanged.

\paragraph{Ingredients and notation.}
\begin{itemize}
  \item Write $M=(H,Q)$ for the message in \figref{fig:qma-protocol}. The header $H=\header$ has padded length $\headerLen$. The register $Q$ holding the encoded state consists of $\proofQubits=2\halfLen$ physical qubits. All lengths are determined by $\secparam$ and $|x|$.
  \item Let $\proverIso\colon W\to P\otimes M$ be the isometry that runs the prover of \figref{fig:qma-protocol} coherently on the witness register $W$. The private register $P$ contains all random tapes and work registers, including a computational basis copy $C$ of $H$.
  \item For each proof, the prover locally prepares two $\proofQubits$-qubit registers $S,T$ in the state
  $$
    \bellState=2^{-\proofQubits/2}\sum_{\vecT\in\bitstrings{\proofQubits}}\ket{\vecT}_S\ket{\vecT}_T \enspace .
  $$
\end{itemize}

\begin{figure}[H]
\centering
\setlength{\fboxsep}{8pt}
\fbox{%
\begin{minipage}{\dimexpr\linewidth-2\fboxsep-2\fboxrule\relax}
\ifllncs\small\else\normalsize\fi
{\centering\textbf{Classical certification of deletion}\par}
\medskip
\textbf{Setup and inputs.} As in \figref{fig:qma-protocol}, in either mode.
\begin{enumerate}[label=\arabic*.]
  \item \textbf{Prove.} Apply $\proverIso$ to $W$ and independently prepare $\bellState$. Keep $P,S$ and send $(H,Q,T)$ to the verifier in a single message.
  \item \textbf{Verify.} Set $T$ aside and run Step~\ref{step:verify} of \figref{fig:qma-protocol} on $H,Q$. Measure only the pass bits and uncompute the workspace. Do not measure $H$ or keep a copy of it.
  \item \textbf{Delete.} Measure $H$ in the Hadamard basis to obtain $\vecZ$. Apply a \CNOT from each qubit of $Q$ to the corresponding qubit of $T$, followed by $\HH{\proofQubits}$ on $Q$. Measure $Q,T$ in the computational basis to obtain $\vecU,\vecV$, respectively. Send the prover the classical string
  $$
     \delCert=(\vecZ,\vecU,\vecV)\in\bitstrings{\headerLen+2\proofQubits}.
  $$
  \item \textbf{Check deletion.} Reject a malformed string. Copy $C$ into a fresh zero register $H'$ in the computational basis. Apply $Z^{\vecZ}$ to $H'$ and $Z^{\vecU} X^{\vecV}$ to $S$. Run the preparation circuit for $\proverIso$ backwards on $P,H',S$ and accept if all its initially clean ancillas are zero.
\end{enumerate}
The prover checks at most one certificate per proof, discards its entire private state for that proof, including the recovered witness register, and announces only the verdict.
\end{minipage}%
}
\caption{Adding a classical certificate of deletion to the protocol of \figref{fig:qma-protocol}.}
\label{fig:deletion}
\end{figure}

\lead{Completeness}
An honest certificate allows the prover to reconstruct exactly the state after successful verification.

Verification is block diagonal in $H$, so $C$ and $H$ still agree upon acceptance. For a header value $\vecW$, the Hadamard measurement contributes $2^{-\headerLen/2}(-1)^{\vecZ\cdot\vecW}$. Copying $C$ and applying $Z^{\vecZ}$ restores the header and cancels the phase. By the teleportation identity \cite{BBCJPW}, outcome $(\vecU,\vecV)$ transfers $Q$ to $S$ with operator $2^{-\proofQubits}X^{\vecV}Z^{\vecU}$. The correction undoes the Pauli operators. Both identities hold with arbitrary reference registers.

Let $\ket{\xi}$ be the unnormalized vector upon acceptance of the original proof, including the private workspace and a reference. For \emph{each} $\delCert$, the corrected vector is $2^{-\headerLen/2-\proofQubits}\ket{\xi}$ up to relabelling. Summing over $\delCert$, the probability that both the proof and the certificate are accepted is $\norm{(\proverIso^\dagger\otimes\id)\ket{\xi}}^2$. Since $\proverIso^\dagger$ is a contraction and recovers the input on the initial vector, \lemref{lem:completeness-gentleness} bounds this probability from below by
$$
 \left(\max\left\{0,1-(\numSwitches+1)\sqrt{\histErr}-2\sqrt{8\witReject}\right\}\right)^2 \enspace .
$$

\lead{Security of the underlying proof}
If the original verification effect is $E$, the new one is $E\otimes\id_T$. Even for a malicious proof entangled with $T$, discarding $T$ commutes with verification and post-verified extraction. Thus \thmref{thm:dual} holds with the same bounds. In particular, given statistical extraction for the \NIWI and correctness of the other primitives, soundness in the \prgMode still follows from the security of $\PRG$. Under our instantiation, this requires only polynomial hardness of $\LWE$.

Tracing out $P,S$ gives exactly the original proof tensored with $\id_T/2^{\proofQubits}$. Thus, in the experiment of \thmref{thm:adaptive}, which has no deletion queries, the reduction simply appends this mixed register to each issued proof. We allow deletion queries in \secref{sec:composition}.

\subsubsection{The two experiments} \label{sec:certgame}

We first consider a single proof. The receiver is efficient through certification and may be unbounded afterwards. Given the public string, efficient preprocessing chooses a classical statement $x$ and prepares the following registers from arbitrary joint advice independent of setup.
\begin{itemize}
    \item For $\WI$, preprocessing prepares $W_0,W_1,R$. In experiment $b$ the prover uses $W_b$ and privately discards $W_{1-b}$.
    \item For \ZK, preprocessing prepares $W,R$. The real prover uses $W$. In the ideal experiment preprocessing runs on the simulator's public string. We discard $W$ and give the simulator only $x$.
\end{itemize}
The registers may be arbitrarily entangled. The receiver gets $R$ and the proof. It may submit a classical certificate $\delCert$ and keep arbitrary quantum memory. On acceptance we release its final view, including the public string, transcript and any reference. On rejection or a missing certificate we output $\bot$.

Following \cite[Definition~4.1]{Pappu}, we compare these outputs in trace distance. In particular, we weight the successful views by their probabilities, without conditioning on a possibly rare acceptance.

Let $t$ be the mean rejection probability of the witness under $\witnessop{x}$, averaged over real setup and preprocessing. For $\WI$, average also over the two offered witnesses. Let $\vartheta=\errMode$ in the \uniformMode and $\vartheta=0$ in the \prgMode. Take $\errLocal$ to bound \eqref{eq:oneside-pair} over the allowed lengths and put
\begin{equation}\label{eq:certified-error}
 \errCE(t)=4\left(\sqrt{\errWI}+\errLocal+\sqrt{8t}\right) \enspace .
\end{equation}

\begin{theorem}[Certified privacy]\label{thm:ce}
In the certified everlasting privacy experiments for \figref{fig:deletion}, the trace distance between the two outputs, including failure, is at most
$$
 \begin{cases}
   \errCE(t) & \text{for \ZK in the \prgMode},\\
   2\errCE(t+\vartheta)+4\sqrt{\vartheta}
      & \text{for $\WI$ in either mode} \enspace .
 \end{cases}
$$
The simulator in the \prgMode samples the honest public distribution and invokes the receiver once.
\end{theorem}

\lead{The simulator}
Prepare the simulated proof of \secref{sec:reuse} coherently, using $\simwit$ for the \NIWI proof and keeping all random tapes and a copy of the header. Denote this purification by $\ket{\phi}$. Append a fresh $\bellState$ and send $H,Q,T$. On receiving a well-formed certificate, reconstruct $H'$ and correct $H',S$ as in \figref{fig:deletion}. Undo the preparation of $\ket{\phi}$ and test that \emph{all} its registers are zero. Reject malformed certificates.

\lead{From computational to statistical security}
In \secref{sec:reuse} we bounded the advantage of an efficient distinguisher. Here, once the receiver produces an accepted certificate, even an \emph{unbounded} distinguisher gets to see its entire remaining view.

Consider the two unnormalized vectors obtained by running the real and simulated deletion checks coherently and projecting onto success of the respective ancilla tests. We show that half the squared distance between these vectors is the difference in expected scores of an \emph{efficient} interference test on a single proof of \figref{fig:qma-protocol}. The test runs the receiver only up to certification. Thus we can use the computational assumptions to bound this distance and, in turn, the trace distance between the two views.

\lead{Reconstructing the message}
For an arbitrary efficient receiver, we can describe the reconstruction of the message by a single efficient isometry
$$
               A\colon M\otimes R\longrightarrow M'\otimes B
               \enspace .
$$
Here $M'=(H',S)$ is the reconstructed message. The same $A$ works for the prover and the simulator, without access to their private registers.
\begin{enumerate}
\item Copy the incoming $H$ into $H'$ in the computational basis, prepare $\bellState$ and give $H,Q,T,R$ to the receiver.
\item Run a dilation of the receiver. Keep the transcript and copy $\delCert$ to an inaccessible register to implement dephasing. Apply the corrections $Z^{\vecZ}$ on $H'$ and $Z^{\vecU} X^{\vecV}$ on $S$ controlled by $\delCert$.
\item Output $H',S$ as $M'$. Include all other registers in $B$, including the transcript and discarded work. For malformed or missing certificates use dummy correction bits and record an invalid flag.
\end{enumerate}

To justify the first step, observe that in \figref{fig:deletion} copying $C$ into $H'$ commutes with every operation of the receiver. We can thus make the copy before sending the proof. At that point $C=H$ in the computational basis in both preparations, so copying $H$ has exactly the same effect.

Identify $M'$ with $M$ and suppress identity factors on reference registers. The composition of the preparation, $A$ and the inverse preparation, projected onto success of the ancilla test, is
\begin{equation}\label{eq:contraction}
 F=(\proverIso^\dagger\otimes\id_B)\cdot(\id_P\otimes A)\cdot(\proverIso\otimes\id_R) \enspace .
\end{equation}
In other words, for a pure joint input $\ket{\psi}_{W,R}$ the unnormalized vector on passing the ancilla test is $F\ket{\psi}$. In the simulation we can set $W$ aside and discard it at the end. The corresponding vector is $G\ket{\psi}$, where
$$
 g=(\bra{\phi}\otimes\id_B)\cdot(\id\otimes A)\cdot(\ket{\phi}\otimes\id_R),
 \quad G=\id_W\otimes g \enspace .
$$
In both cases we obtain the successful view by projecting onto a present, well-formed certificate and tracing out $W$ and the inaccessible purifying registers. Both operations can wait until after we bound the distance.

\subsubsection{An interference test with one valid witness} \label{sec:oneside}

Our goal is to bound $\norm{(F-G)\ket{\psi}}$. We first express the real part of the inner product of $(F-G)\ket{\psi}$ with a vector $\ket{\eta}$ of our choice as the difference of two expected scores. We will then take $\ket{\eta}=(F-G)\ket{\psi}/2$, so that this inner product is half the squared norm we wish to bound.

Even if $\ket{\psi}$ contains a good witness, we have no such guarantee for $\ket{\eta}$. This is precisely why we proved the \emph{one-sided} bound in \prpref{prop:local}.

\begin{lemma}[Interference test]\label{lem:oneside}
Work in the \prgMode. The test may use $\prgSeed$, which can be sampled independently of the \NIWI setup. It has no access to $\nptd$. Suppose a polynomial-time circuit with quantum advice can coherently prepare a state with a success flag, such that the unnormalized component corresponding to success is
$$
 \frac{1}{\sqrt{2}}\left(\ket{0}\ket{\psi}_{W,R}+\ket{1}\ket{\eta}_{W,B}\right) \enspace ,
$$
where both vectors have norm at most one. Write $r^2=\E\norm{\ket{\eta}}^2$ and $t=\E\bra{\psi}\left((\id-\witnessop{x})\otimes\id_R\right)\ket{\psi}$, without conditioning on success. Then
\begin{equation}\label{eq:one-sided}
 \left|\realpart\E\bra{\eta}(F-G)\ket{\psi}\right|
 \le 2\errWI+2r\left(\errLocal+\sqrt{8t}\right) \enspace .
\end{equation}
There is no validity requirement on $\ket{\eta}$.
\end{lemma}

\begin{proof}
Submit $W$ in superposition to a single proof challenge for \figref{fig:qma-protocol}, as in \figref{fig:interference}. In arm zero apply $A$ to the message and $R$, preparing the additional register $T$ as part of $A$. In arm one leave the message and $B$ untouched. Pad the auxiliary wires to the same dimensions and measure the control in the Hadamard basis. If the preparation succeeded, assign scores $+1$ and $-1$ to outcomes $+$ and $-$, respectively. Otherwise, assign score zero. For a real proof the expected score is the real part of
$$
 \bra{\eta}(\proverIso^\dagger\otimes\id_B)\cdot
   (\id_P\otimes A)\cdot(\proverIso\otimes\id_R)\ket{\psi}
 =\bra{\eta}F\ket{\psi} \enspace .
$$
\begin{figure}[htbp]
\centering
\includegraphics[width=\drawingwidth]{figures/interference.pdf}
\caption{The interference test. The open control applies $A$ on arm zero. Its output $M'$ is the prover's local reconstruction. On arm one the original $M$ bypasses $A$. The dashed wire is inaccessible. Measuring the control takes an inner product over \emph{all} other wires, including $P$, which supplies the adjoint in \eqref{eq:contraction}.}\label{fig:interference}
\end{figure}

\noindent For a simulated proof, keep the discarded $W$ as an inaccessible register in the purification. The expected score is then $\realpart\bra{\eta}G\ket{\psi}$.

To obtain a binary test, output one on score $+1$, zero on score $-1$ and a uniform bit on score zero. Each of the following hybrids outputs this bit.
\begin{itemize}
    \item $\Hyb_0$. Run the test with an honest proof of \figref{fig:qma-protocol}.
    \item $\Hyb_1$. Identical to $\Hyb_0$, except that we use $\simwit$ in the \NIWI proof. We still generate the encoded state and $\obfTest$ honestly.
    \item $\Hyb_2$. Identical to $\Hyb_1$, except that we sample the pair from $\cs_{\halfLen}$ and use $\simwit$ to certify the new circuit. This is the test with a simulated proof.
\end{itemize}
We now compare consecutive hybrids.\footnote{As in \secref{sec:reuse}, we write $\approx_c$ for computational indistinguishability when the stated loss is negligible. We use $\approx_s$ analogously for statistical indistinguishability.} The change in expected score is twice the change in the probability of outputting one.
\begin{itemize}
    \item $\Hyb_0\approx_c\Hyb_1$. Even though we are measuring interference, one \emph{classical} \NIWI challenge suffices. Indeed, the prover keeps a copy of its random tapes. Tracing them out thus gives a classical average over the tapes even on the off-diagonal term $\ketbra{\psi}{\eta}$. Both witnesses for $\npstmt$ are available independently of $W$. By \defref{def:niwi} the expected score changes by at most $2\errWI$.

    \item $\Hyb_1\approx_c\Hyb_2$. Given the seed, we can generate $\classcert$ from the circuit alone. Fix the setup coins and statement. As in \secref{sec:pair}, let $\Delta_x$ be the difference of the acceptance operators of the binary test on the real and simulated pairs, with the control among the reference registers.

    Since the score observable is off diagonal in the control, the difference in expected scores is twice the real part of $\bra{1,\eta}\Delta_x\ket{0,\psi}$. Put $\Pi=\witnessproj\otimes\id_R$. Applying \eqref{eq:oneside-pair} to arm zero and using $\norm{\Delta_x}\le 1$ gives
    $$
        \left|\bra{1,\eta}\Delta_x\ket{0,\psi}\right|
        \le \norm{\ket{\eta}}\left(\errLocal\norm{\Pi\ket{\psi}}+\norm{(\id-\Pi)\ket{\psi}}\right) \enspace .
    $$
    Since $\E\norm{(\id-\Pi)\ket{\psi}}^2\le 8t$, Cauchy--Schwarz bounds the change in expected score by $2r(\errLocal+\sqrt{8t})$.
\end{itemize}
Adding the two bounds gives \eqref{eq:one-sided}. The expectation includes all flags, even those specifying the statement.
\end{proof}

\subsubsection{From interference to certified privacy} \label{sec:cewi}

\noindent\textit{Proof of \thmref{thm:ce}.}
We first show how to prepare the second arm of \lemref{lem:oneside} using the same copy of $\ket{\psi}$ as in the first arm. We then bound the trace distance for certified \ZK and derive certified $\WI$ in both modes.

\lead{\PrgMode}
Leave $\ket{\psi}$ untouched in arm zero. In arm one, use a fresh control in $\ket{+}$ to select the real or simulated preparation, apply $A$ and undo the chosen preparation, bypassing $W$ in the simulation. Align the output registers and flag success if the ancilla test passes and the fresh control gives $-$ in the Hadamard basis. The successful component in this arm is exactly $\ket{\eta}=(F-G)\ket{\psi}/2$. We never invert the preparation of $\ket{\psi}$.

Write $\kappa^2=\E\norm{(F-G)\ket{\psi}}^2$. In \lemref{lem:oneside} we have $r=\kappa/2$, so
\begin{equation}\label{eq:square}
 \frac{\kappa^2}{2}
 =\realpart\E\bra{\eta}(F-G)\ket{\psi}
 \le 2\errWI+\kappa\left(\errLocal+\sqrt{8t}\right) \enspace .
\end{equation}
Solving this quadratic gives $\kappa\le\errCE(t)/2$. Only the reduction uses coherent access to the receiver's circuit, and it does so a constant number of times. It never runs a distinguisher on the released view.

Let $\realView,\simView$ be the two subnormalized successful outputs. Including the remaining probability on $\bot$, the trace distance is
$$
 \frac{\norm{\realView-\simView}_1+|\tr(\realView-\simView)|}{2}
 \le \norm{\realView-\simView}_1 \enspace .
$$
For vectors $\ket{u},\ket{v}$ of norm at most one, $\norm{\ketbra{u}{u}-\ketbra{v}{v}}_1\le 2\norm{\ket{u}-\ket{v}}$. Apply this inequality to $F\ket{\psi}$ and $G\ket{\psi}$, then check the validity of $\delCert$ and discard the private registers. On the ideal side this gives precisely the simulator's successful view on the marginal of $R$. Averaging, including the classical setup and transcript, gives a distance of at most $2\kappa$ by convexity and Cauchy--Schwarz.

\lead{Witness indistinguishability in either mode}
Let $F_i$ be the success map on $W_i,R$, acting identically on the unused witness, and put $\kappa_{\mathrm{WI}}^2=\E\norm{(F_0-F_1)\ket{\psi}}^2$. In the \prgMode, both choices of witness give the same ideal map $\id_{W_0,W_1}\otimes g$. Apply \eqref{eq:square} to each choice. By the triangle inequality in root mean square and concavity of $\errCE$, we get $\kappa_{\mathrm{WI}}\le\errCE((t_0+t_1)/2)$, where $t_i$ is the mean rejection probability of witness $i$ in this mode.

To obtain $\WI$ in the \uniformMode we switch modes in two efficient tests. Neither involves the possibly unbounded distinguisher of the final views.
\begin{enumerate}
    \item Test a uniformly chosen offered witness with $\witnessop{x}$. This gives $(t_0+t_1)/2\le t+\vartheta$.
    \item Prepare $(F_0-F_1)\ket{\psi}/2$ as above, this time controlling which witness goes to the prover. The success flag has probability $\kappa_{\mathrm{WI}}^2/4$, so this probability changes by at most $\vartheta$.
\end{enumerate}
Both tests use only the public string and honest preparations. Thus in the original mode $\kappa_{\mathrm{WI}}\le\errCE(t+\vartheta)+2\sqrt{\vartheta}$. As above, the trace distance is at most $2\kappa_{\mathrm{WI}}$.\qed

\subsection{Interleaved Certificates and Immediate Verdicts} \label{sec:composition}

A verifier holding two proofs may use the verdict on the first certificate to decide how to process the second proof. We allow such interleaving throughout the interaction.

\begin{theorem}[Adaptive certification]\label{thm:adaptive-return}
Under one \CRSname an efficient environment may interleave at most $\queryBound$ adaptive proof requests with classical certificates of deletion. It receives an immediate verdict on each certificate and may submit at most one per session. It stays efficient until final release. Let $t$ be the mean witness rejection probability on real prefixes as in \secref{sec:reuse}, counting missing requests as zero. For $\WI$, average over both offered witnesses at each request, using the first witness for all earlier proofs.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If every issued proof has an accepted certificate of deletion, release the full final view. Otherwise output $\bot$. For certified \ZK in the \prgMode and certified $\WI$ in either mode, the trace distances are at most $\queryBound$ times the respective bounds of \thmref{thm:ce}.
\item If the full final view is released on every run, including failures and missing certificates, the computational \ZK distinguishing advantage in either mode is at most
\begin{equation}\label{eq:online-privacy}
 \vartheta+\queryBound\left(\errWI+2\errLocal+8(t+\vartheta)
                         +2\errCE(t+\vartheta)\right) \enspace .
\end{equation}
The simulator answers certification requests online.
\end{enumerate}
\end{theorem}

Each classical session identifier refers to independent prover coins and private registers. The environment may act jointly on all proofs and its memory and keep copies of every submitted string. When the prover closes a session, it reveals only the verdict.

\begin{proof}
As in \secref{sec:reuse}, we replace the last honest reply first. Here we replace an entire session, including the check of its certificate. The order is determined by the \emph{issuance} of the proofs, regardless of the order in which their certificates arrive.

Each hybrid outputs the view specified in the corresponding part of the theorem. For $j=1,\ldots,\queryBound$, let $i=\queryBound-j+1$.
\begin{itemize}
    \item $\Hyb_0$. Run the real experiment, using $W_0$ for every request in the case of $\WI$.
    \item $\Hyb_1$. Identical to $\Hyb_0$ in part~(i). In part~(ii) sample the \CRSname in the \prgMode and still answer all requests honestly.
    \item $\Hyb_{j+1}$. Identical to $\Hyb_j$, except that in session $i$ we use the simulator of \secref{sec:certgame} for \ZK or the second witness $W_1$ for $\WI$. If request $i$ is never made, the two hybrids agree.
\end{itemize}
Thus $\Hyb_{\queryBound+1}$ is the ideal experiment for \ZK and the experiment using $W_1$ throughout for $\WI$.

In part~(ii), $\Hyb_0\approx_c\Hyb_1$ by \eqref{eq:mode-loss}, with loss at most $\vartheta$. The reduction runs the entire honest interaction, including certificate checks. As in \secref{sec:reuse}, testing a random input bounds the new mean rejection probability by $t+\vartheta$.

\lead{Deferring the check of certificate $i$}
We would like to compare $\Hyb_j$ and $\Hyb_{j+1}$ by treating the rest of the interaction as the receiver in \thmref{thm:ce}. The difficulty is that this receiver may need the verdict for session $i$ to continue.

Fix a bit $b$. Upon receiving the certificate for session $i$, record it and immediately announce $b$. If no certificate arrives, announce nothing. Run every other session as prescribed by the hybrids. Only at the end submit the recorded certificate, if any, for the actual check.

Let $\acceptedView{b}$ be the subnormalized final view on acceptance by the deferred check, which requires a present, well-formed certificate. The check acts only on the private registers of session $i$ and a copy of the classical certificate. It therefore commutes with the rest of the interaction once we fix the announced verdict, even if the outstanding proofs are entangled.

For \ZK in the \prgMode, \lemref{lem:oneside} allows the receiver to use $\prgSeed$ to simulate later proofs. For $\WI$ in either mode it uses only public information and ordinary prover workspaces. Thus for each $b$ we can apply \thmref{thm:ce} to the experiment with the deferred check.

\lead{Comparing consecutive hybrids}
Let $t_i$ be the mean input rejection probability at request $i$ in $\Hyb_1$, with the conventions of the theorem. The interaction up to this request is distributed exactly as in $\Hyb_1$ in both hybrids. A missing request contributes zero.
\begin{itemize}
    \item $\Hyb_j\approx_s\Hyb_{j+1}$ in part~(i). If proof $i$ was issued, success requires that its certificate be accepted. We can therefore take $b=1$ and map failures in any other session to $\bot$. This cannot increase trace distance. The loss is at most the corresponding bound of \thmref{thm:ce} at $t_i$.

    \item $\Hyb_j\approx_c\Hyb_{j+1}$ in part~(ii). We must now account for both verdicts. Let $\allView{0}$ be the view when we force verdict zero and omit the deferred check, discarding the private registers of session $i$. Include runs with a missing or malformed certificate. In each hybrid the actual unconditioned view satisfies
\begin{equation}\label{eq:feedback}
 \fullview=\underbrace{\allView{0}-\acceptedView{0}}_{\text{failure or no submission}}+
                  \underbrace{\acceptedView{1}}_{\text{success}} \enspace .
\end{equation}
    Indeed, once we discard the tested registers, omitting the check amounts to summing over its two outcomes. Subtracting $\acceptedView{0}$ leaves precisely the runs in which announcing zero was correct or no certificate was submitted. The remaining runs contribute $\acceptedView{1}$.

    For $\allView{0}$ we can discard the private registers of session $i$ at issuance. This leaves the original proof tensored with $\id_T/2^{\proofQubits}$. The reduction of \secref{sec:reuse} can append this register locally. Given $\npcrs$, it samples the seed itself and can thus simulate subsequent sessions without $\nptd$. The loss is at most $\errWI+2\errLocal+8t_i$.

    For each $\acceptedView{b}$, extend the final test to reject $\bot$. By \thmref{thm:ce} the loss is at most $\errCE(t_i)$ per term.
\end{itemize}
In part~(i) the mean of the $t_i$ is $t$. In part~(ii) it is at most $t+\vartheta$. Summing over $i$ and using concavity of $\errCE$ gives both claims.
\end{proof}

\subsection{Eliminating the Prover's Quantum Memory} \label{sec:classical-memory}

In \figref{fig:deletion} the prover keeps its workspace $P$ and its halves $S$ of the EPR pairs until it receives the certificate of deletion. We can eliminate this quantum memory by having the prover encrypt $P,S$ and send the ciphertext along with the proof. The verifier then evaluates the deletion check homomorphically and returns the encrypted outcome together with a verifiable log of the evaluation.

There are two difficulties. First, undoing the preparation recovers a quantum witness, whereas we want the verifier's reply to be classical. Second, the simulator must delegate a \emph{different} check without revealing which check it delegates. We use teleportation to handle the witness and include the description of the check in the encrypted data.

In the proof of \thmref{thm:ce} we bounded the trace distance by analyzing an efficient interference test. We can thus use the \emph{computational} security of delegation to compare the probabilities of a single outcome of such a test and still obtain \emph{statistical} privacy after certification.

\subsubsection{Verifiable delegation} \label{sec:delegation}

We use verifiable quantum homomorphic encryption with a classical secret key and correctness for plaintexts entangled with an arbitrary reference. For circuits that measure every output, both the reply and verified decryption must be classical.

We recall the IND-VER game of Alagic, Dulek, Schaffner and Speelman \cite[Game~1, Figure~2]{ADSS}. Given a quantum evaluation key, the adversary supplies a plaintext $X$ and keeps a possibly entangled reference. It receives a ciphertext and specifies a circuit, an evaluation log and a claimed encrypted output. The challenger returns a verification flag and an output. The adversary then outputs a bit.

The two games differ as follows.
\begin{itemize}
    \item \textbf{Real game.} The challenger encrypts $X$ and runs verified decryption on the claimed evaluation.
    \item \textbf{Ideal game.} The challenger sets $X$ aside, encrypts zeros and verifies the evaluation on this dummy encryption. Upon acceptance it returns the result of applying the specified circuit to $X$.
\end{itemize}
On rejection both games return a fixed dummy output. Let $\Delta$ bound the absolute difference in the probabilities that the adversary outputs one. For adaptively chosen lengths, we sum the gaps of the tests for each possible length, scoring zero on a mismatch. The reduction can set the fresh evaluation key aside until the request, so the choice of length is independent of this key. By IND-VER security, $\Delta$ is negligible.

\subsubsection{The compiler} \label{sec:compiler}

We use the same public circuit for checking deletion in the real and simulated experiments. The encrypted program tells the circuit which preparation to undo.

Let $w$ be the number of witness qubits. Write $\proverIso_0=\proverIso$ for the honest preparation and $\proverIso_1\ket{\xi}=\ket{\xi}\otimes\ket{\phi}$ for the preparation that leaves the witness untouched and prepares the simulated proof of \secref{sec:certgame}. Pad both to the same registers. For a fixed public string and statement $x$, we implement both preparations by a single reversible circuit $V$ controlled by an $m$-bit program.
$$
 V=\sum_{p\in\bitstrings{m}}\ketbra{p}{p}\otimes V_p
 \enspace ,\quad
 V_{p_j}\left(\ket{\xi}\ket{0\cdots 0}\right)=\proverIso_j\ket{\xi}
 \enspace .
$$
The prover uses $p_0=0^m$ and the simulator uses $p_1=(1,\prgSeed)$ in a fixed $m$-bit encoding. We require the program to be a read-only control on the \emph{entire} input space. Thus, even on an arbitrary reconstruction, applying $V^\dagger$ and projecting the initially clean ancillas onto $\ket{0\cdots 0}$ implements $\proverIso_j^\dagger$ and preserves $\ket{p_j}$. We compile $V$ into Clifford and $T$ gates and use the inverse of the same circuit, accounting for synthesis errors as in \secref{sec:assumptions}.

\begin{enumerate}
\item \textbf{Prove and verify.} Run $V$ with $p_0$ and the witness. In the simulation run it with $p_1$ and $\ket{0^w}$. Prepare $\bellState$ as in \figref{fig:deletion} and an independent maximally mixed $w$-qubit register $A$. Generate fresh delegation keys for the public circuit bounds at this length. Encrypt $P,S,A$, the program register and all required zero registers, including $H'$, as one plaintext $X$. Send $(H,Q,T)$ together with the ciphertext and evaluation key. Keep only the classical information needed for verified decryption. Public verification acts on $H,Q$ as before.

\item \textbf{Delete.} Obtain $\delCert=(\vecZ,\vecU,\vecV)$ as in \figref{fig:deletion}. Homomorphically evaluate the circuit $D_{\delCert}$ described below and return $\delCert$, the classical evaluation log and the encrypted outcomes. The circuit first performs the check of \figref{fig:deletion} using the encrypted program. Copy $C$ into $H'$, apply $Z^{\vecZ}$ to $H'$ and $Z^{\vecU}X^{\vecV}$ to $S$, and apply $V^\dagger$ to the program and reconstructed preparation. Measure the initially clean ancillas in the computational basis.

    To obtain an entirely classical output, Bell-measure the recovered witness register against $A$, in the order of $Q,T$ in \figref{fig:deletion}. Measure the entire program in the Hadamard basis. Measure any remaining work and output all the outcomes.

\item \textbf{Check deletion.} Reconstruct $D_{\delCert}$ locally. Reject malformed messages. Accept exactly if verified decryption for this circuit accepts and the clean ancillas give all zeros. Ignore the Bell and program outcomes. Check once, discard the record and announce only the verdict.
\end{enumerate}

\subsubsection{Security of the compiler} \label{sec:compiler-security}

We first bound the change in the single-proof guarantee of \thmref{thm:ce}. We then apply the argument of \secref{sec:composition} to interleaved sessions.

\begin{theorem}[Classical prover memory]\label{thm:classical-memory}
The prover keeps only classical information after sending the proof and checks a classical certificate of deletion. Public verification is unchanged. The joint completeness bound of \secref{sec:deletion} holds up to the correctness error of delegation. For either comparison in \thmref{thm:ce}, write $B(t)$ for its trace distance bound. The new bound is
$$
 \sqrt{B(t)^2+16\Delta}\le B(t)+4\sqrt{\Delta} \enspace .
$$
Part~\textup{(i)} of \thmref{thm:adaptive-return} holds with this new bound per request. In part~\textup{(ii)} add $\queryBound(8\sqrt{\Delta}+2\Delta)$ to \eqref{eq:online-privacy}.
\end{theorem}

\begin{proof}
Tracing out the additional registers leaves exactly the message of \figref{fig:deletion}. For honest deletion we may perform the measurements giving $\delCert$ before encrypting $X$, since these operations act on disjoint registers. Correctness of delegation in the presence of a reference then gives the original check.

\lead{From IND-VER to statistical privacy}
We will give an efficient IND-VER adversary whose output is a single bit. In the ideal game we can bound the probability that it outputs one using the interference argument of \secref{sec:cewi}. In the real game we show that four times the square root of this probability bounds the trace distance between the two views, including failure.

The prover ignores the Bell and program outcomes. In the reduction, however, we purify $A$ and use the Bell outcome to teleport the recovered witness to a private register. Measuring the program in the Hadamard basis erases the choice of check up to a known phase. We can therefore make the real and simulated computations interfere even though the verifier returns only classical information.

\lead{An efficient test}
Consider first \ZK in the \prgMode. Our IND-VER adversary samples the setup, keeps a copy of both programs and runs preprocessing once. It prepares a control $J$ in $\ket{+}$ and a zero register $E$ of width $w$. On arm one it swaps $W,E$. It writes $p_j$ into the program on arm $j$ and applies $V$ to the program, $W$ and clean ancillas. Thus on arm zero the prover uses the original witness, whereas on arm one the simulator acts on zeros and $E$ holds the original witness.

The adversary purifies $A$ with a private EPR partner $D$ and submits $X$ to the challenger, keeping $J,D,E$ private. It gives the receiver its memory, $H,Q,T$, the ciphertext and the evaluation key.

It records the receiver's classical reply, including the log, and submits the evaluation for $D_{\delCert}$. On a missing or malformed reply it submits a legal dummy evaluation and outputs zero. It also outputs zero on rejection or a nonzero clean ancilla.

Otherwise, given program outcome $\vecR$ and Bell outcome $(\vecA,\vecB)$, it applies the phase $(-1)^{\vecR\cdot(p_0\oplus p_1)}$ to arm one, applies $Z^{\vecA}X^{\vecB}$ to $D$ and swaps $D,E$ on arm one. Finally, it measures $J$ in the Hadamard basis and outputs one exactly on outcome $-$. Write $p_-^{\mathrm{real}}$ and $p_-^{\mathrm{ideal}}$ for the probabilities of this event in the respective games. All the corrections use the decoded outcomes supplied by the challenger. The adversary never receives the delegation secret key.

\lead{The ideal game}
The challenger evaluates $D_{\delCert}$ on the withheld plaintext only upon acceptance of the dummy evaluation. Thus we can include key generation, encryption of zeros and verification of the dummy evaluation in the receiver of \secref{sec:certgame}. It keeps the full transcript and reports $\delCert$ only if the message is well formed and authentication succeeds. It discards the decoded dummy output. Since $P,S$ are withheld, the argument for copying $H$ before running this receiver applies unchanged.

Fix the program and Bell outcomes. On arm $j$ the program contributes $2^{-m/2}(-1)^{\vecR\cdot p_j}$. The phase correction makes this factor common. By the teleportation identity the Bell measurement and correction transfer the logical output to $D$ with amplitude $2^{-w}$. After the controlled swap, $E$ is zero on both arms. Up to these common factors the successful arms are precisely $F\ket{\psi}$ and $G\ket{\psi}$ of \secref{sec:certgame}, restricted to a valid return. Projecting $J$ onto $\ket{-}$ gives half the difference of the two vectors, including the normalization of $J$. Summing the squared norms over the $2^{m+2w}$ outcomes cancels the common factors. Thus by \eqref{eq:square} and IND-VER,
$$
 p_-^{\mathrm{ideal}}\le\frac{1}{4}\E\norm{(F-G)\ket{\psi}}^2
 \le\frac{B(t)^2}{16} \enspace ,\quad
 p_-^{\mathrm{real}}\le p_-^{\mathrm{ideal}}+\Delta \enspace .
$$
For $\WI$, route $W_j$ to the preparation and the other witness to $E$, using $p_0$ on both arms. Undo the routing on $D,E$ after correction. The same calculation uses $F_0,F_1$ and the bound $\kappa_{\mathrm{WI}}\le B(t)/2$ of \secref{sec:cewi}.

\lead{The real game}
Let $\Omega$ be the subnormalized state of $J$ and the receiver's entire view on successful certification just before measuring $J$. Its computational basis diagonal blocks are $\rho_0/2,\rho_1/2$ for the two successful views. Indeed, fixing $j$ gives exactly that experiment, since the corrections act only on private registers and tracing out the purifying partner gives the prescribed mixed input. Write $\Omega_{ij}=\bra{i}\Omega\ket{j}$ in the Hadamard basis. Factoring $\Omega=Y\cdot Y^\dagger$ and applying Cauchy--Schwarz to the two block rows of $Y$ gives
$$
 \norm{\rho_0-\rho_1}_1
 =2\norm{\Omega_{+-}+\Omega_{-+}}_1
 \le 4\sqrt{\tr(\Omega_{++})\tr(\Omega_{--})}
 \le 4\sqrt{p_-^{\mathrm{real}}} \enspace .
$$
As in \secref{sec:cewi}, this also bounds the trace distance including failure. Substituting $p_-^{\mathrm{real}}\le B(t)^2/16+\Delta$ gives the claimed bound for the entire view, including the log.

\lead{Interleaving}
Defer the check of the certificate being considered as in \secref{sec:composition}. Since $B(t)^2$ is concave in $t$ for both comparisons, so is $\sqrt{B(t)^2+16\Delta}$. The same averaging proves part~(i).

For part~(ii), recall from \eqref{eq:feedback} that we express the verifier's entire view as $\allView{0}-\acceptedView{0}+\acceptedView{1}$.

In $\acceptedView{b}$ we announce verdict $b$ upon receiving the certificate and consider only runs in which the deferred check accepts. Thus, by the single-proof bound above, we lose at most an additional $4\sqrt{\Delta}$ for each $b\in\{0,1\}$.

It remains to consider $\allView{0}$, where we announce rejection upon receiving the certificate and omit the check altogether. We can thus replace the auxiliary ciphertext by an encryption of zeros on each side, losing at most $\Delta$ per replacement by ignoring the verified output in IND-VER. The remaining extra registers can be generated independently and the original comparison applies.
\end{proof}

\lead{The other guarantees}
Discarding the extra registers commutes with public verification and post-verified extraction. Without deletion queries, the simulator can append a fresh evaluation key and an encryption of zeros to the simulated reply of \figref{fig:deletion}. In each hybrid of \secref{sec:reuse}, replace the auxiliary ciphertext of the last honest reply by this dummy encryption before changing the proof. This adds $\queryBound\Delta$ to \eqref{eq:adaptive}.

\subsubsection{Instantiation} \label{sec:delegation-instantiation}

We instantiate verifiable delegation with $\mathsf{TrapTP}$ of Alagic et al.~\cite{ADSS}, using the leveled homomorphic encryption scheme of Brakerski and Vaikuntanathan \cite{BV} for its classical computations. Since the delegated circuit measures all its outputs, the reply and its verification are classical.

For this instantiation we assume hardness of decisional $\LWE$ against \QPT algorithms with polynomially many samples per secret, Gaussian width $n$ and power-of-two modulus $\lweModulus(n)=\Theta(n^{5/2}\log n)$ at dimension $n$. Polynomial hardness suffices for these sample counts. In \appref{app:delegation} we give the parameters and verify correctness for every evaluation tape supplied by the verifier.

\noindent\textit{Proof of \thmref{thm:everlasting-informal}.}
Use \figref{fig:deletion} in the \prgMode and apply the compiler of \secref{sec:compiler}. By \thmref{thm:classical-memory}, the prover keeps only classical information and checks a classical certificate. Public verification is unchanged, so computational soundness follows from \thmref{thm:dual} under polynomial hardness of $\LWE$ alone. Completeness follows from \secref{sec:deletion} and correctness of delegation. By part~\textup{(i)} of \thmref{thm:adaptive-return} and \thmref{thm:classical-memory}, the trace distance for $\queryBound$ requests is at most
$$
    \queryBound\big(\errCE(t)+4\sqrt{\Delta}\big) \enspace .
$$
This is negligible for negligible $t$ by \secref{sec:parameters} and IND-VER security. The choice of verifier in \secref{subsection:witnesses} suffices for every problem in $\QMA$.\qed

\subsection{Discussion} \label{subsection:discussion}
In the \prgMode the simulator can use the second branch of \eqref{eq:OR} while sampling the \CRSname from its honest distribution. An unbounded prover can also find a witness for this branch by exhaustive search, even for a circuit that accepts every input.

It remains open whether one can obtain certified everlasting \ZK together with statistical soundness under a reusable classical \CRSname.

A second question is whether one can avoid the exponential loss in \eqref{eq:final-gap}. We incur this loss when we pass from simulation for a single affine graph to simulation for a superposition of graphs.

%% file: 08-appendix.tex
\section{Supplementary Proofs} \label{section:appendix}

We prove \lemref{lem:history} on witness recovery in \appref{app:history} and give the proof length and verification cost in \appref{app:costs}. In \appref{app:delegation} we instantiate the verifiable delegation scheme used in \secref{sec:classical-memory}.

\subsection{From an Amplified Verifier to Two \CNFs} \label{app:history}

\noindent\textit{Proof of \lemref{lem:history}.}
We first amplify the verifier and then use the construction of Ma and Natarajan \cite{MN} to obtain the two \CNFs. The key observation for recovery is that if the odd and even clock sites each form a unary string, exactly one check is active in each basis. This allows us to bound the recovery error without introducing an additional factor for the number of clauses.

\lead{Amplification}
We amplify between the thresholds $3/4$ and $7/8$ of $\witnessop{x}$. The upper threshold guarantees high acceptance on all of $\im\witnessproj$. The lower one will give us a bound on the quality of the recovered witness for the original verifier. We may assume $\histErr\le1/3$, decreasing it if necessary.

We use Marriott--Watrous amplification \cite[Theorem~3.3]{MW}, deferring all measurements. On an eigenvector of eigenvalue $p$, the number of agreements between consecutive outcomes in $R$ comparisons is distributed as $\mathrm{Bin}(R,p)$. For thresholds at distance $g$, we take $R=2\lceil g^{-2}\ln(2/\histErr)\rceil$ and compare the fraction of agreements with their midpoint. By Hoeffding's inequality, each error is at most $\exp(-Rg^2/2)\le\histErr/2$. The amplified acceptance operator is a polynomial in $\witnessop{x}$, so the same bounds hold on the corresponding spectral subspaces.

Here $g=1/8$. For the initial amplification in \secref{subsection:witnesses}, starting with completeness $2/3$ and soundness $1/3$, we use $g=1/3$ and target error $2^{-\lceil\log_2(\secparam+2)\rceil^2}$.

For a verifier of size $G_0$ and width $W_0$ this costs $G=O(R(G_0+W_0))$ gates and $O(W_0+R)$ wires. Each comparison uses the verifier or its inverse and at most a linear-size zero test. We reuse the workspace, saving the outcomes for a tree of reversible adders.

\lead{Preserving an unknown complex input}
Even when $\witnessop{x}$ is real, both the gates and the witness may be complex. If the verifier uses only Hadamard, $X$, \CNOT and Toffoli gates, so does the amplified verifier, and we skip this conversion.

Otherwise, we approximate the amplified unitary to operator norm error $\histErr/8$ up to global phase using Hadamard and controlled-$S$ gates, where $S=\diag(1,i)$ \cite[Theorem~1]{Aha}. This changes any acceptance probability by at most $\histErr/4$. As in \secref{subsection:witnesses}, we replace each gate $U$ by $\realpart(U)\otimes\id+\imagpart(U)\otimes XZ$ on a shared extra wire. The prover supplies $\ket{-i}=(\ket{0}-i\ket{1})/\sqrt{2}$, an $i$-eigenvector of $XZ$. On this subspace the real circuit implements the approximating circuit exactly, even on inputs entangled with a reference.

We can leave the phase wire unchecked. On $\ket{+i}$ the circuit implements the conjugate circuit, which approximates the \emph{same} real acceptance operator. The output measurement has no cross terms between the two subspaces. Thus, with the other ancillas initialized, the compiled verifier rejects inputs supported on $\im\witnessproj$ with probability at most $\histErr$. Moreover, for any such initialization and any input $\rho$ with witness marginal $\rho_W$,
\begin{equation}\label{eq:compile}
 \Pr[\text{compiled acceptance on }\rho]\le
 \tr\!\left(\indic_{(3/4,1]}(\witnessop{x})\cdot\rho_W\right)+\histErr \enspace .
\end{equation}

\lead{Gate conversion}
A controlled-$S$ becomes a doubly controlled $XZ$, which we implement by a Toffoli and a doubly controlled $Z$. We pair each Hadamard with a Hadamard on a spare wire ignored by the output. The exact conversions of \cite[Section~4.1]{MN} implement the resulting gates using Hermitian gates diagonal in either the $X$ or the $Z$ basis.

We insert identities so that $T$ is odd and the gates $U_1,\ldots,U_T$ are $X$-diagonal at odd steps and $Z$-diagonal at even steps. For $L$ gates before padding we can take $\numTimes=T+1=2^{\lceil\log_2\max\{4,2L+2\}\rceil}$, since each gate requires at most one preceding identity. In the exact case $L\le24G$. Indeed, the auxiliary gate in \cite[Section~4.1]{MN} costs three diagonal gates, a controlled or doubly controlled $X$ costs seven, and a pair of Hadamards costs at most $3\cdot7+3$.

When synthesis is needed, first decompose into one- and two-qubit gates and let $G$ count these gates. Approximate each gate to error $\histErr/(8G)$, for total error at most $\histErr/8$. The recursion of \cite[Eq.~(8)]{DN} gives $L=O(G\log^{\log_{3/2}5}(8G/\histErr))$ for a fixed inverse-closed universal gate set in constant dimension.

\lead{The two tests}
We use the alternating clock of \cite[Sections~4--6]{MN}. The \emph{native basis} of a clock site is computational ($Z$) for odd sites and Hadamard ($X$) for even sites. Write $\ket{\widehat t}$ for the string $1^t0^{T-t}$ in these bases, and let $W_t=U_t\cdots U_1$ (the empty product at time zero). For input $\initstate$ consisting of the witness and initialized workspace, we prepare
$$
 \ket{\histState}=\frac{1}{\sqrt{\numTimes}}\sum_{t=0}^T
 \ket{\widehat t}\otimes W_t\initstate \enspace .
$$
We apply $W_t$ controlled by a uniform time register, write $t$ in unary and use the unary string to erase the time register before changing bases. This uses one copy of the witness.

We forbid $01$ on consecutive sites of the same parity, measured in their native basis. We check initialization when the first clock site reads zero and acceptance when the last reads one.

We check propagation at step $t$ in the native basis of its two neighbors. In this basis $U_t$ is diagonal and site $t$ is measured in the basis complementary to its native one. If the neighbors read $1,0$ (with boundary digits $1,0$ at sites $0,T+1$), we require site $t$ to read $0$ for eigenvalue $+1$ of $U_t$ and $1$ for $-1$. Indeed, only times $t-1,t$ activate the check, and on an eigenvector their amplitudes differ by this sign.

Forbidding the rejecting assignments gives two $6$-\CNFs $\cnfZ,\cnfX$ \cite{MN}. On a history, only the output check $\ketbra{1}{1}_T\otimes\ketbra{0}{0}_{\out}$ can fail. Since $T$ is odd, this is a single clause of $\cnfZ$. Its rejection probability is that of the compiled verifier divided by $\numTimes$.

With $W$ data wires, $\histLen=T+W$ and $\cnfZ$ has $\numClauses\le6T+2W$ clauses. Each of the $(T-1)/2$ even steps forbids at most eight assignments in $Z$. There are at most $(T-1)/2$ unary checks, $W$ initialization clauses and one output clause. Use the actual counts, padding with tautologies if needed for fixed lengths.

\lead{From two tests to local checks}
We now turn to recovery. A single assignment may violate many clauses, each contributing to the total penalty. To bound this penalty in terms of the two rejection probabilities, we first restrict the clock to strings that are unary on each parity separately.

Purify $\sigma$ to $\ket{\psi}$ and put $\tau=\testLoss(\sigma)$. Let $F_Z,F_X$ project onto unary strings on the odd and even sites, respectively, in their native bases. These projectors commute since they act on disjoint sites. Write $R_Z=\id-\projZ$, $R_X=\id-\projX$ and $\ket{\phi}=F_Z\cdot F_X\ket{\psi}$, without normalizing. Since $\id-F_Z\preceq R_Z$ and $\id-F_X\preceq R_X$, we discard mass at most $\tau$. Writing $\ket{\phi}=F_Z\ket{\psi}-F_Z\cdot(\id-F_X)\ket{\psi}$ gives
$$
 \norm{R_Z\ket{\phi}}\le
 \sqrt{\norm{R_Z\ket{\psi}}^2-\norm{(\id-F_Z)\ket{\psi}}^2}
 +\norm{(\id-F_X)\ket{\psi}} \enspace .
$$
We square both sides using $(a+b)^2\le2(a^2+b^2)$ and add the analogous bound for $X$. The terms involving $\id-F_Z$ and $\id-F_X$ cancel, giving $\norm{R_Z\ket{\phi}}^2+\norm{R_X\ket{\phi}}^2\le2\tau$.

On the support of $\ket{\phi}$, exactly one check is active in each basis. In $Z$, all zeros on the odd sites select initialization (checking all ancillas together), all ones select output, and an internal $10$ selects the intervening even propagation step. In $X$, the even sites together with the boundary digits select exactly one odd propagation step. Thus the total penalty $E$ on $\ket{\phi}$ is at most $2\tau$.

\lead{Synchronizing the clocks}
Let $a$ and $b$ count the ones on the odd and even sites, respectively. The two unary strings encode a single time precisely when $a\in\{b,b+1\}$. Otherwise, flipping the $(b+1)$-st odd digit breaks the unary condition on the odd sites. This is exactly the flip at the active propagation step $2b+1$.

For endpoint vectors $\ket{u},\ket{v}$ of a propagation edge at step $t$, the penalty is $\frac{1}{2}\norm{\ket{v}-U_t\ket{u}}^2$ \cite{MN}. For each unsynchronized string the other endpoint has zero amplitude in $\ket{\phi}$. Such strings contribute half their mass on distinct edges, so their total mass is at most $2E$.

\lead{Recovering the witness}
Following \cite[Lemma~2.1]{CVZ}, the decoder $\decoder$ measures the clock in its native bases and undoes $W_t$ at the observed time $t$. It checks initialization with the projector $P_0$, leaving the phase wire free. On an invalid clock string or a failed check it substitutes a fixed, properly initialized input. It then outputs the witness register. On an honest history every time yields the original input, including its correlations with a reference.

To analyze recovery, consider running the compiled verifier just before the decoder discards the workspace. At each valid time $t$, let $\ket{\xi_t}$ denote the unnormalized state of the data and reference after undoing $W_t$. Let $\rejproj$ project onto a rejecting output. The initialization check, the propagation edges between valid times and the output check give
$$
 \norm{(\id-P_0)\ket{\xi_0}}^2+
 \frac{1}{2}\sum_{t=1}^T\norm{\ket{\xi_t}-\ket{\xi_{t-1}}}^2+
 \norm{\rejproj\cdot W_T\ket{\xi_T}}^2\le E \enspace .
$$
Write $\ket{\xi_t}$ as $\ket{\xi_0}$ plus the first $t$ differences in the sum, or as $\ket{\xi_T}$ minus the last $T-t$ differences. By Cauchy--Schwarz, with weight $1/2$ on each squared difference,
$$
 \begin{aligned}
 a_t^2&:=\norm{(\id-P_0)\ket{\xi_t}}^2\le(2t+1)E \enspace ,\\
 b_t^2&:=\norm{\rejproj\cdot W_T\ket{\xi_t}}^2\le(2(T-t)+1)E \enspace .
 \end{aligned}
$$
If initialization fails, we charge the full mass $a_t^2$. Otherwise $\norm{\rejproj\cdot W_T\cdot P_0\ket{\xi_t}}\le a_t+b_t$ by the triangle inequality. Thus time $t$ contributes at most $a_t^2+(a_t+b_t)^2\le3a_t^2+2b_t^2$ to rejection. Summing over $t$ and adding the mass of invalid clocks, at most $\tau+2E$, gives a compiled rejection probability of at most
$$
 \tau+(2+5\numTimes^2)E\le (5+10\numTimes^2)\tau\le \frac{32}{3}\numTimes^2\tau \enspace ,
$$
where we used $\sum_{t=0}^T(2t+1)=\numTimes^2$, $E\le2\tau$ and $\numTimes\ge4$.

By \eqref{eq:compile}, $\decoder(\sigma)$ has weight at least $1-16\numTimes^2\tau-\histErr$ on eigenvalues above $3/4$. This proves \eqref{eq:decoder} since $1/\histGap=16\numTimes^2$. On a \noinst instance, $\witnessop{x}\preceq\id/3$, so \eqref{eq:compile} bounds compiled acceptance by $\histErr\le1/3$. Hence $\frac{32}{3}\numTimes^2\tau\ge 2/3$, or $\tau\ge 1/(16\numTimes^2)=\histGap$. Taking $\sigma$ supported on $\im\projZ$ gives $\norm{\projX\cdot\projZ}^2\le1-\histGap$.\qed

\subsubsection{Witness quality and correctness conventions} \label{app:quality}
In-place amplification can leave a given witness of quality $2/3$ with the same quality, e.g., if $\witnessop{x}$ is a projector. Given $r$ independent copies, we can instead take a majority, treating them as one composite witness. For $r$ the least odd integer at least $18\secparam\ln 2$, the error is at most $e^{-r/18}$. On \noinst instances this holds even for entangled inputs by diagonalizing in a product eigenbasis. Extraction then concerns the majority verifier. A classical $\QCMA$ witness can be copied after measurement.

\lead{Other quality thresholds}
Fix an integer $c\ge1$ and a target quality $2/3\le\theta\le1-\secparam^{-c}$. Set $\alpha=(1+\theta)/2$ and $\beta=(1+\alpha)/2$. We replace the amplification thresholds $3/4,7/8$ by $\alpha,\beta$, so $g=(1-\theta)/4$. We multiply $\numSwitches$ by $\lceil1/(1-\theta)\rceil$ and take the smaller of the prescribed history error and $(1-\theta)/4$. At the same acceptance cutoff $p\ge e^{-\secparam/12}$ as in \lemref{thm:knowledge}, the lower bound on quality becomes $\alpha(1-(1-\theta)/12-\histErr)>\theta$. The projection loss becomes $\sqrt{\witReject/(1-\beta)}$. All parameters remain polynomial.

\subsection{Efficiency and Implementation Precision} \label{app:costs}

We analyze the cost of implementing \figref{fig:qma-protocol}.

\subsubsection{Proof length and verification cost}

Let $G_0$ and $W_0$ be the gate count and width of the verifier supplied to \lemref{lem:history}, and put $V=G_0+W_0+1$. Suppose $\lweDim(a)=a$ and $\log_2\lweModulus(a)=\Theta(\log a)$. With the parameters of \secref{sec:parameters}, we obtain
$$
 2\halfLen=\widetilde O(V^{1/\lweExponent}) \enspace ,\quad
 a=\widetilde O(V^{1/\ioExponent}) \enspace ,\quad
 \numSwitches=\widetilde O(\secparam V^2) \enspace .
$$
Here $2\halfLen$ counts the encoded qubits, $a$ is the security parameter of $\io$ and $\numSwitches$ counts the switches between tests. Each of the $\numSwitches+1$ tests evaluates $\obfTest$ once and uncomputes it. We suppress only powers of $\log(\innerScale+2)$, where $\innerScale=\secparam+|x|$.

\lead{Dependence on the hardness exponents}
By \eqref{eq:inverse-hardness}, $\auxBits(z)=\Theta(z^{1/\lweExponent}\log z)$. For $\targetBits=\lceil\log_2(\innerScale+2)\rceil^2$ we thus have
\begin{equation}\label{eq:padding-growth}
 \begin{aligned}
 \innerLen&=O\big((\log\innerScale)^{2/\lweExponent}\log\log\innerScale\big) \enspace ,\\
 \halfLen&=O\big((\outerBits)^{1/\lweExponent}\log\outerBits\big) \enspace ,\quad
 a=O\big((\outerBits)^{1/\ioExponent}\big) \enspace .
 \end{aligned}
\end{equation}
Thus $\log(1/\histErr)=\innerLen+2\targetBits$ is polylogarithmic in $\innerScale$. By the counts in \appref{app:history}, so are the amplification and gate synthesis overheads. Hence $\histLen+\blockBits+\numTimes=\widetilde O(V)$. The claimed bounds follow from \eqref{eq:outer-choice}, \eqref{eq:padding-growth} and $\numSwitches=16\secparam\numTimes^2$ (\secref{sec:protocol}).

For example, $\alpha_P=1/2$ gives $a_P(z)=z^2$ for integral $z$. Since a polynomial modulus-to-noise ratio alone does not imply $\log_2\lweModulus=O(\log a)$, in general we use \eqref{eq:inverse-hardness} with the actual dimension and modulus.

\lead{Circuit and message lengths}
For fixed $(\secparam,|x|)$, hardwire $x$ into the verifier. Compile all circuits submitted to $\io$, including frame reconstruction in \lemref{lem:hide}, without simplifying gates on hardwired data. Pad them to the largest gate count. Since reconstruction evaluates the unpadded test, this count depends only on the public lengths.

For the modulus in \appref{app:sampling}, $O(\halfLen^3)$ bounded fan-in gates suffice before obfuscation. The honest test uses $O(\halfLen^2)$ gates with hardwired decoding matrices. Gaussian elimination, frame completion and matrix multiplication each cost $O(\halfLen^3)$ gates. So does polynomial division even if we try every possible degree of the divisor. The auxiliary $\LWE$ test uses $O(\lweSamples\lweDim\log^2\lweModulus)=O(\halfLen^2\log\halfLen)$ gates since $\lweSamples,\lweDim\log_2\lweModulus=O(\halfLen)$ and $\log\lweModulus=O(\log\halfLen)$.

With fixed-width fields the \NIWI witness in \eqref{eq:OR} has length
$$
 |\certWitness|=1+\max\{|\padkey|+|\ioCoins|,\secparam\} \enspace ,\quad
 |\padkey|=4\halfLen^2+4\halfLen \enspace .
$$
The header occupies $\headerLen=|\obfTest|+|\classcert|$ bits. In \figref{fig:deletion} we send it coherently and add a register as wide as the encoded state. The implementations of $\io$ and the \NIWI at these sizes determine their running times, randomness requirements and output lengths.

\lead{Other parameter choices}
Any efficiently computable, polynomially bounded $\targetBits=\omega(\log\innerScale)$ with $\targetBits\ge4$ suffices. For instance, one can take $\lceil\log_2(\innerScale+2)\rceil\lceil\log_2\log_2(\innerScale+4)\rceil$, rounded up to at least four. For history error $2^{-\innerLen-4\innerScale}$ take $\targetBits=2\innerScale$.

For a reduction of size $S$, including advice, replace $z$ in the first formula of \eqref{eq:inverse-hardness} by $\max\{z,\lceil\log_2 S\rceil\}$ and check the size at the resulting parameters. The graph term in \eqref{eq:local-loss} is at most $2^{-\targetBits}$ precisely when
$$
 \errGraph\le\sqrt{1+2^{-\histLen-\blockBits-2\targetBits}}-1 \enspace .
$$

\subsubsection{Sampling and implementation precision} \label{app:sampling}

Both components of the \CRSname use $\secparam$, independently of $x$. The prover computes $\innerLen$ and $\outerLen$ from the auxiliary $\LWE$ parameters without sampling either instance.

For example, take $\lweDim(a)=a$ and errors of width $\Theta(\lweDim)$ as in \secref{sec:lwe}. At each dimension choose the smallest power of two $\lweModulus$ satisfying both $8B<\lweModulus$ for the triggers and the constraint of \secref{sec:niwi} for the \NIWI. Recompute $\lweSamples$ and the error bound $B$ of \secref{sec:lwe} for each candidate. For the two triggers use $z=\targetBits+4$ and $z=\outerBits$, respectively. It suffices to check $z=\lweDim$, the largest target at that dimension. A modulus of order $\lweDim^{5/2}\log(\lweDim+2)$ suffices since then $\lweSamples=O(\lweDim\log(\lweDim+2))$ and $B=O(\lweDim^{3/2})$. We assume hardness at the chosen modulus.

\lead{Implementation precision}
For a total error budget of $2^{-z}$ over $D_0$ operations, approximate each operation to within $2^{-z}/D_0$ in the metric of \secref{sec:assumptions}. For a coherent rejection sampler with success probability at least $p$ per trial it suffices to take
$$
 \left\lceil\frac{(2z+2\log_2 D_0+1)\ln 2}{p}\right\rceil
$$
trials. For a uniformly random binary $n\times n$ matrix, the full-rank probability $\prod_{j=1}^n(1-2^{-j})$ permits $p=1/4$. Use $z=\outerBits$ for errors entering the graph comparison. We compile the history separately at precision $\histErr$ before choosing $\outerBits$.

\subsection{Instantiating Verifiable Delegation} \label{app:delegation}

We use the instantiation and parameters of \secref{sec:delegation-instantiation}. Since the verifier supplies the evaluation tape in the log, we require correctness for \emph{every} tape.

References to \cite{ADSS,BV} are to the full versions.

\lead{Classical verification}
We use $\mathsf{TrapTP}$ \cite[Algorithms~5--14, Theorem~5]{ADSS} with gate bounds determined by $\secparam,|x|$ at issuance. For each session the prover keeps an ordered copy of the authenticated fields. Starting from these fields and the reported measurement strings, it replays every classical step, including level changes and recryptions, and rejects any inconsistency with the evaluator's tapes and log. We instantiate the message authentication code with the post-quantum pseudorandom function of \secref{sec:assumptions}.

The proof of IND-VER in \cite[Section~5]{ADSS} is stated for uniform adversaries. The computational hybrids also apply here by fixing the hybrid index nonuniformly and forwarding the single advice register through the adversary's stages. The trap code analysis allows an arbitrary reference.

\lead{Classical homomorphic encryption}
We use the leveled scheme of \cite[Theorems~1.1 and~2.14, Section~4]{BV} with fresh keys across levels. Its decryption rounds a modular inner product in logarithmic space, independently of the level bound. Thus we can size the correction gadgets first and then bound the depth of all classical updates and recryptions for $D_{\delCert}$.

Within each key set, use identity refreshes to align gate inputs and advance a copy to the final level for each decryption, gadget or recryption. Encrypt the final secret key under the next independent key set. Recrypt all carried ciphertexts, including measurement records, except the current gadget's control bit \cite[Algorithm~12]{ADSS}. We need no circular security.

Here $d$ denotes the $\LWE$ dimension. The public key hybrids use classical samples and run the quantum distinguisher once.

\lead{Correctness for every evaluation tape}
We check the error bound required in \cite[Lemmas~2 and~6]{ADSS}.

Use the Regev inputs of \cite[p.~20]{BV} and the secret-key encryptions for refresh in \cite[Lemma~4.4]{BV}. In fresh and refreshed Regev ciphertexts encode one by $\lweModulus/4$ and use threshold $\lweModulus/8$. Take the exponent $\epsilon=1/4$ in their dimension reduction, starting at base dimension $\secparam$. A switch into dimension $d$ then starts at dimension $O(d^{5/4})$. At the top dimension $n$, each augmented decryption takes $O(n^{1/4})$ branching program steps.

At dimension $d$, truncate all key generation errors, including Gaussian rounding errors, at magnitude $d\lceil\log_2(d+2)\rceil$. This costs negligible statistical distance and the following bounds hold for every key in the resulting support. A Regev subset sum or randomization selects $O(d\log d)$ entries, adding relative error $O(\log d/\sqrt d)$.

By \cite[Eqs.~(1), (5)--(6)]{BV}, each branching program step propagates only one previous error and adds a constant number of such bounds, since each binary row selects $O(n\log n)$ entries. Over $O(n^{1/4})$ steps the relative error is therefore $O(n^{-1/4}\log n)$. A switch into dimension $d$ sums $O(d^{5/4}\log d)$ errors and adds $O(d^{-1/4}\log d)$ to the relative error.

Each refresh starts from exact indicators and uses a constant number of switches. Thus the relative error stays below $1/8$ for all sufficiently large parameters, uniformly over checked logs. This gives negligible delegation error and negligible $\Delta$ under the stated assumptions.